\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,microtype,xcolor}
\usepackage[textwidth=6.00in,textheight=8.65in,centering,headheight=15pt,headsep=16pt,footskip=28pt]{geometry}
\usepackage{fancyhdr}
\definecolor{ink}{HTML}{142943}
\definecolor{teal}{HTML}{00635F}
\definecolor{muted}{HTML}{495F75}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
pdfauthor={},pdftitle={Relabeling three-way tables and counting Kronecker coefficients},
pdfsubject={Finite tilings, polynomial witnesses and support bounds},pdfdisplaydoctitle]{hyperref}
\pdftrailerid{}
\input{glyphtounicode}\pdfgentounicode=1
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenleftBig}{0028}
\pdfglyphtounicode{parenleftbigg}{0028}
\pdfglyphtounicode{parenleftBigg}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{parenrightBig}{0029}
\pdfglyphtounicode{parenrightbigg}{0029}
\pdfglyphtounicode{parenrightBigg}{0029}
\pdfglyphtounicode{angbracketleftbig}{27E8}
\pdfglyphtounicode{angbracketleftBig}{27E8}
\pdfglyphtounicode{angbracketleftbigg}{27E8}
\pdfglyphtounicode{angbracketleftBigg}{27E8}
\pdfglyphtounicode{angbracketrightbig}{27E9}
\pdfglyphtounicode{angbracketrightBig}{27E9}
\pdfglyphtounicode{angbracketrightbigg}{27E9}
\pdfglyphtounicode{angbracketrightBigg}{27E9}
\pdfglyphtounicode{bracketleftbig}{005B}
\pdfglyphtounicode{bracketleftBig}{005B}
\pdfglyphtounicode{bracketleftbigg}{005B}
\pdfglyphtounicode{bracketleftBigg}{005B}
\pdfglyphtounicode{bracketrightbig}{005D}
\pdfglyphtounicode{bracketrightBig}{005D}
\pdfglyphtounicode{bracketrightbigg}{005D}
\pdfglyphtounicode{bracketrightBigg}{005D}
\pdfglyphtounicode{summationtext}{2211}
\pdfglyphtounicode{producttext}{220F}
\pdfglyphtounicode{circleplustext}{2295}
\pdfglyphtounicode{circlemultiplytext}{2297}
\pdfglyphtounicode{logicalandtext}{2227}
\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{productdisplay}{220F}
\pdfglyphtounicode{circleplusdisplay}{2295}
\pdfglyphtounicode{circlemultiplydisplay}{2297}
\pdfglyphtounicode{logicalanddisplay}{2227}

\newcommand{\sharpP}{\ensuremath{\#\mathrm{P}}}

\newcommand{\supp}{\operatorname{supp}}

\newtheoremstyle{main}{9pt}{9pt}{\itshape}{}{\color{ink}\bfseries}{.}{.5em}{}
\theoremstyle{main}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\renewcommand{\sectionmark}[1]{\markboth{Section \thesection}{}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-3.0ex \@plus -1ex \@minus -.2ex}{1.8ex \@plus .2ex}{\normalfont\Large\bfseries\color{ink}}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{-2.6ex \@plus -1ex \@minus -.2ex}{1.1ex \@plus .2ex}{\normalfont\large\bfseries\color{teal}}}
\makeatother
\allowdisplaybreaks[2]
\begin{document}
\thispagestyle{plain}
\noindent{\sffamily\small\color{teal}\bfseries ALGEBRAIC COMBINATORICS\hfill 15 DECEMBER 2026}
\par\smallskip\noindent{\color{teal}\rule{\linewidth}{1pt}}
\par\vspace{8pt}
{\raggedright\color{ink}\fontsize{24}{28}\selectfont\bfseries Relabeling three-way tables and\\counting Kronecker coefficients\par}
\begin{abstract}
We tile the set of three-way tables of fixed mass by relabelings of selected tables. Each selected table has one place for every triple of semistandard tableaux of its margin shapes. All outputs at those places must come from that same table by the prescribed rowwise substitutions. We prove simultaneous existence and show that every tiling has the same root counts, equal to the Kronecker coefficients. The corresponding binary statement conjugates one partition.

Selecting a root can require global search. We give polynomial witnesses in several regimes. For binary tables up to two energy units above minimum, a witness is one table with at most two marked moves. Counting remains hard at exact excess two. In the first-row expansion we obtain a directed-edge tableau rule, a positive recursion across common cuts and one-sided cancellation rules. We also prove that explicit highest vectors can require exponentially many binary tables even on square margins. Unrestricted membership in $\sharpP$ remains open in this work.
\end{abstract}
\smallskip
{\small\sffamily\color{muted}Research manuscript for review \hfill MSC 05E10, 20C30, 68Q17\par}
\medskip
\vfill
\noindent{\color{teal}\rule{\linewidth}{.7pt}}
\medskip
\noindent{\large\bfseries\color{ink}Guide to the results}\par\smallskip
\noindent\begin{tabular}{@{}p{.70\linewidth}@{\hspace{.03\linewidth}}p{.26\linewidth}@{}}
All shapes, with a global choice of roots & Theorem~\ref{thm:tiling}\\[3pt]
A polynomial test using at most two marks & Theorem~\ref{bin:main}\\[3pt]
Hardness at a prescribed energy excess & Theorem~\ref{bin:hard}\\[3pt]
A tableau alphabet of directed edges & Theorem~\ref{thm:edges}\\[3pt]
A positive recursion with bounded total size & Theorem~\ref{cut:main}\\[3pt]
A one-sided width condition & Theorem~\ref{min:one}\\[3pt]
A ballot test below a stability bound & Theorem~\ref{min:ballot}\\[3pt]
An exponential lower bound on exterior support & Theorem~\ref{thm:square}
\end{tabular}
\par\vspace{1em}
\clearpage
\tableofcontents
\vfill
\noindent{\large\bfseries\color{ink}Reading conventions}\par\smallskip
Unless specified otherwise, size means the common number of boxes and is measured in unary. A polynomial witness refers to both the length of the record and the time to check it. A finite rule with global search has no such guarantee. The binary table convention transposes one of the three partitions. In the binary sections, levels are numbered from zero.
\par\medskip
\noindent The numerical checks are reported alongside the arguments they test. Section~\ref{sec:check} describes the accompanying programs and the questions that remain open.
\clearpage
\section{What is counted?}\label{sec:intro}

For partitions $\lambda,\mu,\nu$ of $n$, let $[\lambda]$ denote the complex Specht module of the symmetric group $S_n$. The Kronecker coefficient
\[
 g_{\lambda,\mu,\nu}=\dim\operatorname{Hom}_{S_n}
       ([\nu],[\lambda]\otimes[\mu])
\]
is symmetric in its three arguments by self-duality. Conjugating any two partitions leaves it unchanged because conjugation tensors a Specht module with the sign character. We take the empty coefficient at degree zero to be one.

Stanley's Problem~10 \cite{Stan} asks for a combinatorial interpretation of these numbers. The same question appears as problem 273 in the \href{https://www.proofatlas.ai/data/open-problems/top500-v36-status-5.json}{ProofAtlas Top 500, version 36}. One can ask for a finite set defined without using the answer, for a rule with a polynomial-time test on an individual object, or for an efficient algorithm for evaluating the cardinality. These demands require separate arguments. Following the complexity formulation discussed by Pak \cite{Pak}, we say that a count is in $\sharpP$ if it is the number of polynomial-length binary strings accepted by a deterministic polynomial-time verifier. In this paper $n$ is in unary unless specified otherwise. A result on a polynomial-time recognizable family extends the function by zero off that family. To count a tuple of choices we fix an order, fixed-width fields and unique padding, so a tuple has just one encoding. An algorithm for computing a small residual multiplicity $m$ can be used by allowing one integer from $1$ to $m$, including no choices when $m=0$.

\subsection{A global question and a local question}

Take the multiset of triples $111,123,132,211,211$, writing three single-digit coordinates together. Its margins are $(3,2),(3,1,1),(3,1,1)$. Place beside it one semistandard tableau for each margin. Each tableau tells us which new letters can replace the occurrences of each old letter on that axis. A change of just one row in one tableau changes the available outputs. Can the same starting table serve all these choices, while other starting tables do the same and no output is used twice?

Theorem~\ref{thm:tiling} answers this question for a suitable simultaneous choice of starting tables. Each possible output occurs exactly once. We call the starting tables roots. Their number at a given triple of shapes equals the Kronecker coefficient, independently of which complete tiling was selected. At the displayed margins the accompanying solver selects the table just given and $113,122,131,211,211$. There is no character calculation in the selection. The proof that a selection exists uses a triangular coefficient matrix of flag minors and a matching theorem.

The local question is whether a proposed object can be verified without constructing a global cover. The following results give several different answers on restricted families.

\begin{itemize}
\item In the exterior model the tables are sets of lattice points. Their energy is the sum of their coordinates, starting at zero. For energy at most two above the minimum, Theorem~\ref{bin:main} needs just one such table and at most two marked moves. The proof is a bijection at the level of pairs of hits. Choosing a line independently for each move without resolving repeated directions would leave a gap.
\item In the symmetric group model, let $\omega=\mu\cap\nu$ be the diagram intersection. Removing the first row of $\lambda$ leads to a signed sum over common inner diagrams. With separated rows the cancellation removes one loop from an alphabet of directed edges (Theorem~\ref{thm:edges}). A cut between blocks gives a positive recursion. A one-sided alternative uses a skew determinant and a deletion on ballot tableaux. Each reduction specifies which smaller coefficients can remain.
\item The cost of verifying one object also depends on its encoding. On the square of side $m$ our exterior support bound is $2^{2m\lfloor m/2\rfloor/3}$, even though the degree is only $m^2$. In particular the cost of listing a nonzero highest vector can be exponential in the unary degree. Section~\ref{sec:support} gives the bound and treats a modular graph interpretation separately.
\end{itemize}

An identity with positive smaller coefficients in it is a \emph{reduction}. To obtain $\sharpP$ membership from one, we must bound the size of an entire record and supply tests for all its leaves. Polynomial verification is established only in the stated regimes. No claim of general membership follows from the tiling theorem.

\subsection{Conventions used across the paper}

Use English diagrams, left justified with the largest row on top. Transpose is denoted by a superscript $\mathsf t$ or a prime. Write $\ell(\lambda)$ for the number of positive parts and $|\lambda|$ for the number of cells. Pad with zeros for comparisons. Dominance means comparison of every prefix sum at equal size. Diagram inclusion instead compares individual parts. A semistandard tableau increases weakly along each row and strictly down each column. Unless otherwise specified, the ballot word reads from right to left along rows, starting at the top, and every prefix must contain at least as many $j$'s as $j+1$'s for each $j\ge1$.

We use the Frobenius characteristic and Hall inner product in the normalization in which Schur functions are orthonormal \cite{Mac,Sagan}. Ordinary multiplication is induction from a product of symmetric groups. The symbol $*$ means internal product, corresponding to tensoring two representations of the same symmetric group. Skew shapes stand for skew Specht modules or their characteristics as indicated by context. The Littlewood--Richardson coefficient $c^\gamma_{\alpha,\beta}$ counts ballot semistandard tableaux of $\gamma/\alpha$ of content $\beta$. Thus a skew constituent, an occurrence after restriction to a product of symmetric groups and an occurrence after induction can all be encoded by ordinary tableaux. In products with several factors use a fixed bracketing and include the intermediate partitions. A group on zero letters has one trivial representation. Each empty factor has one encoding. These conventions also cover chains that have steps of size zero.

\section{Related work and the range of the claims}\label{sec:prior}

\subsection{Three alphabets and tableau correspondences}

The table character identity is classical. In particular, Avella-Alaminos and Vallejo \cite[Theorems 4.1 and 4.2]{AV} give correspondences for integer and binary three-dimensional matrices. Their objects include two semistandard tableaux and Littlewood--Richardson multitableaux. Their Theorem~6.6 treats minimal components. Harman and Wilson \cite[Conjecture 1]{HW} propose a crystal interpretation in terms of bitableaux and obtain a monomial expansion. Amanov and Yeliussizov \cite{AY} study spanning vectors and relations in the symmetric and alternating highest spaces. The three points of contact are the same weight spaces, the use of tableau data, and the passage from a space to its multiplicity.

Our assertion concerns an additional incidence condition. At \emph{every} ordered triple of contents the outputs must be assigned to the places of the \emph{same} root set, and each output must arise by the three specified rowwise relabelings of its own root. A separate bijection at each weight with unrestricted output choices would follow from the character equality alone. Here even the fixed-content matching must respect the relabelings. We prove existence by choosing a basis and using its coordinate supports. This argument gives neither canonical crystal operators nor a local insertion algorithm. It is in this precise sense that we distinguish the tiling from existing tableau correspondences.

Graphs also occur in other realizations of these multiplicities. Ben Geloun and Ramgoolam \cite{BG} use algebras of bipartite ribbon graphs, and Ganguly et al.\ \cite{GP} relate simultaneous conjugacy classes to sums of multiplicities and their squares. The graph of Section~\ref{sec:mod} encodes a reduced echelon basis over a prime field by two tests on individual vertices. Its edge set is determined by the coefficients of that basis. The resulting unsigned cardinality can still encode cancellation through field arithmetic.

\subsection{Established positive families and algorithmic bounds}

The simplex-like binary count of Ikenmeyer, Mulmuley and Walter \cite{IMW} supplies the starting layer of the exterior problem. Our two-layer argument uses the same sign convention up to conjugating two labels. What changes once energy increases is that upward moves become possible. At the second layer the correction is indexed by pairs, including interactions between different axes. The test in Section~\ref{sec:tiles} is independent of the energy bound. The later short witness rule depends essentially on a bound on feasible upward shifts.

Hook formulas of Blasiak and Liu \cite{Bla,Liu}, the marked-tree interpretations of Pak, Panova and Swanson \cite{PPS}, and the two-row rule of Lauda and Panova \cite{LP} give different kinds of positive objects. We use the hook and two-row results when a reduction produces a leaf in those families. The bounded-block verification also admits a direct fixed-dimension argument. It can therefore be used independently of the forest preprint. Campbell \cite{Campbell} studies a Giambelli reduction using hook cases. Vallejo and Sánchez Salazar \cite{VS} give signed polytope formulas. The sign cancellations here use a distinguished first row, disjoint subsets, or a specific injection between two sets of ballot tableaux.

First-row methods have substantial precedents. We use the maximal-width principle associated with Dvir, discussed in \cite{BV,Val}, and the reduced-coefficient formulas of Briand, Orellana and Rosas \cite{BOR}. General stability has been studied by Manivel \cite{MaA} and Sam and Snowden \cite{SS}. The traceless-matrix interpretation of the edge alphabet should be compared with Manivel's rectangular calculation \cite{Man}. In the present setting we specify an explicit finite gap, a prescribed diagonal weight, and a forced binary subproblem. The complexity of row and tail restrictions has been studied in particular by Pak and Panova \cite{PP}. The small-tail determinant below keeps the binary lengths of the other parts in its cost bound. We make no optimality claim for this algorithm.

The complexity literature distinguishes a dimension that can be accessed by a quantum measurement from a count with a classical polynomial verifier \cite{Quantum,BQP}. Reductions among multiplicity problems provide another distinction. For example, the realizations as reduced Kronecker coefficients \cite{IP}, cubic plethysm coefficients \cite{VNC} and stable plethysm coefficients \cite{Ike} transfer instances to other families. A verifier for the target family is still needed. Here every use of the unary hardness of ordinary two-dimensional binary row and column margins or of general Littlewood--Richardson coefficients is conditional on the corresponding theorem of Panova \cite{Panova}. The explicit identities used for the transfers are proved independently. The exact-excess reduction in Theorem~\ref{bin:hard} uses the separate three-direction X-ray problem \cite{bin-GGP,bin-FI}.

\subsection{Two preprints of 15 December 2026}

Two results appearing in the Hexagon catalog on the date of this manuscript are particularly relevant. We use their version-one statements for comparison. None of our proofs of the tiling, two-layer identity, row formulas or support bounds depends on these two preprints.

Nwabuisi \cite[Theorems 1.1 and 1.2]{VN} announces unary $\sharpP$ counts for almost all Kronecker coefficients. In particular, for $l=\lceil n^{51/100}\rceil$ let $E_l(\lambda)$ count boxes outside the square of side $l$, and set $L_\lambda=\max(\lambda_1,\ell(\lambda))$. The geometric theorem includes, for sufficiently large $n$, the triples satisfying
\[
 \max_{\theta\in\{\lambda,\mu,\nu\}} E_l(\theta)\le c n^{2/3}
 \quad\text{or}\quad L_\lambda L_\mu L_\nu\le c_0 n^{5/3}
\]
for suitable positive constants. It gives strict positivity on that domain. Theorems 7.4 and 7.5 there also address reversible standard-tableau decompositions, with an interval of multiplicity indices available outside a witness regime. That distinction matters in comparing the global tiling to efficient verification. Our tiling places use semistandard tableaux at all contents and a prescribed support relation. Our short tests are exact at their stated finite thresholds and can have zero output. For example, in the binary model take the first $n$ cells of a single line with increasing third coordinate. The resulting margins $((n),(n),(1^n))$ have minimum energy and unbounded longest side. Conversely, the square triples discussed in Section~\ref{sec:support} fall within the announced geometric theorem at large size even though their explicit vector supports are very large.

Coleman and Pasechnik \cite[Theorem 1.1]{CP} give an algorithm parameterized by a common bound on the Durfee ranks of all three diagrams, with binary Frobenius coordinates as input. In particular their result gives polynomial time for a fixed common rank bound. The gap and block tests below allow all three Durfee squares to grow. Conversely, a small Durfee square alone does not impose a gap between specified consecutive parts. These are different parameter restrictions.

\paragraph{Scope of the literature comparison.}
The comparisons reflect a search on 15 December 2026 of the arXiv and Hexagon catalogs, OpenAlex and related references. We have identified no earlier statement of the simultaneous prescribed-support tiling or of the specific two-layer hit identity in the works compared here. This is a statement about the literature examined. Indexing delays, simultaneous preprints and equivalent formulations prevent a certification of priority. Recent preprints are cited as such, and invoking a theorem does not constitute an independent audit of its proof.
\section{Simultaneous tilings by prescribed relabelings}\label{sec:tiles}
Consider all tables at one fixed degree and alphabet size. The same root will control many different weights. The following definition specifies what it means for those weights to come from that root.

\subsection{The rule}

Fix three alphabets of sizes $a,b,c$, each an initial segment of the positive integers. A table is a multiset of $n$ triples of letters, one from each alphabet. Its margins are the three lists of letter counts. A table is eligible as a root when all three margins are weakly decreasing. They give its shape $(\alpha,\beta,\gamma)$.

For every potential root $T$ make the following list of places.

\begin{itemize}
\item Choose three semistandard tableaux of shapes $\alpha,\beta,\gamma$ over the corresponding alphabets. Rows are weakly increasing and columns strictly increasing. Take every such triple once.
\item At this place use a fresh copy of $T$. For each axis and each letter $i$, replace the occurrences of $i$ on that axis with the multiset in row $i$ of its tableau, in any order. The three choices are independent on the same list of occurrences. Forget the order of the resulting triples. Keep each distinct output only once.
\end{itemize}

A tile chooses one allowed output at each place, with no repeats. Its place with row $i$ filled entirely with $i$ on all axes necessarily outputs $T$. Use a collection of tiles whose outputs partition all the tables. Thus the roots are distinct.

\begin{theorem}[Simultaneous relabeling]\label{thm:tiling}
A tiling exists. In every tiling the number of roots of shape $(\lambda,\mu,\nu)$ is $g_{\lambda,\mu,\nu}$. In the version with distinct triples, discarding outputs containing a repeated triple, a tiling also exists and the number is $g_{\lambda,\mu,\nu^{\mathsf t}}$.
\end{theorem}

\paragraph{Counting rule.} Take any complete tiling and count just its roots of shape $(\lambda,\mu,\nu)$. Use alphabet sizes at least the respective numbers of parts. For a deterministic version order tables by their cell counts in lexicographic cell order, and tableaux by their row readings from top to bottom. Try roots in table order, first including and then omitting each. When including one, try outputs in order at successive places, skipping occupied tables. Take the first complete solution, backtracking as needed. Count each selected root of the requested shape once, regardless of how many other tilings contain it.

One can restrict the universe to tables with decreasing margins by retaining exactly the places whose three contents are decreasing. More locally, retain just the decreasing margins dominating the targets separately. Here $\rho$ dominates $\sigma$ if its first $i$ parts have sum at least the sum of the first $i$ parts of $\sigma$ for every $i$. A tableau of content $\sigma$ has shape dominating $\sigma$, since letters at most $i$ lie in the first $i$ rows. Thus no omitted root can have a retained place. The root counts for retained shapes stay the same.

For $n=0$ the empty table is the sole root. For $n=2$ on three two-letter alphabets the decreasing-margin version has fourteen tables. The root $111,111$ has eight places, one for each choice of content $(2)$ or $(1,1)$ on each axis. For exactly two margins $(1,1)$ there are two tables, so one remains as a root for each of the three choices of the pair. Each of these roots has one further place, with all three margins $(1,1)$. Together the four tiles use all four tables of that last content. No root has all three margins $(1,1)$.

One can check the simultaneous assignment explicitly. At each weight with two varying coordinates, give the $111,111$ tile the table in which these two coordinates agree. Each remaining root at that weight has the two varying coordinates opposite. With all three varying, give the initial tile $\{111,222\}$. For the root with the first two coordinates opposite, make the third equal the first. Rotate that choice cyclically for the other two roots. The three resulting tables have three different exceptional coordinates. Thus each selected table really is a permitted relabeling of its own root.

\subsection{Why the number is forced}

Let $K_{\alpha r}$ count semistandard tableaux of shape $\alpha$ and content $r$. Let $h_{\alpha\beta\gamma}$ count roots in a complete tiling. At any retained decreasing margin triple $(r,s,t)$ the number of tables must equal

\begin{equation}
 \sum_{\alpha,\beta,\gamma} h_{\alpha\beta\gamma}
 K_{\alpha r} K_{\beta s} K_{\gamma t}. \label{eq:tile1}
\end{equation}

Take complex vector spaces $U,V,W$ with the alphabets as bases. Tables index the monomial basis of $\operatorname{Sym}^n(U\otimes V\otimes W)$. Margins give its weights under diagonal changes of basis. The decomposition under the product of general linear groups is

\begin{equation}
 \bigoplus_{\alpha,\beta,\gamma}
 M_{\alpha\beta\gamma}\otimes
 S_\alpha U\otimes S_\beta V\otimes S_\gamma W,
 \qquad \dim M_{\alpha\beta\gamma}=g_{\alpha,\beta,\gamma}. \label{eq:tile2}
\end{equation}

Indeed take simultaneous symmetric group invariants on $U^{\otimes n}\otimes V^{\otimes n}\otimes W^{\otimes n}$ and use Schur--Weyl duality on each factor. The simultaneous invariants of the three Specht modules give precisely that multiplicity by self-duality. The Schur character formula gives the same count \eqref{eq:tile1} with $g$ in place of $h$. The term at shape $(r,s,t)$ has coefficient one since $K_{rr}=1$. Comparing in decreasing dominance order proves $h=g$.

This argument alone would only count places. Existence requires respecting the allowed outputs at every place.

\subsection{Existence by relabeling}

For a tableau $P$ let $d_{ji}(P)$ be the number of letters $j$ in row $i$. Use a matrix $Z$ of independent variables and take the coefficient of

\[
 m_P(Z)=\prod_{j,i} Z_{ji}^{d_{ji}(P)}
\]

in the polynomial action of $Z$. Denote the resulting operator by $D_P$. On tables, acting on one axis, it sums precisely the relabelings specified in the rule above with their positive multiplicities. This follows by expanding the substitution of $\sum_j Z_{ji}e_j$ for $e_i$ on every occurrence.

\begin{lemma}[Tableau coefficient operators]\label{lem:basis}
For a nonzero highest vector $v$ in $S_\alpha U$, the vectors $D_Pv$ as $P$ runs over semistandard tableaux of shape $\alpha$ and content $r$ form a basis of weight $r$.
\end{lemma}
\begin{proof}
To verify this, use the tensor product of exterior powers, one for each column of height $h$, with $v$ the tensor of $e_1\wedge\cdots\wedge e_h$. This is a highest vector of weight $\alpha$ and generates a copy of $S_\alpha U$ by complete reducibility and highest-weight theory. The coordinate of $Zv$ at the tensor of columns of a tableau $P$ is the product of the corresponding minors with first $h$ columns and rows the letters of that column of $P$ in increasing order. Order variables by column first and then row, with earlier variables more significant. In lexicographic monomial order each such minor has leading term its diagonal product with coefficient one. The product has leading monomial $m_P$. These monomials are distinct, because row multiplicities recover the weakly increasing rows. The coefficient matrix on these coordinates is triangular with diagonal one. Independence follows, and the Schur character gives the dimension.
\end{proof}

\paragraph{Choosing roots.} For each triple of shapes choose monomials of that weight whose projections onto the corresponding summand of \eqref{eq:tile2} form a basis of its highest weight space. This is possible because projection along the other summands commutes with the diagonal action and is onto at this weight. Use these monomials as roots.

For each place $(P,Q,R)$ of each chosen root $T$, take the vector
\[
 D_P^{(1)} D_Q^{(2)} D_R^{(3)} T
\]
using the commuting coefficient operations on the three axes. Its table coordinates are nonnegative, with support exactly the allowed outputs. The vectors at any fixed output weight form a basis. Indeed each root projects only to triples dominating its shape, by the tableau weight condition. The operators preserve each summand. In the summand indexed by its own shape triple the projected root is a multiplicity vector times the tensor of three highest vectors. Thus the diagonal blocks are bases by the lemma on each axis and the choice of projections. Ordering the triples by a linear extension of dominance makes the full matrix block triangular with invertible diagonal blocks.

For any subset of places of this weight, their independent vectors require at least as many table coordinates in the union of their supports. Hall's marriage theorem \cite{Hall} matches all places to distinct allowed outputs. The dimensions give coverage of every table. Matches for different output weights never conflict. In particular there is no need to synchronize permutations of the occurrences at different places. The root, and only the root, is shared among these choices. This proves existence, including for arbitrary ordered contents before restriction.

There is a useful check on the equivariance in this proof. A projection commuting with the group commutes with the generic matrix substitution, since the identity holds on the dense set of invertible matrices and both sides are polynomial in the matrix entries. It therefore commutes with taking any coefficient. In particular a component with strictly dominating shape cannot reappear in the diagonal block after applying a tableau operator. For background on the representation theory used here see \cite{FH,Fulton} on Schur modules and characters.

\subsection{Compatible tilings and binary tables}

\textbf{Addition.} For fixed alphabets the tilings through any chosen degree can be required to have the following two properties.

\begin{enumerate}
\item The multiset union of two roots is a root whenever their degrees add to at most the chosen bound.
\item A root containing $(1,1,1)$ remains a root on removing one such occurrence.
\end{enumerate}

Use the lexicographic cell-count order in the rule above. Select as roots the first nonzero monomials of highest weight polynomials of each weight, allowing all nonzero such polynomials. Row reduction shows that there are exactly as many distinct first positions as the dimension of that space, and that evaluation of coefficients at those positions is an isomorphism onto the coordinate space on these positions.

Use the inner product on the symmetric power induced from the tensor power. Monomials are orthogonal with positive squared norms. The summands in \eqref{eq:tile2} for distinct shapes are orthogonal by unitary invariance and inequivalence. At the given weight, projecting the selected monomials onto the highest space therefore gives a basis by the coefficient isomorphism. So these roots work in the basis construction.

A highest polynomial is invariant under upper unitriangular changes in each alphabet. Products retain this property. The first monomial of a product is the product of the first monomials because lexicographic order respects addition. Also, if the first monomial contains the variable indexed by $(1,1,1)$, every monomial does. This variable itself is invariant, so division by it preserves invariance by cancellation. The resulting weight is automatically dominant as the weight of a highest vector. This proves both properties.

In particular, for fixed tails and three first parts each growing by one, the increase in multiplicity counts exactly the new roots avoiding $(1,1,1)$, using compatible tilings. The two conditions are purely on multisets and can be imposed in the finite search. They need not hold for an unconstrained choice.

\textbf{Binary version.} Require all triples within a table to be distinct. Reject outputs with a repeated triple and otherwise use precisely the same rules. Then the root count at shape $(\lambda,\mu,\nu)$ is $g_{\lambda,\mu,\nu^{\mathsf t}}$, where the last partition is transposed. Use the exterior power in place of the symmetric power. Simultaneous invariants become the sign component and twisting the last Specht module by sign transposes its partition. The basis lemma and block proof are unchanged. Reordering exterior factors can produce cancellation, but every nonzero coefficient still gives an allowed output. Thus Hall's theorem works with the stated, possibly larger, lists. No signs are needed to construct the tiling. The addition conditions above concern the multiset version only.

\subsection{Two algorithms for choosing the roots}\label{sec:algorithm}

The existential construction separates the choice of roots from the matching. We describe two ways to perform the first step. They need not choose the same root set.

\begin{proposition}[Elimination by content]\label{prop:elim}
Order the decreasing margin triples in any linear extension with strictly dominating triples first. At the current weight, form the vectors supplied by the earlier roots at all their places of that content. Row reduce the matrix having these vectors as rows in the table basis. Take the coordinate tables in the nonpivot columns as the new roots. This procedure gives roots that admit a tiling of the entire table universe in either version.
\end{proposition}
\begin{proof}
Inductively assume that the projections of the previously selected roots onto their own highest spaces are bases. Their vectors at the new weight lie in the sum of strictly dominating isotypic spaces at that weight. Indeed the earlier root has no component of the current shape, and an incomparable shape cannot contribute the current content. The triangular argument in Theorem~\ref{thm:tiling} gives a basis of this sum. Coordinate units in nonpivot columns complement the row space. Projection to the remaining summand therefore takes them to a basis of the required highest space. This proves the induction, including the first weight, where there are no earlier rows. The same support matching as in the proof of the theorem then fills all places, even those of nondecreasing or unordered content omitted during root selection.
\end{proof}

This algorithm avoids backtracking by using exact coefficients. One can also search using just the sets of allowed outputs. Process decreasing weights in the same order, keeping the earlier roots fixed along each search branch. At a given weight, match the inherited places to distinct outputs. Every table still unused at that content must become a root. Indeed any remaining source would have to have the current shape, and the only place of that shape at its own content outputs the root itself. Consequently it suffices to branch on the attainable \emph{sets} of occupied tables.

\begin{lemma}[Exchanges of occupied sets]\label{lem:exchange}
Let a bipartite graph admit a matching saturating its left side. From any such matching, all attainable sets of matched right vertices can be reached by flipping alternating paths having both endpoints on the right. When searching for sets, one representative matching per set suffices.
\end{lemma}
\begin{proof}
Compare the present matching with any matching having the desired right set. In their symmetric difference the cycles do not affect occupancy. Each path has both endpoints on the right because every left vertex is saturated in both matchings. The endpoints are occupied on opposite sides of the set difference. If the sets differ, flipping such a path decreases their symmetric difference by two. Any alternating path with the same endpoints makes the same change of set. After replacing a matching by another representative of its set, compare again with the desired matching to continue the argument.
\end{proof}

This justifies finding one path to each reachable free endpoint for each occupied starting point. Future weights depend only on the selected roots, since different weights have disjoint output sets. If an inherited matching is impossible the branch dies. At least one branch succeeds by the theorem. This is the search implemented in the accompanying small-instance solver. It uses no character evaluations. Its search checks only the restricted decreasing universe above the requested weight. For an arbitrary proposed set of roots the extension to all ordered contents requires additional matching tests. Proposition~\ref{prop:elim} guarantees these tests succeed for its own choices.

\subsection{Which root sets extend?}

The following test separates two possible meanings of a locally admissible root. A matching test for a \emph{fixed} proposed set is exact. The projection test used for existence can be more restrictive, even on multisets where all relabeling coefficients are nonnegative.

Let $\mathcal R$ be a collection of dominant tables. For a content $v$ and a subset $B$ of the tables of that content, let $d_v(B,T)$ count places of $T$ of content $v$ whose whole allowed output set is contained in $B$. A place with no output is included even for $B=\varnothing$. Write $N_v$ for the number of tables of that content.

\begin{proposition}\label{prop:hall}
The set $\mathcal R$ is exactly the set of roots of a tiling if and only if for every content $v$ the total number of places of content $v$ from $\mathcal R$ is $N_v$ and
\[
 \sum_{T\in\mathcal R}d_v(B,T)\le |B|
\]
for every $B$ of that content.
\end{proposition}
\begin{proof}
Each place counted on the left must consume an element of $B$. Conversely take any set of places at $v$ and let $B$ be the union of their output sets. The inequality gives Hall's condition for these places. The resulting matching saturates both sides by equality of their sizes. Take the matchings independently over $v$.
\end{proof}

Even when $\mathcal R$ is given implicitly by a test on one table, there can be many sets $B$ to check. The point of the highest weight construction is that independence certifies all these inequalities at once.

\begin{example}[An admissible root with zero projection]\label{ex:strict}
Take two letters per axis, degree four, and the following twelve roots, writing one table in each entry of the array.
\[
\begin{array}{ll}
111\ 111\ 111\ 111 & 111\ 111\ 112\ 121\\
112\ 112\ 121\ 121 & 111\ 111\ 111\ 212\\
111\ 111\ 111\ 221 & 111\ 111\ 121\ 212\\
111\ 112\ 122\ 211 & 111\ 121\ 122\ 211\\
111\ 112\ 211\ 212 & 111\ 111\ 211\ 222\\
111\ 121\ 211\ 221 & 111\ 122\ 211\ 222
\end{array}
\]
Here is a reproducible finite certificate procedure for this small list, implemented by the accompanying script \texttt{strict.py}. For every triple of contents $(i,4-i),(j,4-j),(k,4-k)$ with $0\le i,j,k\le4$, build the output lists by row permutations. Process the places one by one. Search their edges in increasing order of the sorted output words, displacing any occupant recursively until a free output is reached, and visiting each output at most once per new place. Check equality of the final output set with the independently generated list of all multisets at those margins. The test succeeds at all $125$ contents, using $330=\binom{11}{4}$ outputs in total.

Now consider $111\ 111\ 211\ 222$. On the first axis, the two nonempty lines have totals $3,1$ with two occurrences at the later level. With those line sums fixed, the degree-two polynomial in the two later-to-earlier ratios from Section~\ref{sec:support} must be of the form $a z_1^2+b z_1z_2$. Applying $\partial_{z_1}+\partial_{z_2}$ forces $a=b=0$ in a highest vector. Thus the coordinate vanishes throughout the highest space. By orthogonality, the root has zero projection onto that space. This certifies that the projection criterion misses some admissible root sets.
\end{example}

\subsection{Additive excess and more than three axes}\label{sec:sum}

Let $x,y$ be shape triples of possibly different sizes in one choice of alphabets, padding parts by zero, and use the compatible multiset roots above. Denote their sets by $X,Y$, and those at $x+y$ by $Z$. Suppose $X,Y$ are nonempty. Let $P$ be the last table of $X$ and $Q$ the first of $Y$ in the common cell-count order. Then
\[
 X+Q\ \subseteq Z,\qquad P+Y\ \subseteq Z,\qquad
 (X+Q)\cap(P+Y)=\{P+Q\}.
\]
Indeed the first set ends and the second begins at $P+Q$. Thus the excess $g(x+y)-g(x)-g(y)+1$ counts just those roots of $Z$ left after omitting these two translated sets. Here $g(x)$ abbreviates the coefficient at a triple. The ordinary semigroup property is classical \cite{CHM}. The root construction additionally specifies which tables to retain. The use of extrema still requires global information. For $x=y=((6,3),(6,3),(6,3))$ the multiplicities are $2,2,4$ respectively, leaving one table.

The same proof of Theorem~\ref{thm:tiling} works for any positive number of axes. Use simultaneous invariants or the sign component of the corresponding tensor powers. The multiplicity is
\[
 \dim\operatorname{Hom}_{S_n}\left(\epsilon,
      [\lambda^{(1)}]\otimes\cdots\otimes[\lambda^{(d)}]\right)
\]
where $\epsilon$ is trivial for multisets and sign for sets. Each axis contributes one leading-minor argument, and any componentwise dominance order still gives the triangular comparison. With two axes this gives the ordinary or dual Cauchy census. It does not specify the classical insertion map. Even a single forced tile can be very large. In the full multiset problem on three alphabets of size $n$ the table consisting of $n$ copies of $111$ is forced, and it has $\binom{2n-1}{n}^3$ places. Thus the theorem alone gives no polynomial-time verifier for its root count.
\section{Binary tables within two layers of the minimum}\label{bin:section}

For a set of lattice points with given margins, consider the sum of all
coordinates of its points.  At minimum sum in the octant the entire
interior of a simplex is occupied.  Only the last layer is variable.
One step above the minimum, holes in the interior and points above
the last layer become possible.  Two steps above, two of the moves
used to repair a table can have the same direction and change exactly
the same two marginal entries.  We give a positive rule that includes
this case.  Its objects are individual tables, sometimes with two
marks.  Testing an object uses moves on at most two points at a time.

\subsection{Notation and scope}

Use zero-based indices throughout the binary constructions.  Let
$w=(\lambda,\mu,\nu)$ be three partitions of $n\ge1$, and take the
three side lengths of a box to be their lengths.  Trailing zeros and
a correspondingly larger box are allowed.  A binary table is a set
of distinct cells $(x,y,z)$ in this box.  Its margins are the three
lists of level sizes, so for instance $\lambda_i$ is the number of
cells with $x=i$.  Write $\mathcal T(v)$ for the tables of margins $v$
and $N(v)$ for their number.  We keep the box fixed when changing the
margins, which may then fail to be partitions.  A negative entry gives
the empty set.  The coefficient to be counted is
\[
 G(w)=g_{\lambda,\mu,\nu^{\mathsf t}}.
\]
For an ordinary Kronecker query, conjugate any one input, or all three,
before applying the rule.  The equivalence follows from symmetry and
the two sign twists.

A \emph{label} $a$ specifies an axis and two consecutive levels $i,i+1$
on it.  We also write $a$ for the vector adding one to entry $i$ and
subtracting one from entry $i+1$ of that margin.  A \emph{raise} of
label $a$ moves an occupied cell at $i+1$ into a vacant cell at $i$,
holding its other two coordinates fixed.  The reverse operation is a
\emph{drop}.  The two fixed coordinates specify a line.  In particular,
a raise changes $v$ to $v+a$.  Give each cell cost $x+y+z$.  The total
cost is
\[
 E(v)=\sum_i i(v^{(1)}_i+v^{(2)}_i+v^{(3)}_i),
\]
where absent entries are zero.  Write $E_0$ for the sum of the $n$
smallest costs in the box, with repetitions.  For complexity bounds
we use the original lengths or padding to at most $n$ levels.  Extra
empty levels can always be removed for these algorithms.  Indeed
an upward shift feasible on an enlarged box cannot use any label
crossing into an empty suffix, by summing the shifted margin over
that suffix.  If the box has fewer
than $n$ cells the answer is zero by the exterior power description
below.

\begin{theorem}\label{bin:main}
Suppose
\begin{equation}\label{bin:three}
 \mathcal T(w+a+b+c)=\varnothing
 \qquad\text{for every three labels, allowing repetitions}.
\end{equation}
The rule of Section~\ref{bin:rule} counts $G(w)$.  Each object uses
$O(n\log(n+1))$ bits and can be checked in polynomial time in $n$.
In particular, the rule applies to every triple with
$E(w)\le E_0+2$.
\end{theorem}

A sufficient test for \eqref{bin:three} asks for infeasibility at
each indicated shift even with real cell entries in $[0,1]$.  There
are polynomially many rational linear programs of polynomial size
in unary encoding.  A fractional table of mass $n$ costs at least
$E_0$, by filling the cheapest cells first.  Each raise lowers cost
by one.  This proves the assertion about energy and gives a
polynomially recognizable family on which the coefficient, extended
by zero off the family, belongs to $\sharpP$.  The integer condition
itself suffices for the counting identity.

For context, a set closed downward in the coordinatewise order is
called a pyramid.  Ikenmeyer, Mulmuley and Walter
\cite[Lemma~2.6, Corollary~2.7 and Lemma~3.4]{IMW}
bound the coefficient between the number of pyramids and the number
of binary tables.  In their simplex-like case the two counts agree.
The dual Schur identity giving the binary upper bound also appears in
Pak and Panova \cite[Theorem~8.1]{bin-PP}.  Avella-Alaminos and
Vallejo \cite[Theorem~4.2]{AV} decompose three-dimensional binary
tables by a correspondence involving tableaux.  Our question here is
how to select and mark tables of the given margins when some tables
are no longer pyramids.  The proof identifies individual pairs of
failed tests with the terms of order two in a Weyl denominator.

\subsection{A test on each label}\label{bin:rule}

Use the following three lexicographic orders on lines.  The same
order applies at every level of an axis.
\[
\begin{array}{c|ccc}
 \text{axis}&x&y&z\\ \hline
 \text{key}&(y,-z)&(z,-x)&(x,-y)
\end{array}
\]
In particular, increasing $y$ comes before any comparison of $z$
on an $x$-line.  Order the labels themselves by axis and then level.

For $B\in\mathcal T(w+a)$ select a drop of label $a$ as follows.
\begin{enumerate}
\item If $B$ has no $a$-raise, drop on its first available line.
\item Otherwise perform its unique $a$-raise to obtain $F$.  Number
the available $a$-drop lines of $F$ in order from one.  Let $s$ be
the position of the line just used.  Return to $B$ and drop on the
line of index $f(s)$ in the list for $F$, where
\[
 f(1)=2,\qquad f(2)=3,\qquad f(s)=1\quad(s\ge3).
\]
\end{enumerate}
The existence and uniqueness assertions in these instructions follow
in Lemma~\ref{bin:graph}.

\begin{definition}
A label $a$ is a \emph{hit} at $A\in\mathcal T(w)$ if the selected
drop at some $B\in\mathcal T(w+a)$ gives $A$.  To test this, try each
$a$-raise of $A$ and see whether the selection returns to $A$.
Let $h(A)$ denote the number of labels that are hits.
\end{definition}

Count precisely the following objects.
\begin{itemize}
\item A table without hits, unmarked.
\item A table with an unordered pair of distinct marked hits, neither
of them the first hit at that table.
\end{itemize}
For a canonical encoding list the cells in increasing lexicographic
order, use one bit to signal the marked case and give the two labels
in increasing order, filling unused slots with zeros.  All entries
have fixed widths for the given input.  The number of labels is
linear in $n$ for the original box.  At most $n$ raises need to be
tried per label, and the line lists are obtained by sorting and testing
occupancy.  This proves the witness bounds.

\begin{example}\label{bin:sample}
For margins $(4,2),(3,3),(3,2,1)$, the minimum is $7$ and the energy
is $9$.  The margin obtained by raising twice on the first two
$y$-levels is feasible.  Of the ten tables, six have one hit and three
have two.  The sole object is the unmarked table
\[
 \{000,001,010,011,100,112\},
\]
where each string denotes a triple of digits.  For
$(3,3),(3,3),(3,3)$ the four hit counts are $1,1,1,3$.  The table
with three hits contributes one marked object.
\end{example}

\subsection{From the character to two incidence identities}

Distinct labels are \emph{compatible} if they are on different axes
or their two pairs of levels are disjoint on the same axis.
Under \eqref{bin:three} we have
\begin{equation}\label{bin:weyl}
 G(w)=N(w)-\sum_a N(w+a)
       +\sum_{\substack{a<b\\\text{compatible}}}N(w+a+b).
\end{equation}
Indeed, take complex vector spaces $X,Y,Z$ with bases the levels of
the three axes.  The weight multiplicities in
$\bigwedge^n(X\otimes Y\otimes Z)$ are the binary counts by the
exterior monomial basis.  Taking the sign component for simultaneous
permutation of positions in the three tensor powers gives this
exterior power.  By Schur--Weyl duality its multiplicity at highest
weight $w$ is the multiplicity of sign in the triple Specht product,
which equals $G(w)$.

Multiply the character by a factor $\prod_{i<j}(1-x_j/x_i)$ on the
first alphabet and the corresponding factors on the other two.
On extracting the coefficient at $w$, the alternant formula for Schur
functions leaves exactly the highest weight multiplicity.  Indeed,
a permutation of a strictly decreasing staircase-shifted weight
is strictly decreasing only in the original order.  A chosen term
$-x_j/x_i$ raises the requested table weight by $j-i$ consecutive
simple labels.

To see that shifts of total length at least three contribute nothing,
suppose that a table occurs at $v=w+\sum_a k_a a$ for nonnegative
integers $k_a$ of positive sum.  The simple difference vectors are
independent and $w$ is dominant.  Consequently
\[
 \sum_a k_a\langle v,a\rangle
   =\|v-w\|^2+\langle w,v-w\rangle>0.
\]
At some used label the earlier level therefore has more cells than
the later one.  Dropping on an available line reduces that $k_a$ by
one.  From length at least three this argument reaches a forbidden
triple shift.  At length two the choice of two adjacent simple
factors on one axis cancels the choice of the single factor spanning
the same steps.  A simple factor cannot be chosen twice.  The
remaining choices give \eqref{bin:weyl}.

We will prove
\begin{align}
 \sum_{A\in\mathcal T(w)}h(A)&=\sum_a N(w+a),
 \label{bin:one}\\
 \sum_{A\in\mathcal T(w)}\binom{h(A)}2
   &=\sum_{\substack{a<b\\\text{compatible}}}N(w+a+b).
 \label{bin:two}
\end{align}
The left side of \eqref{bin:two} includes every unordered pair,
even a pair containing the first hit.  Once both identities are
proved, the contribution of a table in \eqref{bin:weyl} becomes
$1-h+\binom h2$.  For $h=0$ it is one, and for $h>0$ it is
$\binom{h-1}2$.  These are precisely the prescribed marks.

\subsection{Why the repeated move uses a triangle}

\begin{lemma}\label{bin:graph}
For each label $a$, the selected drops give a bijection from
$\mathcal T(w+a)$ to the tables where $a$ is a hit.  When a table has
two $a$-raises, perform both and number the available $a$-drop lines
in the result.  The table has an $a$-hit exactly when the two used
positions form an edge of
\begin{equation}\label{bin:star}
 \{\{1,j\}:j\ge2\}\ \cup\ \{\{2,3\}\}
\end{equation}
on that list.
\end{lemma}

\begin{proof}
At $B$ the difference of the two level sizes is at least two.  It
equals the number of available drops minus the number of raises,
so there is a drop.  There cannot be two raises of this label in
$B$, since their lines are disjoint and would give a triple shift.
With no raise, the selected drop creates exactly one raise and hence
recovers its own preimage uniquely.

With one raise, the table $F$ in the second instruction has no
further raise of any label.  The level difference there is at least
four.  Every line of its list except line $s$ is still available
in $B$.  The selected drop creates a table with two raises of this
label.  Performing both recovers $F$ and the unordered pair
$\{s,f(s)\}$.  As $s$ runs over the list, these pairs give each edge
in \eqref{bin:star} exactly once.  In particular the first three
positions use the cyclic order $1,2,3,1$.  Sending the second position
straight back to the first would have counted one table twice.
\end{proof}

This proves \eqref{bin:one}.  We record the feature of the triangle
that controls the interaction between two axes.

\begin{lemma}\label{bin:consecutive}
Distinguish two consecutive positions $t,r$ in the list, with
$t<r$.  Among the remaining positions the neighbors of $r$ in
\eqref{bin:star} consist of precisely the first remaining position.
\end{lemma}
\begin{proof}
If $r=2$ this position is three.  If $r=3$ its neighbor two has been
excluded and one remains.  For $r>3$ its only neighbor is one, which
is still present.
\end{proof}

\subsection{Mapping pairs of hits to twice-raised tables}

Fix two hits at $A$.  A label that is a hit can have one or two
raises, and we use \emph{all} its available raises when looking for
a disjoint pair.  In this discussion disjointness refers to the sets
of cells involved in the two moves.  Three disjoint raises are
impossible by \eqref{bin:three}.  Every table $D$ at a shift by two
labels has no further raise and hence is closed downward in all
three coordinates.

\paragraph{One axis.}
Raises for distinct labels on the same axis cannot share a cell.
At a shared level of adjacent labels a common cell would have to be
both occupied and vacant.  Thus neither hit has two raises, since
otherwise we would have three disjoint raises.  Perform the two
raises to form $D$.

Adjacent labels cannot both hit.  Subtract the level offset and
write the raises as $1\to0$ on line $P$ and $2\to1$ on line $Q$.
In $D$, among these three levels, $P$ contains just $0$ and $Q$
contains $0,1$.  Indeed on $P$ the cell at $1$ has been vacated,
which excludes the cell at $2$ by downward closure, and the cell at
$1$ on $Q$ forces the cell at $0$.  After just the first raise,
both $P$ and $Q$ admit the reverse drop of the first label.
Selecting $P$ requires $P$ earlier than $Q$.  After just the other
raise the second label can drop on either line, requiring $Q$ earlier
than $P$ in the very same order.  This is impossible.

For disjoint pairs of levels the drop lists do not affect one
another.  From any $D$ of the indicated shifted weight, take the
first drop on each list.  The two corresponding raises are the only
ones of their respective labels and the selections both return to
the constructed table.  This is the unique inverse on that axis.

\paragraph{Two axes.}
Cyclically name the axes so that the labels lie along $x,y$, in that
cyclic order.  They need not be in label order for this step.  For
each fixed $z$ use local coordinates $00,10,01,11$ on the square
formed by the two level pairs.  The first digit increases along $x$,
the second along $y$.  A raise on one axis can intersect at most
one of two raises on the other axis.  For instance, the fixed $x$
coordinate of a $y$-raise allows it to share only a source or only
a destination with the $x$-raises.  A shared source and destination
in different moves would also contradict occupancy.

If possible perform a disjoint pair, one of each label, to form $D$.
We prove below that there is at most one such pair.  If none exists,
both hits have just one raise.  Their two sources coincide or their
two destinations coincide.
\begin{itemize}
\item With common source $11$, the cells $01,10$ are empty.  If
$00$ were occupied, after the $x$-raise the drop from $00$ would
precede the required return drop from $01$.  The return must be the
first one since the original table had only one $x$-raise of this
label.  Thus $00$ is empty.
\item With common destination $00$, the cells $10,01$ are occupied.
If $11$ were empty, after the $y$-raise the drop from $10$ would
precede the required drop from $00$ in order $(z,-x)$.  Thus $11$
is occupied.
\end{itemize}
In both cases replace $11$ by $00$.  This can be accomplished by
raising once on each axis in either order.  In the common destination
case first fill $00$ and then fill the newly vacated cell from $11$.
The resulting $D$ has the desired margins.

\subsection{Recovering two hits from the shifted table}\label{bin:inverse}

Fix $D\in\mathcal T(w+a+b)$ for labels along $x$ and $y$.  Write
$P,Q$ for its ordered lists of $x$- and $y$-drops of the given labels.
Each has at least two elements since the level differences are at
least two.  An original drop outside the indicated squares is
unaffected by a drop on the other axis.  Inside the squares we need
to track which line of a move remains available when the other move
is made first.

Write the four occupancies as a matrix with rows indexed by the
local $y$ level and columns by the local $x$ level.  Downward closure
leaves four patterns besides the empty and full squares.  The
following display records every possible first drop within such
a square.  A blank possibility is denoted by a dash.
\[
\renewcommand{\arraystretch}{1.55}
\begin{array}{ccc}
\toprule
 D\text{ on the square} & \text{after an }x\text{-drop}
                         & \text{after a }y\text{-drop}\\
\midrule
 \left(\begin{smallmatrix}1&0\\0&0\end{smallmatrix}\right)&
 \left(\begin{smallmatrix}0&1\\0&0\end{smallmatrix}\right)&
 \left(\begin{smallmatrix}0&0\\1&0\end{smallmatrix}\right)\\
 \left(\begin{smallmatrix}1&1\\1&0\end{smallmatrix}\right)&
 \left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)&
 \left(\begin{smallmatrix}1&0\\1&1\end{smallmatrix}\right)\\
 \left(\begin{smallmatrix}1&1\\0&0\end{smallmatrix}\right)&
 \text{---}&
 \left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)
 \ \text{or}\
 \left(\begin{smallmatrix}1&0\\0&1\end{smallmatrix}\right)\\
 \left(\begin{smallmatrix}1&0\\1&0\end{smallmatrix}\right)&
 \left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)
 \ \text{or}\
 \left(\begin{smallmatrix}1&0\\0&1\end{smallmatrix}\right)&
 \text{---}\\
\bottomrule
\end{array}
\]

For $p\in P$ and $q\in Q$ define the \emph{continuation} of one after
the other as follows.  If they act in separate locations the original
line remains available and is the continuation.  If they act on the
same square it must be one of the first two patterns.  For a single
cell the second move follows the cell to its new line, ending at
$11$.  For a single vacancy the second move follows the vacancy,
ending with $00$ vacant.  Thus either order gives the same final
table.  In the last two patterns only one axis originally admits
drops there.  A drop on it creates a raise and a drop on the other
axis.  The new drop is \emph{not} a continuation.

Since the slices of $D$ are nested as $z$ increases, the two different
two-cell patterns cannot both occur on these fixed pairs of levels.
This proves the promised uniqueness of the disjoint pair.  Indeed,
if both labels had two raises at $A$, take a disjoint pair to form
$D$.  Reversing the $y$-raise alone from $D$ must create an
$x$-raise, since after performing just one of two $x$-raises at $A$
the other remains available.  Similarly the reverse $x$ move must
create a $y$-raise.  The last two rows of the display would both be
needed.  Hence at most one label has two raises.  If it has two, the
other raise intersects at least one of them by \eqref{bin:three} and
at most one by its fixed coordinate.  This leaves exactly one
disjoint choice.

\begin{proposition}\label{bin:recover}
Take the first $q\in Q$.  Make that drop and then take the first
among the continuations of $P$, ignoring any newly created drop.
The result is the unique table with the two specified hits mapping
to $D$.
\end{proposition}

\begin{proof}
Call the original line of the second move $p\in P$.  First note that
the order of the continuations of $Q$ after any drop $p$ is unchanged.
Only the first two patterns of the display can change an original
line.  Its key $(z,-x)$ then changes by one in the second coordinate,
and there is no competing original line at that adjacent position.
We do not assume that the order of $P$ is preserved.

For any preimage the preceding construction of $D$ reverses along
two original lines with their continuations.  In the intersecting
cases this follows from the first two patterns.  In the disjoint
case the two moves still use their original cells.  If neither
move creates a raise of the opposite label, each hit must use the
first drop after the opposite move.  This forces the first $q$ by
order preservation and the first continued $p$ by the selection
rule.  Conversely these choices give the two hits, and the forward
construction uses the same disjoint pair or the same square.

It remains to prove necessity and sufficiency when one move creates
a raise on the other axis.  The two original lines are then in
separate locations.  The axis with this new raise has two raises
in the final table, since the move on its continued line contributes
another.  The opposite axis has just one.  We check the two possible
patterns individually.

\paragraph{A $y$-drop on the square occupied at $00,10$.}
The single $y$-hit forces $q$ to be first among $Q$.  In particular
it uses $10\to11$, since this precedes $00\to01$ at the same $z$.
The resulting square is occupied at $00,11$.  Raising its new $x$
line gives the square $00,01$.  At this twice-$x$-raised table the
$x$-drop list is $P$ with two lines inserted, at the lower and higher
$y$ levels respectively, both at the current $z$.  Write $t,r$ for
their positions.  The line used to obtain $00,11$ from $00,01$ is
$r$, the later of the two.

These positions are consecutive in the order $(y,-z)$.  In fact at
the lower $y$ and smaller $z$ both $x$ levels were already full in
$D$.  At the higher $y$ and larger $z$ both were empty.  Those are
exactly the possible intervening lines, and none admits an $x$-drop.
By Lemma~\ref{bin:consecutive}, the pair consisting of $r$ and an
original line of $P$ gives an $x$-hit precisely when the latter is
the first of $P$.  These original lines have not changed.

\paragraph{An $x$-drop on the square occupied at $00,01$.}
The $x$-hit is single, so it must use the first continuation of $P$.
On the indicated square this requires $00\to10$, since the other
choice is later and neither is affected by $q$.  The resulting square
is $10,01$.  Raising its new $y$ line gives $00,10$.  There are two
inserted $y$-drop lines in the list for that twice-raised table.
They are consecutive in $(z,-x)$, and the line at smaller $x$ comes
last.  This last line is the one already used to obtain $10,01$.
Lemma~\ref{bin:consecutive} again requires exactly the first original
line of $Q$ for the other line of the pair.

In both cases the graph tests an unordered pair.  The selected drop
giving the hit may come from undoing either of the two raises.
The disjoint raises used in the forward construction are the
reverses of the two drops on the separate locations.  This proves
that the prescriptions are inverse.
\end{proof}

Together with the argument on one axis, Proposition~\ref{bin:recover}
proves \eqref{bin:two}.  Equations~\eqref{bin:weyl}--\eqref{bin:two}
now prove Theorem~\ref{bin:main}.

\subsection{Large counts with two raises of one label}

Take $m\ge1$, put $L=3m+6$ and fill all cells of cost less than $L$.
To form a table $B$, include the following cells of cost $L$.
\begin{itemize}
\item Take $(0,i,L-i)$ for $i=0,1,2,4,8$.
\item For $i=4,8$ also take $(1,i-1,L-i)$ and $(1,i,L-i-1)$.
\item For each $u+v+w'=m+1$ in nonnegative integers with $u\ge1$,
translate either the three even permutations of $(0,1,2)$ or the
three odd permutations by $(3u,3v,3w')$.
\end{itemize}
The translated sets are disjoint by the quotient triples on division
by three, and their first coordinates are at least three.  Either
parity gives the same margins.

Drop the cells $(0,i,L-i)$ for $i=4,8$ to the next $x$ level.
The margins remain partitions since $B$ was closed downward and
the first two $x$ levels differed in size by at least five.  Indeed
each of the five listed cells at $x=0$ admitted a drop.  Only the
two reverse raises are now possible, as the other predecessors of
the two new cells were included explicitly.  In the $x$-drop list
of $B$ the two chosen lines both follow the first three and therefore
do not form an edge of \eqref{bin:star}.  This yields at least $2^K$
unmarked objects at exact excess two, where
\[
 K=(m+1)(m+2)/2,\qquad n=\binom{L+2}{3}+9+3K.
\]
All three lengths grow, and this lower bound is
$2^{\Omega(n^{2/3})}$.

\section{Prescribed excess and the hardness of exact counting}\label{bin:xray}

One can put the entire excess into a deficit on a single level.
This gives an unbounded family with a direct ballot rule.  It also
allows a reduction that keeps the energy excess fixed in advance.

\subsection{Holes on the first level}

Use the whole nonnegative octant, with zero padding on all margins.
For $L\ge1$ write
\[
 n=\binom{L+2}{3}+q,\qquad 0\le q<\binom{L+2}{2},\qquad
 b_i=\binom{L-i+1}{2}\quad(0\le i\le L).
\]
Take $b_i=0$ beyond $L$.  The filled region of cost below $L$ has
margin $b$ on every axis.  Let $E_*$ be the cost of that region plus
$qL$, the minimum for $n$ cells in the octant.  Suppose
\begin{equation}\label{bin:deficit}
 E(w)=E_*+t,\qquad \lambda_0=b_0-t,\qquad t\ge1.
\end{equation}
Denote by $a$ the label raising $x=1$ to $x=0$.

\begin{lemma}\label{bin:two-terms}
Under \eqref{bin:deficit} one has
$G(w)=N(w)-N(w+a)$.  Every table at $w$ has exactly $t$ holes
in the filled region, all of the form $(0,j,L-1-j)$.  Its additional
cells all have cost $L$ and $x\ge1$.  The same description with
$t-1$ holds at $w+a$.
\end{lemma}
\begin{proof}
Relative to $E_*$ each missing cell of cost $s<L$ costs $L-s$
and each cell of cost $s>L$ costs $s-L$.  At least $t$ cells are
missing at $x=0$.  Equality in the budget forces the asserted
description, including the absence of additional cells at $x=0$.

In the Weyl denominator expansion let the total shift length be
$e$ and the increase of the first $x$ entry be $u$.  Any contributing
table has excess $t-e$ and at least $t-u$ holes.  Thus $e\le u$.
Only a factor starting at $x=0$ contributes to $u$, by one unit,
whereas every factor costs at least one.  Equality requires all
chosen factors to be the single simple factor at $a$, usable at
most once.  The same budget argument applies at this shift.
\end{proof}

\begin{proposition}\label{bin:ballot}
On the family \eqref{bin:deficit}, a positive rule uses a subset of
the cost-$L$ layer with $x\ge2$ and a ballot word of length at most
$L$.  It gives polynomial witnesses in unary encoding.
\end{proposition}
\begin{proof}
Choose the subset with $x$ counts $\lambda_i-b_i$ for $i\ge2$.
Reject any impossible counts.  Subtract its $y,z$ counts and $b$
from the corresponding target margins.  Only the following pairs
of sites remain variable, for $0\le j<L$.
\[
 (0,j,L-1-j)\quad\text{as a hole},\qquad
 (1,j,L-1-j)\quad\text{as an addition}.
\]
Thus residual entries at $y=j$ and $z=L-1-j$ must agree and be
in $\{-1,0,1\}$, with zeros beyond these ranges.  A negative entry
forces just a hole and a positive one just an addition.  A zero
allows both or neither.  Let $u,v,p$ count negative, positive and
zero positions respectively.  Put $s=t-u$.  The required number of
additions is $\lambda_1-b_1=v+s$ by total size.  Consequently
\[
 p-2s=L-t-(\lambda_1-b_1)=\lambda_0-\lambda_1\ge0.
\]
Discard $s<0$.  There are $\binom ps$ choices at $w$ and
$\binom p{s-1}$ at $w+a$, using zero for an infeasible binomial
coefficient.  The residual test and the chosen subset are identical
for the two weights.  Their difference counts words on the $p$ zero
positions with $s$ down steps and $p-s$ up steps, never going below
height zero.  Indeed reflecting the prefix through the first visit
to $-1$ bijects the bad words with unrestricted words having $s-1$
down steps.  The inverse reflects through the first visit to $1$,
which exists by the displayed inequality.  Count just the ballot
words for each accepted subset.
\end{proof}

\subsection{Transporting a triangular X-ray instance}

For three integer lists $U,V,W$ indexed from $0$ to $r$, let $T$ count the
subsets of
\[
 \{(i,j,k)\in\mathbb Z_{\ge0}^3:i+j+k=r\}
\]
with those margins.  This is the triangular version of discrete
X-ray counting used by Fischer and Ikenmeyer
\cite[\S6 and Theorem~7.1]{bin-FI}.  Their construction relates the
count to a Kronecker coefficient at minimum cost.  We keep the count
while prescribing a positive excess.

\begin{theorem}\label{bin:hard}
For any $t\ge1$ given in unary one can realize $T$ as $G(w)$ at
excess exactly $t$ over both the octant and the box minima, with
$n=O((r+t+1)^3)$.  For $t\ge2$ a second construction gives $2T$ and
$N(w+2a)=T$.  In particular, at exact excess two, calculation is
$\sharpP$-complete under deterministic polynomial-time Turing
reductions and positivity is NP-complete, in unary encoding.
\end{theorem}

\begin{proof}
Check that the lists are nonnegative, have common total $Q$, have
entry at $i$ at most $r-i+1$, and satisfy
$\sum_i i(U_i+V_i+W_i)=rQ$.  A failed check gives zero.  One can
then replace the instance by the fixed impossible instance at $r=2$
with $U=V=(0,2,0)$ and $W=(2,0,0)$, since this would require
two copies of $(1,1,0)$.

Take $k=1$ for the first construction and $k=2$ for the second.
Set $M=r+2t+4$ and $L=M+r$.  Form a list $(d_j)_{0\le j<L}$
by concatenating $2k$ zeros, $t-k$ copies of $-1$, and $L-t-k$
copies of $1$.  Start all three margins at $b$.  Specify
\begin{align*}
 \lambda_0&=b_0-t,&
 \lambda_1&=b_1+L-t,&
 \lambda_{M+i}&=b_{M+i}+U_i\quad(0\le i\le r),\\
 \mu_j&=b_j+V_j+d_j,&
 \nu_j&=b_j+W_j+d_{L-1-j}&& (0\le j<L),
\end{align*}
padding the input lists by zeros.  Unspecified entries stay at $b$.

These are partitions.  Indeed $b_i-b_{i+1}=L-i$ and
$\lambda_0=\lambda_1$.  At $M+i$ the preceding baseline gap is
$r-i+1$, enough for $U_i$.  In each other margin the first $r+1$
positions have ample slack for both an input increase and a change
of at most two in the added list, since $L=2r+2t+4$.  Later the
only possible increase by two in $d$ is into position $t+k$, well
before the final pair.  In the reversed list an increase is at most
one.  The two end entries of $d$ are zero and one, so all three
margins are positive through level $L-1$.

The common total is $\binom{L+2}{3}+Q+L-2t$.  The cost added by the
input lists is $LQ$, using the moment check.  The other modifications
add
\[
 L-t+(L-1)(L-2t)=L(L-2t)+t.
\]
There is space for $Q+L-2t$ cells at cost $L$ even if the box omits
all three axial endpoints, since $Q\le\binom{r+2}2$ and
$L=2r+2t+4$.  Thus both minima are the same and
\eqref{bin:deficit} holds at the specified excess.

It remains to check that no extra choices enter the subset step of
Proposition~\ref{bin:ballot}.  A chosen cell with $x\ge2$ must have
$x=M+i$, whence $y+z=r-i$.  In particular its $y$ and $z$ are at
most $r$.  At each paired position $(j,L-1-j)$ the contributions of
these cells to the two margins cannot both be nonzero, since
$L-1>2r$.  The same disjointness holds for the prescribed input
lists.  Therefore equality of the two residuals, after canceling
the common $d_j$, requires the chosen subset to realize exactly
$V$ and $W$ on those axes.  Conversely every X-ray solution shifted
by $M$ in its first coordinate works and leaves precisely $d$.

There are $2k$ free positions with $s=k$.  Their ballot count is one
for $k=1$ and two for $k=2$.  For $k=2$ the twice-raised margin
requires no free pairs, giving one completion per solution.  This
proves both identities with polynomial unary output size.

For the complexity assertion use the hardness of three-direction
X-ray consistency and counting of Gardner, Gritzmann and Prangenberg
\cite{bin-GGP}, in the triangular grid formulation of
\cite[\S6]{bin-FI}.  In this formulation the three directions are
the rows, columns and lines of constant coordinate sum, the last
recorded in reverse order.  A rectangular grid can be included by
taking $r$ at least the sum of its two maximum indices and assigning
zero counts to unused rows and columns.  Thus the $k=1$ construction
transports the hard counts and preserves positivity.  Membership
for the whole exact second layer follows from
Theorem~\ref{bin:main}, with the energy equality checked first.
\end{proof}

The second construction separates two issues.  When $T>0$ there
really are tables at a repeated shift.  The count-preserving first
construction does not require that promise.  At larger excess the
reduction uses the special deficit condition.  It gives no rule for
arbitrary triples at those energies.

\section{Splitting the alphabets by fractional feasibility}\label{bin:split}

Another way to obtain polynomial witnesses is to remove a raising
condition whenever its target weight space is known to vanish.
Testing with real arrays makes the resulting choice of blocks
deterministic.  There is no bound here on the total number of
successive raises.

On each axis cut between two consecutive levels if the real table
problem with entries in $[0,1]$ at $w+a$ is infeasible for their
label.  Use all the resulting consecutive blocks.  For a triple of
blocks $I,J,K$ let $r,s,u$ be their lengths and $m=rsu$.  Minimize
and maximize the total in this subbox over the original fractional
table polytope at $w$.  If this polytope is empty return zero.
Otherwise let $D_{IJK}$ be the integers in the closed interval
between the two optima.

\begin{theorem}\label{bin:blocks}
Fix a positive integer $C$.  Suppose that for every block triple
at least one of the following holds.
\begin{enumerate}
\item One length is one.
\item For each $d\in D_{IJK}$ one has
$\binom{m}{d}\le(n+1)^C$.
\item For each $d\in D_{IJK}$ one has
$\min(d,m-d)\le C\lfloor\log_2(n+1)\rfloor^2$.
\end{enumerate}
Then $G(w)$ has polynomial witnesses with polynomial-time verification
on this polynomially recognizable family.  In particular the second
test holds if $m\le C\log_2(n+1)$.  Using the two-row rule of
\cite[Theorem~1.1 and Proposition~6.5]{LP}, one may also allow any
block triple with a side of length two.
\end{theorem}

\begin{proof}
On the weight space at $w$ the raising operators across cuts have
zero target space by the infeasibility test.  Being killed by all
the other simple raising operators means being highest for the
product of general linear groups on the blocks, since these simple
operators generate the strictly upper triangular Lie algebras by
brackets.  Thus we need exactly the block highest weights given by
the consecutive segments of the input partitions.

Write $X_I,Y_J,Z_K$ for the spans of the indicated letters.  The
exterior power of a direct sum decomposes into the direct sum over
degrees $d_{IJK}$ adding to $n$ of the tensor products
\[
 \bigotimes_{I,J,K}
 \bigwedge^{d_{IJK}}(X_I\otimes Y_J\otimes Z_K).
\]
A summand containing weight $w$ has a basis table of that weight,
so its degree in each subbox lies in $D_{IJK}$.  This argument only
uses necessity.  The degree lists admitted by the separate intervals
need not be jointly realizable.

Guess these degrees and three local partitions of each degree, with
lengths bounded by the corresponding block lengths.  The local
multiplicity is $G$ of this triple by the alternating construction.
At each block combine all its incident partitions in a fixed order,
using intermediate shapes and Littlewood--Richardson tableaux with
final shape the given segment of the global weight.  The
Littlewood--Richardson rule accounts for exactly the multiplicities
in the tensor products.  It remains to supply a witness for each
local factor.  Fix the first applicable method in advance.

If one side is a singleton its partition is a row, and the other
two must be conjugate, giving multiplicity one or zero.  Under the
second test the exterior basis of the whole local degree has
polynomial size.  On its prescribed weight form the matrices of the
simple raising operators by single-cell replacements, using the
exterior sign and zero on repetitions.  The dimension of the
simultaneous kernel is computable by exact rational elimination.
The entries are small integers and the minors have polynomial bit
length by Hadamard's inequality.  Choose one positive integer no
larger than the resulting dimension.

For the third test one may replace the degree $d$ by $m-d$ when
smaller.  Indeed for $H=X_I\otimes Y_J\otimes Z_K$,
\[
 \bigwedge^d H\simeq
 (\bigwedge^{m-d}H)^*\otimes\det H.
\]
The determinant contributes powers $su,ru,rs$ on the three groups.
Accordingly, for the first partition $\alpha$ take the reversed
complement $(su-\alpha_{r-1},\ldots,su-\alpha_0)$ after padding.
Use the analogous complements on the other two axes.  Reject
partitions exceeding the respective rectangles, since a level
cannot contain more than the cross-sectional area.  This preserves
multiplicity and leaves a character calculation of size
$k=\min(d,m-d)$.

For completeness there are $\exp(O(\sqrt{k}))$ partitions through
size $k$.  For $k>0$ evaluate the partition generating product at
$e^{-1/\sqrt{k}}$.  Its logarithm is
$\sum_{j\ge1}1/(j(e^{j/\sqrt{k}}-1))=O(\sqrt{k})$, and the cost of
extracting an upper bound through degree $k$ is a further factor
$e^{\sqrt{k}}$.  For each cycle type, memoize the Murnaghan--Nakayama
recursion on subpartitions and suffixes of the cycle list.  Trying
even all subpartitions for each removal keeps the bound
$\exp(O(\sqrt{k}))$ times a polynomial.  The factorial bound on
dimensions and the common denominator $k!$ suffice for polynomial
bit lengths.  Thus under the third test the usual character sum is
computable in polynomial time, and again one guesses an index in
the computed range.  Degree zero contributes one.

Finally, for a two-letter block one can put the sign twist on a
different axis and retain a partition with at most two rows.
The cited forest rule then supplies the local witness.  In all
versions use canonical encodings, a fixed order of blocks and zero
padding.  The number of blocks, the linear programming input sizes
and the total witness lengths are polynomial in $n$.  This proves
the assertion.
\end{proof}

As an example, group levels into pairs $2i,2i+1$ for $0\le i\le M$
on every axis.  Fill every block triple with $i+j+k<M$ completely,
and on each triple with $i+j+k=M$ take the three local unit vectors.
Leave all others empty.  Within a pair the local contributions are
equal or ordered as two and one.  Across successive pairs, the full
blocks in the earlier pair already cover every block location used
in the later one.  Thus the margins are partitions.  Give both levels
of pair $i$ cost $i$ and likewise on the other axes.  The displayed
table minimizes this cost even among fractional tables of the same
mass.  A raise across a pair boundary would reduce it, so every
such boundary is cut.  Each resulting subbox has at most eight
cells.  Nevertheless the first-axis raise from level one to zero
is possible independently in each of the $M+1$ boundary blocks
with $i=0$.

The example uses a minimum-cost face to force a restriction of the
group action.  A related use of extremal faces occurs in
Nwabuisi's realization of Kronecker coefficients inside cubic
plethysm \cite[Theorem~1.1]{VNC}.  The criterion here tests
individual missing weights in the original exterior power and
retains the local multiplicities and their tensor products.

\subsection{Checks of the binary rule}\label{bin:checks}

Two finite checks used opposite enumeration orders.  In the first
we formed tables in cubic boxes, retaining costs up to the indicated
excess over the box minimum.  We grouped them by margins and checked
\eqref{bin:three} by looking up all triple shifts.  Every requested
shift has lower cost, so the cost cutoff loses no shifted tables.
The counts below treat ordered margins with different zero padding
as different instances.
\begin{center}
\begin{tabular}{rrrr}
\toprule
Side & Sizes & Excess at most & Admitted triples\\
\midrule
2 & $1$--$8$  & 4 & 35\\
3 & $1$--$12$ & 4 & 1,553\\
4 & $1$--$16$ & 3 & 24,031\\
\bottomrule
\end{tabular}
\end{center}
Among the $25{,}619$ triples, $2{,}697$ admitted a repeated shift
$w+2a$.  The $23{,}655$ hit pairs included $3{,}855$ involving a
repeated raise.  All matched the compatible second shifts bijectively.
For the $21{,}858$ pairs on different axes we also required, for
each competitor in the two original lists, that the continued
choice precede or equal the competitor after the other drop.
Finite constraint elimination gave one solution in each case.
The marked counts agreed with independent character sums computed
by Murnaghan--Nakayama with the final partition transposed.

The second check started with every nonempty downward-closed set
in the octant of size at most sixteen.  Generate the next size by
adjoining a cell whose immediate predecessors are all present and
merge duplicates.  This is exhaustive by removing a maximal cell.
For every compatible pair with both level differences at least two,
we enumerated two successive drops and retained the resulting tables
with both hits.  We compared them to the inverse construction and
checked recovery of the original set.  This tests the local argument
even without filtering by global feasibility of triple shifts.
Across $28{,}289$ sets and $247{,}335$ label pairs we obtained one
table per pair.  The intersecting cases included $540$ common
sources and $4{,}701$ common destinations.

Finally we enumerated every subset of the triangular grid through
$r=3$, grouping by margins.  This gave $1{,}082$ realizable lists.
For each we checked the lifts at $(t,k)=(1,1),(2,1),(2,2),(5,1),(5,2)$
by independently enumerating the subsets at $x\ge2$ with the given
$x$ counts and trying both completions at each free position.  All
$5{,}410$ comparisons had the predicted multiplicities.  These
computations check the constructions on finite inputs.
\section{The first row and a directed-edge alphabet}\label{sec:edges}
The symmetric and exterior models extract a multiplicity by a highest weight condition. We now use a different extraction. Separating a row gives a factor whose inverse is exactly the alternating correction in a Jacobi--Trudi expansion.

Let $\lambda,\mu,\nu$ be partitions of $n\ge1$. Put

\[
\lambda=(n-k,\alpha),\qquad
\omega_i=\min(\mu_i,\nu_i),\qquad
\delta=|\omega|-\lambda_1.
\]

Use zero padding in all row comparisons. Here $k$ measures the size of one tail and $\delta$ measures the difference between a common diagram size and the chosen first row. A small $k$ permits fast signed computation, whereas the following tableau count can have $k$ of order $\sqrt n$ or more.
\subsection{The edge alphabet}

\begin{theorem}[Directed edges]\label{thm:edges} Suppose $\mu,\nu$ both have $r$ positive parts, $\delta\ge0$, and

\begin{equation}
\omega_i\ \ge\ \max(\mu_{i+1},\nu_{i+1})+\delta
\qquad(1\le i\le r). \label{eq:gap}
\end{equation}

Use as letters all ordered pairs $(i,j)$ from $[r]^2$ except $(1,1)$, ordered lexicographically. Count semistandard tableaux of shape $\alpha$ in this alphabet, with rows weakly increasing and columns strictly increasing. The number of occurrences of letters starting at $i$ minus the number ending at $i$ must be $\mu_i-\nu_i$ for every $i$. The count equals $g(\lambda,\mu,\nu)$.

\end{theorem}
The empty tableau is allowed. Every loop other than the omitted loop is a distinct letter of net weight zero. For example, for $\lambda=(4,2)$, $\mu=\nu=(4,2)$ the alphabet consists of $12,21,22$. The two tableaux have rows $12,21$ and $22,22$. The count is two.

\begin{proof}

Use symmetric functions with Hall scalar product $\langle\ ,\ \rangle$ and internal product $*$, corresponding respectively to character inner product and tensor product for the symmetric group. Ordinary multiplication corresponds to induction from a Young subgroup. We use the Frobenius characteristic, skew Jacobi--Trudi and the Littlewood--Richardson rule as in Macdonald \cite[Ch.~I, Sections 5, 7, 9]{Mac}. The use of the intersection $\omega$ is related to Dvir's recursion, discussed by Bessenrodt and van Willigenburg \cite{BV}.

For $0\le l\le k$ put

\[
W_l=\sum_{\substack{\tau\subseteq\omega\\|\tau|=n-l}}
s_{\mu/\tau}*s_{\nu/\tau}.
\]

This is the characteristic of the $S_{n-l}$-fixed part of $[\mu]\otimes[\nu]$ restricted to $S_{n-l}\times S_l$. Indeed fixing the same irreducible $[\tau]$ on the two sides yields one invariant by self-duality and Schur's lemma. Expanding the first row of the Jacobi--Trudi determinant of $\lambda$ gives
$s_\lambda=\sum_{j=0}^k(-1)^j h_{n-k+j}s_{\alpha/(1^j)}$,
with invalid skew diagrams contributing zero. Frobenius reciprocity and skew adjunction give

\begin{equation}
g(\lambda,\mu,\nu)=
\left\langle s_\alpha,\sum_{j=0}^k(-1)^j e_j W_{k-j}\right\rangle. \label{eq:firstrow}
\end{equation}

In particular $\delta<0$ forces zero.

For a summand of $W_l$, $|\omega|-|\tau|\le\delta$, so \eqref{eq:gap} makes each skew diagram a union of rows with disjoint columns. Their characters are the permutation characters on words with contents $(\mu_i-\tau_i)_i$ and $(\nu_i-\tau_i)_i$. A pair of words has an orbit specified by the table $M=(m_{ij})$ of aligned letter pairs. Its stabilizer is the product of symmetric groups on the cells. Hence its contribution is $\prod_{ij}h_{m_{ij}}$.

As $\tau$ varies the tables obtained are exactly the nonnegative integer arrays of total $l$ with prescribed net weights $\mu_i-\nu_i$, each once. In fact the only possible $\tau$ is

\[
\tau_i=\mu_i-\sum_j m_{ij}=\nu_i-\sum_j m_{ji}.
\]

Then $\omega_i-\tau_i$ is the smaller of the row and column totals. These differences are nonnegative with sum $l-(n-|\omega|)\le\delta$. Condition \eqref{eq:gap} gives $\tau_i\ge0$ and $\tau_i\ge\tau_{i+1}$.

Let $V_l$ be the corresponding sum with $m_{11}=0$. Removing all copies of $(1,1)$ gives $W_l=\sum_{t=0}^l h_t V_{l-t}$. The identity $(\sum_j(-1)^je_jz^j)(\sum_t h_tz^t)=1$ reduces \eqref{eq:firstrow} to $\langle s_\alpha,V_k\rangle$. Young's rule now gives precisely the tableaux in Theorem~\ref{thm:edges}. \end{proof}

Equivalently this is the weight $\mu-\nu$ of the Schur functor of shape $\alpha$ applied to traceless $r$-by-$r$ matrices under diagonal conjugation. The off-diagonal matrix units give the nonzero weights and the trace condition removes one zero weight. For related invariant multiplicities in the rectangular case see Manivel \cite{Man}.

\subsection{Forcing a binary table by the repeated letters}

\begin{theorem}[Forcing binary margins]\label{thm:force} The family in Theorem~\ref{thm:edges} contains, by a count-preserving construction, the numbers of binary matrices with arbitrary prescribed row and column sums. In this construction $k,\delta=\Theta(\sqrt n)$ and each Durfee square has side $\Omega(n^{1/4})$.

\end{theorem}
\begin{proof}
Take equal-total margins for a $p$-by-$p$ binary matrix, $p\ge1$. Rectangular instances can be made square by zero padding. Trivial violations of the size bounds may be tested first. Adjoin $p$ new rows of sum $p$ and add $p$ to every column sum. The new rows are forced. Write $q=3p$ for the total number of row and column vertices after padding, and $T$ for the new total, so $p^2\le T\le2p^2$. Write $d_i$ for the padded row sums on row vertices and the negatives of the padded column sums on column vertices. Thus $\sum_i d_i=0$.

Add a vertex $s$ and $q$ vertices $t_1,\ldots,t_q$. There are $r=2q+1$ vertices, ordered with $s$ first, so the excluded loop is $(s,s)$. Use

\[
\alpha=(q^q,1^{q(q+1)+T}),\qquad
k=|\alpha|=2q^2+q+T,\qquad S=q(q-1).
\]

Here $q^q$ inside a partition means $q$ parts equal to $q$. Prescribe net weights

\[
b_s=r-1+S,\qquad
b_{t_j}=-2q,\qquad
b_i=q-1+d_i
\]

at the distinguished source, the added targets, and the original $q$ vertices, respectively. Their sum is zero.

A tableau of shape $\alpha$ has at least $\ell(\alpha)$ distinct letters by its first column. Hence it has at most $k-\ell(\alpha)=S$ repeats, counting all occurrences after the first of each letter. Since $s$ has only $r-1$ possible outgoing letters, its net weight forces all these letters to occur, all $S$ repeats to be on them, and no incoming letters. Now take the set of all added targets together. Its required net inflow is $2q^2$. At most $q(q+1)$ distinct letters enter this set from outside, and at most $S$ repeats are available. Since $q(q+1)+S=2q^2$, all those letters occur, all repeats enter the set and no letter leaves it. Thus the repeats are entirely on edges from $s$ to the targets.

The edges crossing into the target set use $2q^2$ positions. The $q$ edges from $s$ to the original vertices use another $q$, leaving $T$ positions. The prescribed edges so far contribute net weight $q-1$ at each original vertex. The residual net weights on the original vertices are therefore $d_i$. Their sum over row vertices is $T$, so every remaining edge must go from a row vertex to a column vertex. In particular there are no internal edges among the targets, and each $t_j$ receives one edge from each original vertex and exactly $q$ copies from $s$. The remaining edges occur singly and give a binary matrix with the padded margins.

Conversely every such matrix gives the required letters. Their multiplicities in decreasing order are exactly $\alpha$. There is one semistandard tableau with these multiplicities, since permuting the alphabet weights preserves the Kostka number by symmetry and $K_{\alpha,\alpha}=1$. This proves the count identity at the level of the edge rule.

To realize it by actual partitions, let $b_i^+=\max(b_i,0)$ and $b_i^-=\max(-b_i,0)$. All original $q$ vertices have $b_i\ge0$ since their negative $d_i$ have magnitude at most $2p\le q-1$. Thus $\sum_i b_i^+=2q^2$. Set $\Delta=k-2q^2=q+T$ and define

\[
\omega_i=(r-i+1)\Delta+\sum_{j>i}|b_j|,\qquad
\mu_i=\omega_i+b_i^+,\qquad \nu_i=\omega_i+b_i^-.
\]

For $i<r$, $\omega_i-\omega_{i+1}=\Delta+|b_{i+1}|$, and $\omega_r=\Delta$. Both lists are partitions of the same $n=|\omega|+2q^2$. Now $\lambda=(n-k,\alpha)$ is a partition since $n-k=|\omega|-\Delta\ge q$. Its actual $\delta$ is $\Delta$, and \eqref{eq:gap} holds. We have $n=\Theta(q^4)$ from the staircase term and $\sum_i|b_i|=4q^2$. Each Durfee square contains a $q$-by-$q$ square.

The construction has polynomial unary size. Verification of a tableau in Theorem~\ref{thm:edges} is polynomial and each tableau admits a unique fixed-length encoding with zero padding. Together with Panova's unary hardness result \cite{Panova}, this proves $\#\mathrm P$-completeness under deterministic polynomial-time Turing reductions. The transfer from a feasible-size margin instance itself uses only one coefficient. For another hard family with a positive rule, see \cite{LP}.
\end{proof}

\subsection{Summing common minors without listing the inner partitions}

\begin{theorem}[Small-tail algorithm]\label{thm:small} For arbitrary $\lambda=(n-k,\alpha),\mu,\nu$ there is an exact deterministic algorithm in $\exp(O(\sqrt k))\operatorname{poly}(L)$ bit operations, with $L$ the bit length of explicit lists of parts, even in binary. In particular one tail of size $O(\log^2 n)$ suffices for polynomial time on unary inputs.

\end{theorem}
\begin{proof}
Take $d=\max(\ell(\mu),\ell(\nu))$. Use formal power sums in two alphabets $X,Y$, keeping weighted degrees through $k$ in each. Write $h_s=0$ for $s<0$ or $s>k$ in this computation, and form

\[
B_{ij}=\sum_{c\ge0} h_{\mu_i+d-i-c}(X)h_{\nu_j+d-j-c}(Y)
\qquad(1\le i,j\le d).
\]

Each sum requires at most $k+1$ consecutive values of $c$, starting at $\max(0,\mu_i+d-i-k,\nu_j+d-j-k)$.

By Cauchy--Binet and skew Jacobi--Trudi,

\[
\det B=\sum_{\tau\subseteq\omega}s_{\mu/\tau}(X)s_{\nu/\tau}(Y)
\]

in the truncated ring. Indeed the selected column indices in decreasing order are $c_j=\tau_j+d-j$. Both determinants use this same ordering, so their reordering signs cancel. For $\tau_i>\mu_i$ the first $i$ selected columns are zero in rows $i$ through $d$ of the first determinant, forcing zero. The same applies to $\nu$.

For a partition $\rho$ let $p_\rho$ denote the power-sum monomial and $z_\rho=\prod_i i^{m_i}m_i!$, where $m_i$ is the number of parts equal to $i$. Extract the equal coefficients by

\[
W_l=\sum_{\rho\vdash l}
z_\rho [p_\rho(X)p_\rho(Y)]\det B\ \cdot p_\rho .
\]

This follows from $p_\rho*p_\sigma=\mathbf{1}_{\rho=\sigma}z_\rho p_\rho$. Now use \eqref{eq:firstrow}.

For the cost, the number of partitions of sizes through $k$ is $\exp(O(\sqrt k))$. For $k\ge1$ use the generating product at $x=\exp(-1/\sqrt k)$ and bound its logarithm by $\sum_{m\ge1}\sqrt k/m^2$ using $x^m/(1-x^m)\le\sqrt k/m$. Multiplication by $x^{-k}$ bounds the cumulative count. Hence even dense arithmetic on the two truncated alphabets costs $\exp(O(\sqrt k))$ scalar operations per ring operation. Form $h_s$ by the power-sum formula $\sum_{\rho\vdash s}p_\rho/z_\rho$ and $e_s$ by inserting the sign $(-1)^{s-\ell(\rho)}$.

One may compute the determinant by traces of powers through $d$ and Newton's identities. All coefficients have polynomial bit length in $k+d+L$. For example, multiply $B$ by $(k!)^2$ to clear denominators. Its entries have coefficient absolute sum at most $(k+1)(k!)^2$ since $\sum_{\rho\vdash s}1/z_\rho=1$. Each trace and sum of principal minors used in Newton's identities has coefficient absolute sum bounded by $(2d(k+1)(k!)^2)^{O(d)}$ by expansion. Division by each Newton index is exact for this integral matrix, by the principal minor identity before truncation. The polynomial $s_\alpha$ can be formed by the same determinant algorithm applied to its Jacobi--Trudi matrix of order at most $k$, with $k!$ clearing denominators of the entries. The remaining scalar products in \eqref{eq:firstrow} introduce only factorial-size factors and denominators of polynomial bit length in $k+d+L$. This proves the bound. By permuting the three shapes and transposing two at a time, one can take $k$ to be the smallest number of boxes off a first row or first column among the three partitions. In the column case the partition supplying that column has $n=k+\ell(\lambda)\le k+L$ after permutation, so forming both conjugates explicitly fits the time bound.
\end{proof}

\subsection{Isolating just one shared row}

The edge rule admits a version in which most rows need no separation from their neighbors. Retain only

\begin{equation}
\delta\ge0,\qquad
\omega_1\ge\max(\mu_2,\nu_2)+\delta. \label{eq:shared}
\end{equation}

A bar over a partition deletes its first row. For $\tau\subseteq\omega$ of size $\lambda_1$ put

\[
a=\mu_1-\tau_1,\quad b=\nu_1-\tau_1,\quad
D=\bar\mu/\bar\tau,\quad F=\bar\nu/\bar\tau .
\]

Use a skew diagram in a representation expression to mean its skew Specht module. Set $c=k-a-b$, and skip the term if $c<0$. Write $\boxtimes$ for the external tensor product. Define $Z_\tau$ by the following operations.

\begin{enumerate}
\item Restrict $D$ to $S_b\times S_c$ and $F$ to $S_a\times S_c$.
\item Take their tensor product with the two $S_c$ actions identified, retaining the other two groups independently.
\item Induce from $S_a\times S_b\times S_c$ to $S_k$.
\end{enumerate}

\begin{theorem}[Shared first row]\label{thm:shared} Under \eqref{eq:shared}, $g(\lambda,\mu,\nu)$ is the sum over these $\tau$ of the multiplicity of $[\alpha]$ in $Z_\tau$.
\end{theorem}
\begin{proof} At every level $l\le k$ appearing in \eqref{eq:firstrow} we have $\tau_1\ge\omega_1-\delta$. Hence the first skew rows are separate from the rest. Their modules are trivial representations on subsets of sizes $a,b$ of an $l$-element set, each induced together with the corresponding lower skew module on the complement. Pairs of such subsets fall into orbits according to intersection size $t$. The stabilizer is the product of the symmetric groups on the four regions. On the common region it acts trivially on both factors.

Remove that region and increase $\tau_1$ by $t$, which is possible since $t\le\min(a,b)$. On the remaining $l-t$ positions the two distinguished subsets are disjoint. Their stabilizer acts precisely as in the construction of $Z$, now with $l-t$ in place of $k$. Conversely given such a disjoint term at level $l-t$, decrease its first inner part by $t$ to recover the original term. The decreased part is at least $\omega_1-(|\omega|-n+l)\ge\omega_1-\delta$, hence at least the next part. The two operations preserve the lower skew diagrams.

Thus $W_l=\sum_t h_t V_{l-t}$, where $V_j$ is the characteristic sum of the disjoint terms at level $j$. As in Theorem~\ref{thm:edges}, \eqref{eq:firstrow} leaves just $V_k$. \end{proof}

\subsection{A polynomial witness criterion}

Define $\xi_i=\max(0,\omega_i-\delta)$ and $H=\bar\mu/\bar\xi$. Suppose that \textbf{each} edge-connected component of $H$ satisfies at least one of the following conditions, for a fixed positive integer $C$.

\begin{itemize}
\item It occupies at most two rows or at most two columns.
\item All but at most $C\lceil\log_2(2+n)\rceil^2$ of its boxes lie in a single row or a single column.

\end{itemize}
There is no condition here on the lower diagram of $\nu$. Under \eqref{eq:shared} this gives a $\#\mathrm P$ rule. The two-row option uses the forest rule of \cite{LP}. With just the second option the following argument is independent of that preprint.

In each term $D\subseteq H$. Its components inherit the stated alternatives. Different components occupy disjoint rows and columns since each row and column of a skew diagram is an interval. Thus $D$ is induced from its component modules, by factorization of the skew Schur function.

Here is an explicit expansion of the count in Theorem~\ref{thm:shared}. Fix a deterministic order of components $D_i$, for instance by their top rows. Record sizes $b_i,c_i$ summing to $b,c$ respectively with $b_i+c_i=|D_i|$. For each component record a constituent $\theta_i$ of $D_i$ and a constituent $\beta_i\boxtimes\gamma_i$ of its restriction to $S_{b_i}\times S_{c_i}$. For $F$ record a constituent and its restriction to $S_a\times\prod_i S_{c_i}$, say $\eta\boxtimes\zeta_1\boxtimes\cdots\boxtimes\zeta_h$ for $h$ components, with just $\eta$ if $h=0$. Record for each $i$ a constituent $\pi_i$ of $[\gamma_i]\otimes[\zeta_i]$ together with a witness for its multiplicity. Finally induce the factors $\eta$, all $\beta_i$ and all $\pi_i$ together and record an occurrence of $\alpha$.

All skew occurrences, restrictions and inductions are counted by ordinary Littlewood--Richardson tableaux, with intermediate shapes using left association for a product of several factors. Include these tableaux and intermediate shapes in the record. Empty factors have their unique empty data. To verify the expansion, the orbits of ordered component blocks under $S_b\times S_c$ are indexed exactly by the sizes $b_i,c_i$. Restriction followed by induction over their stabilizers gives the stated component restrictions. Tensoring an induced module with another module amounts to tensoring before induction with the restriction of the second module. This is why the last $c$ positions of $F$ split into the $c_i$, with no extra multinomial factor.

It remains to specify the ordinary Kronecker witnesses for each pair $\gamma_i,\zeta_i$. A constituent of a skew shape occupying at most two rows has at most two rows, by the lattice-word condition. A constituent of a skew shape containing a row of length $h$ has first part at least $h$. Indeed the letters of this row read from right to left form a weakly decreasing segment of a lattice word. Match each occurrence of $j>1$ to a distinct earlier $j-1$ and continue in chains down to the ones. A weakly decreasing segment meets each increasing chain at most once. The column statements follow by transposition. Since $\gamma_i\subseteq\theta_i$, all these bounds on row count or on boxes *outside* the first row pass to $\gamma_i$, and likewise for columns.

For at most two rows use the forest witnesses, transposing $\gamma_i,\zeta_i$ together in the column case. For a one-row factor the test just asks whether $\pi_i=\zeta_i$. In the small-tail case use Theorem~\ref{thm:small} to verify an integer index between one and $g(\gamma_i,\zeta_i,\pi_i)$, inclusive. Its bit length is polynomial since the dimensions are bounded by factorials. This last option uses a signed calculation inside a polynomial-time verifier. The edge tableaux of Theorem~\ref{thm:edges} require no such calculation. Fix the first applicable option in a predetermined order to avoid duplicates. The record has polynomial length with canonical encodings and every test is polynomial. This proves the criterion.

\subsection{Finite checks of the row formulas}

For Theorem~\ref{thm:edges}, enumerate partition triples through size 12 with $2\le r\le3$, $\mu$ lexicographically at least $\nu$, $k\le4$, and the stated separation and slack conditions. There are 766 tests, including 346 with positive $\delta$. The tableau counts agreed with independent symmetric group character sums in every case, with 605 nonzero counts.

For reproducibility, take one finite variable per row, ranging over all weakly increasing words in the allowed alphabet. On adjacent rows impose strict increase in every shared column. For each of the first $r-1$ vertices impose the required total net weight on the tuple of words. The last weight is automatic. Count assignments by variable elimination. For comparison use the Murnaghan--Nakayama rule and sum the three character values multiplied together and divided by $z_\rho$ over cycle partitions $\rho$ of $n$.

For the residual binary problem of Theorem~\ref{thm:force}, all 580 pairs of equal-total margin lists of length three with entries between zero and three were tested. Eliminating nine binary variables with six margin constraints agreed with sorting the 512 binary matrices by their margins.

For Theorem~\ref{thm:small}, equal-power-sum extraction and \eqref{eq:firstrow} agreed with direct character sums for all 1,100 triples through size 7 with the shapes in nonincreasing lexicographic order. For Theorem~\ref{thm:shared} we tested all 4,931 triples through size 9 satisfying \eqref{eq:shared} with $\mu$ lexicographically at least $\nu$. For each valid $\tau$, we summed

\[
\frac{\chi^\alpha(\rho\cup\sigma\cup\psi)
\chi^D(\sigma\cup\psi)\chi^F(\rho\cup\psi)}
{z_\rho z_\sigma z_\psi}
\]

over partitions of $a,b,c$ respectively, where union combines cycles and the skew characters use rim-hook removal ending at the inner partition. The aggregate over $\tau$ always agreed with the direct Kronecker coefficient. These checks concern small counts only.
\section{A positive recursion across a common cut}\label{cut:sec}

Suppose a horizontal line separates two groups of rows in each of
$\mu$ and $\nu$. We measure the necessary separation in terms of the
first row of $\lambda$. Rows within either group may overlap
arbitrarily. The idea is to perform the entire alternating sum in
\eqref{eq:firstrow} on the intersection of two smaller sets of
letters. This leaves a Kronecker coefficient on that intersection
and ordinary induction and restriction on the remaining letters.
One difficulty is that the reconstructed first row might be too
short. We show that the gap across the cut already forces the
offending characters to have multiplicity zero.

Write $\lambda=(n-k,\alpha)$ and let $\mu,\nu$ also have size $n>0$.
Use zero padding, put $\omega_i=\min(\mu_i,\nu_i)$ and set
\[
 \delta=|\omega|-\lambda_1,\qquad
 r=\max\{\ell(\mu),\ell(\nu)\}.
\]
We assume $\delta\ge 0$, since otherwise the coefficient vanishes.
This is the distance from the maximal first part in Dvir's
theorem~\cite{cut-Dvir}. At distance zero the first-row formula
already involves a single common inner shape. At positive distance
we have to account for several shapes and several terms of the
determinant. Pak and Panova's reduction lemma
\cite[Lemma~5.1]{PP} translates portions of the diagrams to
preserve a coefficient while bounding the sizes of its inputs.
We use a related separation of skew diagrams. Our objective here is
a sum of products of smaller multiplicities, with control on their
\emph{total} size in each summand.

\subsection{A bound on several leading parts}

For a partition $U$ write $U_{\ge s}=\sum_{j\ge s}U_j$.
The following elementary estimate will also explain why one can
choose rows in the interior of the diagrams.

\begin{lemma}\label{cut:leading}
Suppose $g(\gamma,U,V)>0$ and put $R=U\cap V$. For every $q,s\ge 1$,
\begin{equation}\label{cut:bound}
 \sum_{a=1}^{q}\gamma_a
 \le q\sum_{j<s}R_j+\min\{U_{\ge s},V_{\ge s}\}.
\end{equation}
In particular, if $U,V$ have at most $b$ rows and $1\le q\le b$, then
\[
 \sum_{a=1}^q\gamma_a\le q\sum_{j=1}^{b-q+1}R_j .
\]
\end{lemma}

\begin{proof}
Restrict $[U]\otimes[V]$ to the Young subgroup with block sizes
$\gamma_a$. Its invariant space is nonzero, since $[\gamma]$
has a fixed vector by Young's rule. Self-duality gives a common
constituent of the two restrictions, say
$\boxtimes_a[\xi^a]$ with $|\xi^a|=\gamma_a$. Equivalently both
$s_U$ and $s_V$ occur in $\prod_a s_{\xi^a}$. Thus
$\xi^a\subseteq R$ for each $a$. Also
\[
 \sum_a \xi^a_{\ge s}\le \min\{U_{\ge s},V_{\ge s}\}.
\]
Indeed a constituent in a Schur product is dominated by the rowwise
sum of the factors. For two factors this follows by counting the
entries in the first $s-1$ rows of a Littlewood--Richardson tableau,
where all labels are at most $s-1$. Iterate and subtract from the
common total size. Bounding the rows above $s$ separately in each
of the first $q$ factors and the remaining rows in all factors
together gives \eqref{cut:bound}. At $s=b-q+1$, the tail on the side
with smaller $s$th part has size at most $qR_s$.
\end{proof}

For $q=1$ the last inequality gives the familiar first-part bound.
We will use $q=2$. In this case any two partitions with at most $b$
rows, $b\ge2$, permit a bound on $\gamma_1+\gamma_2$ that ignores
the last row of the intersection entirely.

\subsection{The data at the cut}

Call the boundary $i$, $1\le i<r$, admissible if
\begin{equation}\label{cut:gap}
 \omega_i\ \ge\ \max\{\mu_{i+1},\nu_{i+1}\}+\delta .
\end{equation}
For a single cut, select rows $1,\ldots,i$ at an admissible
boundary. We allow the following more general selection at no cost
in the proof.

\begin{definition}\label{cut:selection}
Choose a nonempty proper subset $I$ of $\{1,\ldots,r\}$.
Every boundary at which membership in $I$ changes must be admissible.
The last selected row $d=\max I$ must satisfy
$\omega_d>0$ and $\omega_d\ge\delta$.
\end{definition}

The last requirement is automatic when $d<r$, by \eqref{cut:gap}.
Extract rows in their original order. Write $A,B$ for the selected
parts of $\mu,\nu$ respectively and $P,Q$ for the complementary
parts. Thus the intersection splits into $A\cap B$ and $P\cap Q$.
In the single-cut case $\mu=(A,P)$ and $\nu=(B,Q)$, with commas
denoting concatenation.

Sum over diagrams $T,U,V$ with
\[
 T\subseteq P\cap Q,\quad |P\cap Q|-|T|\le\delta,\qquad
 U\subseteq A,\quad V\subseteq B,\quad |U|=|V|=L .
\]
Define the sizes
\begin{equation}\label{cut:sizes}
 \begin{aligned}
 h&=\lambda_1-|T|, & m&=L-h,\\
 a&=|A|-L, & b&=|B|-L,\\
 c&=|P|-|T|-b &&=|Q|-|T|-a .
 \end{aligned}
\end{equation}
Discard choices with a negative size. We have $k=m+a+b+c$.
For these data define a character of $S_a\times S_b\times S_c$ by
the following tensor factors, letting each group act diagonally on
its two occurrences.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Module & Groups acting on it\\
\midrule
$[A/U]$ & $S_a$\\
$[B/V]$ & $S_b$\\
$[P/T]$ & restriction to $S_b\times S_c$\\
$[Q/T]$ & restriction to $S_a\times S_c$\\
\bottomrule
\end{tabular}
\end{center}
Let $R_{U,V,T}$ be the Frobenius characteristic after induction to
$S_{a+b+c}$. Here and below a group on zero letters introduces no
choices. For a skew diagram $E$, the module $[E]$ has characteristic
$s_E$.

\begin{theorem}[Common cut]\label{cut:main}
Under Definition~\ref{cut:selection},
\begin{equation}\label{cut:positive}
 g(\lambda,\mu,\nu)
 =\sum_{T,U,V}
   \sum_{\substack{\pi\subseteq\alpha,\ |\pi|=m\\ \pi_1\le h}}
    g((h,\pi),U,V)\,
    \langle s_\alpha,s_\pi R_{U,V,T}\rangle .
\end{equation}
Each summand expands positively using Littlewood--Richardson
coefficients and Kronecker coefficients of sizes $L,a,b,c$.
Each of these sizes is strictly less than $n$, and their sum is at
most $n$.
\end{theorem}

\begin{proof}
For $0\le j\le k$ consider the common inner diagram $J$ in
\[
 W_{k-j}(\mu,\nu)
  =\sum_{\substack{J\subseteq\omega\\|J|=\lambda_1+j}}
        s_{\mu/J}*s_{\nu/J}.
\]
Here $*$ denotes internal product. The total number of missing cells
of $\omega$ is $\delta-j$. In particular $J_i\ge\omega_i-\delta$.
At each change of membership in $I$, this places the entire lower
part of either skew diagram weakly to the left of column $J_i$,
whereas all cells above the boundary have column strictly larger
than $J_i$. Write $K,T$ for the selected and complementary rows of
$J$. We obtain
\begin{equation}\label{cut:split}
 s_{\mu/J}=s_{A/K}s_{P/T},\qquad
 s_{\nu/J}=s_{B/K}s_{Q/T}.
\end{equation}
Indeed the consecutive pieces separated in this way have disjoint
columns and rows. Deleting intervening pieces preserves separation,
so this argument applies even to a selection consisting of several
intervals.

Ordinary multiplication in \eqref{cut:split} corresponds to
induction. A model for the first induced representation uses a
marked subset of $|A|-|K|$ letters out of $k-j$. The second uses
a subset of $|B|-|K|$ letters. In their tensor product, an orbit of
pairs of marked subsets is specified by the four intersection sizes
\[
 \begin{array}{c|cc}
 &\text{marked in second}&\text{unmarked in second}\\ \hline
 \text{marked in first}&l_0&a\\
 \text{unmarked in first}&b&c
 \end{array}
\]
with the prescribed margins. Its stabilizer permutes each of the
four regions independently. The orbit contributes the induction of
the tensor product over any representative pair, restricted to that
stabilizer. This is the Young subgroup case of the double coset
formula. In particular the orbit introduces no multinomial factor
in front of the induction.

On restricting the first marked module to $S_{l_0}\times S_a$ we
get a direct sum of $[U/K]\boxtimes[A/U]$ for
$K\subseteq U\subseteq A$ and $|U|=|K|+l_0$. This is the expansion
of a skew Schur function on two ordered alphabets, keeping track of
the inner subdiagram filled by the first alphabet
\cite[Ch.~I, \S5]{Mac}. The second marked module gives
$[V/K]\boxtimes[B/V]$ with $|V|=|U|$. All factors outside the
doubly marked region now give precisely $R_{U,V,T}$.
Since $|K|=h+j$, the doubly marked region has size $l_0=m-j$.

Fix the three outer choices $T,U,V$. We may sum over \emph{all}
$K\subseteq U\cap V$ of size $h+j$. In fact
\[
 (|A\cap B|-|K|)+(|P\cap Q|-|T|)=\delta-j .
\]
Both deficits are nonnegative. On interleaving $K$ and $T$, every
row at a change of membership therefore has length at least
$\omega_i-\delta$, enough for the interleaving to be a partition.
It also gives exactly the separation used in \eqref{cut:split}.
This proves the identity
\begin{equation}\label{cut:W}
 W_{k-j}(\mu,\nu)=
 \sum_{T,U,V}W_{m-j}(U,V)\,R_{U,V,T},
\end{equation}
where a negative subscript gives zero. The outer summation is the
same at every $j$. This independence allows the alternating sum to
act on the first factor alone.

For a partition $\pi$ of $m$, let $s_{(h,\pi)}$ denote the
Jacobi--Trudi determinant of the indicated sequence, even if its
first entry is too small. By expansion along that row, as in
\eqref{eq:firstrow},
\begin{equation}\label{cut:virtual}
 \left\langle s_\pi,\sum_{j=0}^{m}(-1)^j e_j W_{m-j}(U,V)\right\rangle
   =\langle s_{(h,\pi)},s_U*s_V\rangle .
\end{equation}
The determinant expansion uses the minors
$s_{\pi/(1^j)}$ and complete functions $h_{h+j}$, so it needs no
dominance assumption. If $\pi_1\le h$, the answer is the desired
Kronecker coefficient.

Suppose $\pi_1>h$. To straighten the determinant, sort the integers
$h-1,\pi_1-2,\pi_2-3,\ldots$ into decreasing order and add back
$1,2,3,\ldots$ in order. A repetition gives equal rows and zero.
Otherwise the result is a partition $\gamma$ with
$\gamma_1,\gamma_2\ge h+1$, since two of the integers are at least
$h-1$. The determinant is $\pm s_\gamma$. Put $u=|I|$.
For $u=1$ the two one-row inputs have trivial tensor product, so
$\gamma$ cannot occur. For $u\ge2$ Lemma~\ref{cut:leading} would
require
\[
 \gamma_1+\gamma_2
 \le 2\sum_{i<u}\min(U_i,V_i)
 \le 2(|A\cap B|-\omega_d)
 \le 2(|A\cap B|-\delta)
 \le 2h .
\]
This too is impossible. Thus \eqref{cut:virtual} vanishes for
every forbidden first row.

Substitute \eqref{cut:W} in \eqref{eq:firstrow}, expand the first
factor by \eqref{cut:virtual}, and use Littlewood--Richardson
containment to keep only $\pi\subseteq\alpha$. This proves
\eqref{cut:positive}. Decompose the four displayed modules and their
restrictions by the Littlewood--Richardson rule. On each of
$S_a,S_b,S_c$ the two constituents then contribute one Kronecker
coefficient. The final induction with $[\pi]$ needs only ordinary
Littlewood--Richardson coefficients. Finally
\[
 L+a+b+c=n-|T|,\qquad
 L\le\min(|A|,|B|)<n,\qquad a+b+c\le k<n .
\]
The strict bound on $L$ uses the nonempty complementary set, whose
rows include a positive part in at least one diagram.
\end{proof}

\subsection{Examples and scope}

\begin{example}\label{cut:sample}
Take $\lambda=(5,1,1)$, $\mu=(4,2,1)$, $\nu=(3,3,1)$.
Here $\omega=(3,2,1)$, $\delta=1$, and the boundary after row two
meets \eqref{cut:gap} with equality. The first boundary fails.
Select $I=\{1,2\}$. These are all the choices contributing to
\eqref{cut:positive}.
\begin{center}
\begin{tabular}{@{}ccccccl@{}}
\toprule
$T$ & $U$ & $V$ & $h$ & $\pi$ & $(a,b,c)$ & $R_{U,V,T}$\\
\midrule
$\varnothing$ & $(3,2)$ & $(3,2)$ & 5 & $\varnothing$ & $(1,1,0)$ & $s_1^2$\\
$\varnothing$ & $(4,2)$ & $(3,3)$ & 5 & $(1)$ & $(0,0,1)$ & $s_1$\\
$(1)$ & $(4,2)$ & $(3,3)$ & 4 & $(1,1)$ & $(0,0,0)$ & $1$\\
\bottomrule
\end{tabular}
\end{center}
Indeed $a=b$ and $b+c=1-|T|$. When $a=b=1$ the coefficient with
first input $(5)$ requires $U=V$. In the second line the only
common diagram of size five inside $(4,2)$ and $(3,3)$ is $(3,2)$.
Thus $W_1=s_1$ and $W_0=0$ for these two inputs. For the third line
the common diagrams of size four are $(3,1)$ and $(2,2)$. Each
contributes one copy of $s_{(1,1)}$ to $W_2$, since one pair of
skew shapes consists of two separated cells on one side and a
horizontal domino on the other, and the other pair consists of a
horizontal and a vertical domino. Subtracting $e_1W_1$ leaves one
copy. Each line contributes one, giving $g(\lambda,\mu,\nu)=3$.
\end{example}

\begin{example}
For $\mu=\nu=(1,1,1)$ and $\lambda=(2,1)$ neither boundary is
admissible. Using the formula formally with the first two rows
selected gives one from $T=\varnothing$, $U=V=(1,1)$.
For $T=(1)$ we would need the sign constituent on two letters
in the tensor square of sign, which contributes zero. The true
answer is zero, since the tensor square of the three-letter sign
representation is trivial. Without the gap one cannot freely join
a top inner diagram to a lower one.
\end{example}

With just the first row selected, $U$ and $V$ are the same one-row
diagram. The first coefficient therefore forces $\pi=\varnothing$
and $L=h$. This recovers Theorem~\ref{thm:shared}. A recursive
use of Theorem~\ref{cut:main} creates at most $n$
positive-size tasks per generation and at most $n$ generations,
by the two size bounds. A counting procedure must fix a single
choice of selection and ordering of the inputs at each stage.
Distinct choices give different descriptions of the same answer.
Moreover, the terminal triples need a separate counting rule.
For instance, three equal square partitions of side at least two
admit no common cut in any order, even after conjugations.

\section{Polynomial witnesses with bounded row blocks}\label{cut:blocks}

Fix a positive integer $C$. To specify a total counting function,
use unary partitions and return zero on inputs outside the following
class. Assume $\delta\ge0$ and subdivide the $r$ row indices into at
least two consecutive nonempty blocks of at most $C$ indices each,
with every boundary between blocks admissible in \eqref{cut:gap}.
Use zero padding on the shorter side if necessary. There is no
restriction within a block. One may cut at every admissible boundary
to obtain a canonical subdivision, since refining a valid subdivision
at such a boundary preserves validity.

\begin{theorem}\label{cut:membership}
For each fixed $C$ this function lies in $\sharpP$.
\end{theorem}

\begin{proof}
Apply Theorem~\ref{cut:main} with just the first block selected.
Record $T,U,V,\pi$ in \eqref{cut:positive}. Since $T$ is missing at
most $\delta$ cells of $P\cap Q$, the later blocks of $P/T$ have
pairwise disjoint columns, as do those of $Q/T$. Both modules are
therefore induced from the modules of the respective blocks. We
describe a simultaneous refinement of the three regions of sizes
$a,b,c$ that remain in $R_{U,V,T}$.

On the $\mu$ side, use $[A/U]$ for the first block and the
individual pieces of $[P/T]$ for the rest. On the $\nu$ side use
$[B/V]$ and the pieces of $[Q/T]$. Record a nonnegative integer
matrix whose row and column sums are the respective block sizes
in these skew diagrams, and whose first entry is zero. Its total
is $a+b+c$. An entry counts the letters common to the indicated
pair of blocks. The zero excludes the doubly marked region, which
has already contributed the first coefficient of
\eqref{cut:positive}.

To see the multiplicities exactly, fix the three coarse sets of
letters. The first row of the matrix subdivides the set of size
$a$, the first column subdivides the set of size $b$, and the
remaining submatrix subdivides the set of size $c$. Two pairs of
ordered block decompositions with the same matrix are related by
permutations within the coarse sets, by choosing a bijection on each
cell. Conversely such permutations preserve the matrix. The
stabilizer is a product of symmetric groups, one per cell. Induction
in stages now gives one term per matrix, with every block module
restricted to the groups on its incident cells.

Choose a constituent of each skew block and record a
Littlewood--Richardson tableau witnessing it. For the restriction
of this constituent record the incident partitions, intermediate
partitions and tableaux in a fixed order. On each cell record an
output partition of the Kronecker product of the two inputs there,
together with an index ranging from one to its multiplicity. Finally
induce the cell outputs together with $[\pi]$ to $[\alpha]$, using
a fixed association and the same tableau convention. A further
index accounts for $g((h,\pi),U,V)$.

Every block constituent has at most $C$ rows, by the ballot
condition. Restriction preserves that bound by containment.
Consequently each Kronecker multiplicity used for an index has two
inputs of length at most $C$, including the one with inputs $U,V$.
We recall a polynomial-time algorithm in this special case, in the
spirit of the table enumeration in~\cite{PP}. By the Schur
decomposition on a tensor product, the third partition must have
at most $C^2$ rows. Indeed the Schur functor of that shape is
evaluated on a tensor product of two $C$-dimensional spaces and
vanishes beyond this length. For the remaining inputs, enumerate
nonnegative arrays on $C\times C\times C^2$ cells of the required
total size. Sum their weight monomials and multiply by
$\prod_{i<j}(1-x_j/x_i)$ in each of the three alphabets.
The coefficient of the required dominant weight is the desired
multiplicity. This follows from the Schur alternant formula, since
only the identity permutation of the strictly decreasing shifted
shape can return a dominant weight after removing the shift.
The numbers of cells and denominator factors are constant, so this
calculation uses polynomial time and polynomial bit length.

The matrix, shape lists and tableaux have polynomial size. Each
index has a unique binary representation of prescribed width,
rejecting indices outside the computed range. Use zero padding to
a fixed polynomial certificate length and reject noncanonical
padding. Thus each contribution is counted with its exact
multiplicity. Signed arithmetic occurs inside deterministic
calculations of bounded-height multiplicities.
\end{proof}

\section{Hardness with no isolated row}\label{cut:hardness}

We next show that exact counting can remain hard when the gap test
separates every pair of rows from the next pair, yet fails inside
every pair. More generally one can prescribe any fixed block
height $C\ge2$.

\begin{theorem}\label{cut:hard}
For each fixed $C\ge2$ the function of
Theorem~\ref{cut:membership} is $\sharpP$-complete under deterministic
polynomial-time Turing reductions. The hardness reduction uses only
positive coefficients with equal lengths for $\mu,\nu$ and with
admissible boundaries precisely at the internal multiples of $C$.
The Durfee sizes of all three diagrams and $\delta$ can be required
to grow simultaneously with the side of the input binary table.
\end{theorem}

We use the unary counting theorem of Panova
\cite[Theorem~1.1]{Panova}. The source problem counts binary tables
with prescribed margins. Lauda and Panova
\cite[Theorems~6.10 and~6.12]{LP} realize nonnegative table counts
and Littlewood--Richardson coefficients by single Kronecker
coefficients with one two-row input. Their table construction uses
the first possible two-row term. In our reduction the distance from
maximal first part is positive, and even the shortest input may
have many rows and a large Durfee square. We use several queries
and signed interpolation. The proof of membership above is
independent of the hardness theorem.

\subsection{The quantity to be recovered}

For positive lists $u,v$ of common total $M>0$ and a partition
$\rho\vdash M$, write
\[
 H_u=\prod_i h_{u_i},\qquad H_v=\prod_j h_{v_j},\qquad
 B_\rho(u,v)=\langle s_\rho,H_u*H_v\rangle .
\]
This is a weighted sum over all nonnegative integer matrices $F$
with row and column sums $u,v$. A matrix has weight
$K_{\rho,\operatorname{cells}(F)}$, the Kostka number for the cell
counts in any fixed order. Indeed $H_u$ and $H_v$ represent
permutation actions on words of the respective contents. Pairs of
words are in the same orbit exactly when their joint counts agree,
and the stabilizer permutes the positions in each cell. Young's
rule applied to the resulting permutation module gives the stated
weight.

We first recover a related quantity in which each list of margins
has extra singleton parts. The number of extra parts will then be
the argument of a second polynomial. A formal evaluation of this
polynomial recovers the prescribed shape $\rho$.

\subsection{Varying the number of repeated blocks}

Put $l=\ell(\rho)$, $w=M+l$, and choose an integer $D\ge w+1$.
Define
\begin{equation}\label{cut:eta}
 k=M+D,\qquad
 \zeta=(\rho_1+1,\ldots,\rho_l+1),\qquad
 \eta=(D-l,\zeta).
\end{equation}
Thus $\eta$ is a partition of $k$. Form a list of pairs $(p_j,q_j)$
by taking $(u_i,0)$ for each row margin followed by $(0,v_i)$ for
each column margin. Append $t$ copies of $(0,0)$, where $t\ge0$.
For list length $s$, take
\begin{equation}\label{cut:blocksizes}
 \begin{aligned}
 b_j&=(s-j+1)(2k+M),\\
 \mu^{(j)}&=(b_j+p_j,b_j^{C-1}),\qquad
 \nu^{(j)}=(b_j+q_j,b_j^{C-1}).
 \end{aligned}
\end{equation}
A superscript within the partition denotes repetition. Concatenate
the blocks in order to get $\mu,\nu$ of common size
$n=C\sum_j b_j+M$, and put $\lambda=(n-k,\eta)$.
The smallest base exceeds $k$, so the leading part is sufficiently
large. As $|\omega|=C\sum_j b_j$, we have $\delta=D$.
The spacing exceeds $M+D$, which verifies \eqref{cut:gap} at every
block boundary. Inside each block the common gap is zero.

Write $F_D(t)=g(\lambda,\mu,\nu)$ for this construction.
Let $\Delta$ be the forward difference in $t$.

\begin{proposition}\label{cut:diff}
There are nonnegative integers $c_0,\ldots,c_D$, independent of
$t$, such that
\begin{equation}\label{cut:newton}
 F_D(t)=\sum_{z=0}^D c_z\binom{t}{z},\qquad
 c_D=\Delta^D F_D(0)=
 \langle s_\eta,(H_u h_1^D)*(H_v h_1^D)\rangle .
\end{equation}
Moreover $c_D>0$. In particular $F_D(t)>0$ for $t\ge D$.
\end{proposition}

\begin{proof}
At level $k-j$ in the first-row expansion, a common inner diagram
is missing $D-j$ cells of $\omega$. In each block it is of the form
\[
 (b_i-e_1,\ldots,b_i-e_C),\qquad
 0\le e_1\le\cdots\le e_C .
\]
These choices are independent subject to the total number of
missing cells. The smallest base exceeds $D$, and the spacing
ensures both that the rows concatenate to a partition and that
distinct skew blocks occupy disjoint columns. Up to translation a
pair of skew blocks depends only on $(p_i,q_i)$ and the $e$'s.
Thus even though changing $t$ changes the bases of the original
blocks, it preserves every such pair of skew characters.

Call an appended block active if at least one of its cells is
missing. At most $D-j$ appended blocks can be active. When exactly
$z$ are active, their positions can be chosen in $\binom tz$ ways.
After those positions are fixed, the sum of contributions is
independent of their choice and of $t$. Indeed inactive appended
blocks have empty skew shapes, and the active blocks in their
induced order have the same choices at every fixed total deficit.
Summing the determinant expansion gives the binomial expression
in \eqref{cut:newton}, initially with possibly signed coefficients.

To see the sign of $c_z$, evaluate its defining contributions at
$t=z$ with every appended block active. For $z=0$ this gives the
original coefficient at $t=0$. For $z>0$, select all original blocks
and leave all appended blocks in the complement. This is a single
admissible cut. Requiring every appended block to be active is now
a condition solely on $T$. The proof of \eqref{cut:positive}
works termwise in $T$, since \eqref{cut:W} sums over the entire
selected inner diagram for each fixed $T,U,V$. Restricting the
outer sum to these $T$ therefore counts $c_z$ positively.

The identity $\Delta\binom tz=\binom t{z-1}$ extracts $c_D$
after $D$ differences. Only $j=0$ can contribute to this term.
Each active block loses a single cell, necessarily in its bottom
row, and gives $h_1$ on both sides. No original block loses any
cell of the intersection. The residual skew shapes there are
single rows of sizes $u_i$ on one side and $v_i$ on the other.
This proves the scalar product formula.

Finally append $D$ singleton margins on each side of a joint
table. Since $D\ge M$, one can send the $M$ units of the original
row margins to distinct singleton columns and fill all original
column margins from distinct singleton rows. Match the remaining
singleton rows and columns bijectively. The resulting binary table
has trivial stabilizer in the word-pair action. Its orbit affords
the regular representation of $S_k$, which contains $[\eta]$.
Thus $c_D>0$.
\end{proof}

We may consequently compute $c_D$ as $\Delta^D F_D(D)$ using just
$t=D,D+1,\ldots,2D$. Even if the source counting problem has
answer zero, every query made this way has positive answer.

\subsection{Removing the singleton margins}

Let $\psi_u,\psi_v$ be the permutation characters of $H_u,H_v$.
For a cycle type $\sigma\vdash M$ write $f(\sigma)$ for its number
of fixed points and $z_\sigma=\prod_i i^{m_i}m_i!$ for its
centralizer order, where $m_i$ counts cycles of size $i$.

\begin{proposition}\label{cut:interpolate}
For $D\ge w+1$ the quantity $P(D)=c_D/D!$ agrees with a polynomial
of degree $M+w$ whose value at zero is $(-1)^lB_\rho(u,v)$.
\end{proposition}

\begin{proof}
Assigning $D$ distinguished singleton letters to distinct fixed
points in a permutation of type $\sigma\cup 1^D$ gives
$(f(\sigma)+D)!/f(\sigma)!$ choices in each of the two
permutation characters. After the assignment the remaining
positions have type $\sigma$. Classes with fewer than $D$ fixed
points contribute zero. The centralizer order acquires one copy
of the same factorial ratio. Dividing by $D!$ leaves
\begin{equation}\label{cut:polynomial}
 P(D)=\sum_{\sigma\vdash M}
 \frac{\psi_u(\sigma)\psi_v(\sigma)}{z_\sigma}
 \binom{f(\sigma)+D}{f(\sigma)}
 \chi^\eta(\sigma\cup 1^D).
\end{equation}
Here $\eta$ depends on $D$ as in \eqref{cut:eta}.

The binomial has degree $f(\sigma)\le M$. For the irreducible
character expand $s_\eta$ along its first row as
\[
 \sum_{j=0}^l(-1)^j h_{D-l+j}s_{\zeta/(1^j)} .
\]
In the induced character for term $j$, choose an invariant subset
of $w-j$ letters for the skew character. Choose any union of cycles
of the original permutation on $M$ positions, treating cycles as
distinct, and complete the subset by $b$ of the $D$ new fixed
points. If the original union is too large, omit it. Otherwise the
contribution is the value of the skew character on the chosen
cycles together with $b$ fixed points, times $\binom Db$. The
complement carries the trivial character. Thus this gives a
polynomial of degree at most $w$. Degree $M+w$ in
\eqref{cut:polynomial} requires $\sigma=1^M$, $j=0$, and $b=w$.
The leading coefficient there is positive because the character of
shape $\zeta$ at the identity is its positive dimension.

At $D=0$ in the polynomial, only $b=0$ survives. We must fit $w-j$
letters into $M$ positions. Since $w=M+l$ and $j\le l$, this
forces $j=l$ and the union of all original cycles. The skew
diagram $\zeta/(1^l)$ is $\rho$ translated one column. Substituting
in \eqref{cut:polynomial} yields exactly
\[
 P(0)=(-1)^l\sum_{\sigma\vdash M}
 \frac{\psi_u(\sigma)\psi_v(\sigma)\chi^\rho(\sigma)}{z_\sigma}
 =(-1)^l B_\rho(u,v).
\]
This evaluation belongs to the polynomial extension. It never
requires a query with a negative first part.
\end{proof}

\subsection{Forcing the original cells to be binary}

\begin{proof}[Proof of Theorem~\ref{cut:hard}]
Start with binary margins $a_i,c_j$ on a $p$ by $p$ board, padding
with zero margins if necessary. Take $p\ge1$ and test the
elementary bounds and equal totals first. Write $T_0$ for the common
total. We adapt the repeated-letter construction of
Theorem~\ref{thm:force} to the matrix sum $B_\rho$. Add one distinguished row and
$p$ new columns. Prescribe the new margins and shape by
\begin{align*}
 u&=(p+p^2,a_1+p,\ldots,a_p+p),\\
 v&=(\underbrace{2p,\ldots,2p}_{p},c_1+1,\ldots,c_p+1),\\
 M&=2p^2+p+T_0,\qquad \rho=(p^p,1^{M-p^2}).
\end{align*}
Every cell of the enlarged nonnegative matrix corresponds to a
letter. The first column of a contributing tableau needs
$\ell(\rho)$ distinct letters. At most $M-\ell(\rho)=p(p-1)$
occurrences can therefore be repeats after the first copies.

The distinguished row has $2p$ cells. Its sum already forces at
least $p(p-1)$ repeats. Thus every cell there is occupied and all
repeats lie in that row. The new columns together have $p(p+1)$
cells and total $2p^2$, so all their cells too are occupied and all
repeats lie in those columns. Consequently each new column takes
one unit from each old row and $p$ units from the distinguished
row. Each old column takes one unit from the distinguished row.
The original board is binary with the prescribed original margins.

Conversely each binary solution has this unique extension. Its
nonzero counts sorted decreasingly are exactly $\rho$. The
corresponding Kostka number is one, by symmetry and
$K_{\rho,\rho}=1$. Hence $B_\rho(u,v)$ is the desired binary
table count.

Use Proposition~\ref{cut:diff} at each of the $M+w+1$ integers
$D=w+1,\ldots,w+1+M+w$, with $D\le t\le 2D$. Divide by $D!$ and
interpolate as in Proposition~\ref{cut:interpolate}. There are
$O(M^2)$ queries determined in advance. Each has $O(M)$ blocks
with bases $O(M^2)$, so $n=O(CM^3)$. The answer to any query is at
most $(n!)^3$. Differences, factorials and exact interpolation
require only polynomial bit length, since the interpolation
denominators are products of polynomially many differences of
polynomial-size integers. Thus the procedure is a polynomial-time
Turing reduction in unary size. All coefficients queried are
positive by Proposition~\ref{cut:diff}.

Finally $\lambda$ contains $p$ rows of length $p+1$ from $\zeta$,
and the block construction gives at least $p$ rows of length at
least $p$ on each of the other sides. Also $\delta=D\ge M$.
More precisely, for fixed $C$ we have $M=\Theta(p^2)$,
$D,t,s=\Theta(M)$ and $n=\Theta(M^3)$ throughout these queries.
Hence $\delta=\Theta(n^{1/3})$ and the smallest Durfee side
is $\Omega(n^{1/6})$.
This proves the asserted growth and the hardness claim by
\cite[Theorem~1.1]{Panova}. Theorem~\ref{cut:membership} supplies
membership.
\end{proof}

\subsection{Finite checks and a difference table}\label{cut:checks}

For $1\le n\le10$, take every partition triple with $\mu$ at least
$\nu$ in lexicographic order and $\delta\ge0$. Cut at all admissible
boundaries, take all nonempty proper unions of the resulting blocks
(allowing several components), and retain the
selections satisfying Definition~\ref{cut:selection}. Each of the
$56{,}713$ resulting comparisons agreed with a direct character sum.
The counts include $22{,}151$ initial segments, $19{,}342$ selections
with more than one interval and $9{,}854$ cases with positive
$\delta$. The latter statistic overlaps the first two.
We also checked \eqref{cut:bound} independently of the selection
test. Among $60{,}264$ triples $(\gamma,U,V)$ through size ten
with $U$ lexicographically at least $V$, all $32{,}398$ positive
triples passed for $q$ up to the maximum of the three lengths and
$s$ up to one more than the larger length of $U,V$.

For clarity, in this check we computed the local coefficient by
the ordinary character formula and evaluated the scalar product in
\eqref{cut:positive} on the four regions directly. For each
$T,U,V,\pi$ sum
\[
 \frac{\chi^\pi(p)\chi^\alpha(p\cup q\cup r'\cup s)
 \chi^{A/U}(q)\chi^{B/V}(r')
 \chi^{P/T}(r'\cup s)\chi^{Q/T}(q\cup s)}
 {z_p z_q z_{r'} z_s}
\]
over cycle types $p,q,r',s$ of sizes $m,a,b,c$ respectively.
Here union combines lists of cycles. Compute skew characters by
rim-hook removal ending at the specified inner diagram. Compare
the total, including the local coefficients, with
$\sum_{\sigma\vdash n}\chi^\lambda(\sigma)\chi^\mu(\sigma)
\chi^\nu(\sigma)/z_\sigma$ by the Murnaghan--Nakayama rule.

As an example of the two interpolation variables, take
$u=v=(1)$, $\rho=(1)$ and $C=2$. For $D=3$ the first differences
of successive orders start as follows.
\begin{center}
\begin{tabular}{@{}crrrrrrr@{}}
\toprule
Order & $t=0$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$\\
\midrule
0 &30&144&390&816&1470&2400&3654\\
1 &114&246&426&654&930&1254&\\
2 &132&180&228&276&324&&\\
3 &48&48&48&48&&&\\
\bottomrule
\end{tabular}
\end{center}
Thus $P(3)=48/3!=8$. Here $S_{D+1}$ acts on the positions and
$\eta=(D-1,2)$. The identity is the only class contributing to
\eqref{cut:polynomial}. The hook-length formula gives
$P(D)=(D+1)^2(D-2)/2$, so the extrapolation to zero gives $-1$,
as predicted by $l=1$.

To compute the first line of the table, work in pairs of power-sum
alphabets. For each block sum $s_{\mu^{(i)}/K}(X)s_{\nu^{(i)}/K}(Y)$
over the inner blocks $K$ from the proof of
Proposition~\ref{cut:diff}, marking the deficit by an auxiliary
variable. Multiply the block sums, dropping deficits beyond $D$.
For total deficit $D-j$ retain equal power-sum types $\sigma$ on
the two sides and multiply their coefficient by
$(-1)^j z_\sigma\chi^{\eta/(1^j)}(\sigma)$. Sum over $j,\sigma$.
This implements the first-row formula before taking differences.
For example, at $D=4$ the shape $\eta$ is $(3,2)$, and the first
five values are $142,1186,4536,12190,26746$. Their fourth difference
is $600$, consistent with $4!P(4)$.

For $1\le M\le3$ we also used this power-sum calculation at
$D=M+l+1$, taking all unordered pairs $u,v$ of partitions of $M$,
all $\rho\vdash M$, all $C\in\{2,3,4\}$ and $0\le t\le 2D$.
In all 75 difference tables the coefficients
$c_z$ were nonnegative, the top difference matched $D!$ times
\eqref{cut:polynomial}, and the next difference vanished.

For the second interpolation, take $1\le M\le5$, all unordered
pairs of partitions $u,v$ of $M$, and all $\rho\vdash M$. In all
296 cases interpolation from \eqref{cut:polynomial} recovered
$(-1)^l B_\rho(u,v)$ computed at size $M$. To evaluate a permutation
character, distribute cycles among letters so that the total size
at each letter is its prescribed multiplicity. Treat cycles of the
same size as distinct. When $\rho=(M)$, all 53 values also agreed
with direct counts of nonnegative matrices. These can be obtained
by giving each cell a domain from zero to the smaller incident
margin, imposing the individual row and column equations, then
eliminating cell variables. For $p=1,2$ the binary specialization
agreed with direct counts on all nine unordered pairs of sorted
equal-total margin lists with entries between zero and $p$.
\section{A minor expansion with separation on one side}\label{min:minor}

How much of the alternating sum in \eqref{eq:firstrow} survives if one skew diagram
has a separated first row?  We shall keep the other skew diagram intact until
after restricting its character.  Summing a column of a Jacobi--Trudi determinant
then leaves at most one minor for each intermediate shape.  A width test often
forces that minor to have positive sign.  At the next value of the width bound
we give a tableau injection which removes the negative contributions.

\subsection{The test and the size of the remaining problem}

Write $\lambda=(n-k,\alpha)$ and let $\mu,\nu$ be the other partitions of $n>0$.
Use a bar to delete the first row and pad partitions by zeros.  Put
\begin{equation}\label{min:params}
 \omega=\mu\cap\nu,\qquad
 \delta=|\omega|-\lambda_1,\qquad
 R=\omega_1-\delta=\lambda_1-|\bar\omega|.
\end{equation}
Intersection takes the smaller part in each row.
Dvir's maximal width theorem and recursion \cite{cut-Dvir} place this choice
of parameters in context.  The largest possible first part of a constituent
of $[\mu]\otimes[\nu]$ is $|\omega|$.  At equality one uses the two skew
characters obtained by deleting $\omega$.  At distance one from equality,
Bessenrodt and van Willigenburg \cite[Lemma~2.6]{BV} express the
multiplicity by a virtual character.  Our parameter $\delta$ measures exactly
this distance.  The test below can apply for unbounded $\delta$.  Its purpose
is to identify the contribution of each intermediate shape after summing
over several possible first parts, and, when necessary, to match two of
these shapes.

If $\delta<0$, the answer is zero, also directly by \eqref{eq:firstrow}.
Henceforth suppose $\delta\ge0$.  Our separation assumption and width
parameter are
\begin{equation}\label{min:width}
 R\ge\mu_2,\qquad
 b=\min\{\lambda_2,\mu_1-R\}-(R-\omega_2).
\end{equation}
We give two sufficient conditions at $b=2$.  For $u=\mu_2>0$ write
$L$ for the number of parts equal to $u$ in $\bar\mu$.  Thus
$\mu_2=\cdots=\mu_{L+1}=u>\mu_{L+2}$.  The conditions are
\begin{align}
 &\nu_{L+1}\ge u, \label{min:mucontact}\\
 &\nu_2=R+1>\nu_3. \label{min:nucontact}
\end{align}
We shall need only one of these.  In particular, when $\mu_2>\mu_3$ and
$\nu_2>R$, condition \eqref{min:mucontact} holds automatically.

\begin{theorem}\label{min:one}
Suppose \eqref{min:width} holds with $\delta\ge0$.
There is a positive reduction of $g_{\lambda,\mu,\nu}$ in each of the following cases.
\begin{enumerate}
 \item $\nu_2\le R$ or $b\le1$.
 \item $\nu_2>R$, $b=2$, $u>0$, and at least one of
 \eqref{min:mucontact} and \eqref{min:nucontact} holds.
\end{enumerate}
An object consists of partition data, Littlewood--Richardson tableaux,
and at most one smaller Kronecker object.  The size of the smaller problem
is at most
\begin{equation}\label{min:bound}
 Q=|\bar\mu|-\max\{\lambda_1-\omega_1,0\}\le\min\{k,|\bar\mu|\}.
\end{equation}
All tests outside the smaller problem take time polynomial in $n$.
In the second case, the test for discarding an object uses just the partition
data and one of the tableaux.
\end{theorem}

When $\mu_2=0$, the answer is simply $\mathbf1_{\lambda=\nu}$.
The role of the two sides in the theorem is asymmetric.  For example,
\[
 \lambda=\mu=(11,3,3),\qquad \nu=(7,7,3)
\]
gives $R=5$, $\omega_2=3$ and $b=1$.  Here $\nu_2>R$ and
$\mu_1-R=6$, so the width $\lambda_2=3$ is decisive.  The two objects
for this triple are described after the minor expansion.  For an
unbounded range of deficits take, for $m\ge1$,
\[
 \lambda=(11m,2m,2m,2m),\quad
 \mu=(11m,3m,3m),\quad \nu=(7m,7m,3m).
\]
Then $\delta=2m$, $R=5m<\nu_2$ and $b=0$.

\subsection{Restriction before summing the column}

We use the Hall inner product and the Frobenius characteristic.  Products
denote induction unless marked by $*$, which denotes the internal product.
We put $h_0=e_0=1$ and $h_j=0$ for $j<0$.  A skew Schur function with
failed containment is zero.  We recall the restriction calculation explicitly,
since the positions of the inner and outer corners will matter later.

If $D$ is a skew diagram of size $q$, and $|\nu/\tau|=c+q$, then
\begin{equation}\label{min:res}
 (h_c s_D)*s_{\nu/\tau}
 =
 \sum_{\substack{\tau\subseteq\zeta\subseteq\nu\\|\zeta|=|\tau|+c}}
 s_{\zeta/\tau}\bigl(s_D*s_{\nu/\zeta}\bigr).
\end{equation}
Indeed tensoring an induced module by a module for the large group amounts
to restricting the latter before tensoring and inducing.  On restriction
to $S_c\times S_q$, the character of $\nu/\tau$ becomes the sum of
$s_{\zeta/\tau}\otimes s_{\nu/\zeta}$ in Frobenius notation, by the skew
branching rule.  The first factor is tensored with the trivial character.
These character identities and the skew determinant used below are standard
\cite[Ch.~I]{Mac}.

Let $\rho\subseteq\bar\omega$ and put
\begin{equation}\label{min:rho}
 r=\lambda_1-|\rho|,\qquad D=\bar\mu/\rho,\qquad
 q=|D|,\qquad p=\mu_1-r=k-q.
\end{equation}
Keep only $r\le\omega_1$.  We have $r\ge R\ge\mu_2\ge\rho_1$, so
$(r,\rho)$ is a partition in $\omega$.  In fact $R>0$ here, since
$R=0$ would force $\bar\mu=\varnothing$ and then $R=\lambda_1>0$.
Choose
\begin{equation}\label{min:zeta}
 (r,\rho)\subseteq\zeta\subseteq\nu,\qquad
 |\zeta|=n-q,\qquad F=\nu/\zeta .
\end{equation}
For a positive integer $j$ write
\[
 B_j(\zeta)=(\zeta_1+1,\ldots,\zeta_{j-1}+1,\zeta_{j+1},\zeta_{j+2},\ldots).
\]
In particular $B_1(\zeta)=\bar\zeta$.

\begin{lemma}\label{min:det}
Assume $\delta\ge0$ and $R\ge\mu_2$.
For each pair \eqref{min:rho}--\eqref{min:zeta} look for an index $j$ with
$\zeta_j=r+j-1$.  The index is unique if it exists.  Omit the pair if
there is no such index.  Then
\begin{equation}\label{min:exp}
 g_{\lambda,\mu,\nu}
 =\sum_{\rho,\zeta}(-1)^{j-1}
 \left\langle s_\alpha,\,
 s_{B_j(\zeta)/\rho}\bigl(s_D*s_F\bigr)\right\rangle .
\end{equation}
Every nonzero term with $j\ge2$ satisfies $j\le b$ and $\nu_2\ge R+1$.
\end{lemma}

\begin{proof}
In the term with $e_i W_{k-i}$ of \eqref{eq:firstrow} group the inner
partitions $\tau$ of size $\lambda_1+i$ by their tail $\rho$.  Thus
$\tau=(r+i,\rho)$.  All remaining cells in the first row of $\mu/\tau$
are strictly to the right of every lower cell.  Consequently
\[
 s_{\mu/\tau}=h_{p-i}s_D .
\]
Apply \eqref{min:res} with $c=p-i$.  For fixed $\rho,\zeta$ the signed
sum of the first factors, including the elementary functions, becomes
\begin{equation}\label{min:col}
 \sum_{i\ge0}(-1)^i e_i s_{\zeta/(r+i,\rho)} .
\end{equation}
Here containment in $\zeta$ takes care of the upper bound on $r+i$ from
$\nu$.  If $i>p$ the size difference $|\zeta|-|(r+i,\rho)|$ is negative,
so extending the summation creates no extra contribution.

Use Jacobi--Trudi for the skew shape with both partitions padded to the
same length.  Only the first column depends on $i$.  Its entry in row $j$
in the sum of determinants is replaced, by multilinearity, by
\[
 \sum_{i\ge0}(-1)^i e_i h_{\zeta_j-r-j+1-i}
 =\mathbf1_{\zeta_j=r+j-1},
\]
using the inverse generating series for $h_i$ and $(-1)^i e_i$.
The integers $\zeta_j-j$ decrease strictly.  Thus at most one cofactor
survives.  Deleting its row and the first column increases by one the
outer parts above the deleted row in the new Jacobi--Trudi matrix.
The shifts below that row cancel.  This yields exactly
$(-1)^{j-1}s_{B_j(\zeta)/\rho}$, proving \eqref{min:exp}.

If $j\ge2$ then $\nu_2\ge\zeta_j=r+j-1\ge R+1$.  In a nonzero term
the first skew row has length
\[
 \zeta_1+1-\rho_1\ \ge\ r+j-\rho_1\ \ge\ R+j-\omega_2 .
\]
The whole skew diagram has size $p\le\mu_1-R$.  Also its first row can
use at most $\alpha_1=\lambda_2$ letters in a ballot filling of content
$\alpha$, since all these letters must be ones.  To apply this observation
to a product of Schur functions, place the other diagram below and entirely
to the left of this one, as in the next paragraph.  Combining the two bounds
gives $j\le b$.
\end{proof}

\paragraph{Conventions for products.}
The Littlewood--Richardson rule will always use rows weakly increasing
from left to right and columns strictly increasing downwards.  Read each
row from right to left, in order from top to bottom.  A word is ballot
if in each prefix the number of occurrences of each letter is at least
the number of the next letter.  By a \emph{detached} product we mean
the skew diagram obtained by placing the factors in a specified order
from northeast to southwest so that no two share a row or a column.
One can translate the first piece to the right by the total widths of the
pieces following it, and proceed likewise with each later piece.  A translation
is never part of a choice.  Semistandardness imposes no conditions across
the pieces, so the Schur function factors.  The ballot condition is imposed
on the entire concatenated word.

\paragraph{The positive list.}
For the moment take all pairs with $j=1$, that is, $\zeta_1=r$.  For
each pair use the following data.
\begin{enumerate}
 \item Choose partitions $U,V,H$ of $q$, a Littlewood--Richardson
 tableau on $D$ of content $U$, one on $F$ of content $V$, and an object
 for $g_{U,V,H}$.
 \item Choose a ballot semistandard tableau of content $\alpha$ on
 $\bar\zeta/\rho$ followed by a detached copy of $H$.
\end{enumerate}
At size zero all the data are empty and have a single encoding.
The list realizes the positive terms at $j=1$ by skew expansion and the
Littlewood--Richardson rule.  Lemma~\ref{min:det} proves that it suffices
in case~1 of Theorem~\ref{min:one}.  For the example
$\lambda=\mu=(11,3,3)$, $\nu=(7,7,3)$, the nonzero pairs are
\[
 (\rho,\zeta)=((3,1),(7,6,2)),\quad ((3,1),(7,5,3)).
\]
Both have $U=V=H=(2)$ and each contributes one.  To check the short
list, $\bar\mu/\rho$ must have size at most two, since $5\le r\le7$
and $q=r-5$.  When $r<7$, the first two parts of $\zeta$ would both be
at most $r$, leaving too few cells in $\zeta$.  For $r=7$, one must
also test $\rho=(2,2)$ and $\zeta=(7,7,1)$ whenever containment permits.
For $\zeta=(7,7,1)$ the first skew row is too long.  With
$\rho=(2,2)$ and $\zeta=(7,6,2)$ it is again too long.  For
$\rho=(2,2)$ and $\zeta=(7,5,3)$ the internal product gives
$H=(1,1)$, which cannot be filled by two remaining twos.

\subsection{Matching the first negative cofactor}

Suppose we are in case~2 of Theorem~\ref{min:one}.
Only $j=2$ can contribute with negative sign.  In any such nonzero term
the first skew row has length at least $R+2-\omega_2$ and at most
$\min\{\lambda_2,\mu_1-R\}=R+2-\omega_2$.  Equality forces
\begin{equation}\label{min:tight}
 r=R,\qquad \rho=\bar\omega,\qquad
 \zeta_1=\zeta_2=R+1,\qquad \omega_2=u.
\end{equation}
Indeed $r=R$ forces equality of the sizes of $\rho$ and $\bar\omega$,
and $\nu_2>R\ge\mu_2$ gives the last assertion.  The first skew row
has length $a=R+2-u=\min\{\alpha_1,p\}$.

Call every pair \eqref{min:rho}--\eqref{min:zeta} satisfying
\eqref{min:tight} a candidate, without testing positivity of its character
coefficient.  Write $m$ for the number of initial parts of $\rho$ equal
to $u$ and $t$ for the number of initial parts of $\zeta$ equal to $R+1$.
Thus $1\le m\le L$ and $t\ge2$.  Form the partner
\begin{equation}\label{min:partner}
 \rho'=\rho\setminus\{(m,u)\},\qquad
 \zeta'=\zeta\setminus\{(t,R+1)\}.
\end{equation}
Both removed cells are corners.  We have $r'=R+1$, $q'=q+1$,
$\zeta'_1=r'$ and $(r',\rho')\subseteq\zeta'$.  For the last containment,
the lowered part of $\zeta$ is still at least $u$.
Hence the partner is on the positive list.  The assignment is injective.
Given a possible partner, restore $\rho=\bar\omega$ and take $t$ to be
one more than the number of initial parts of $\zeta'$ equal to $R+1$.
Restore that cell and check all the candidate and partner conditions.
This recognizes the partners without enumerating the candidates.

\begin{lemma}\label{min:single}
Write $D'=\bar\mu/\rho'$ and $F'=\nu/\zeta'$.  There is a positive
expansion of $s_{D'}*s_{F'}$ in which one distinguished summand is
$h_1(s_D*s_F)$.
\end{lemma}

\begin{proof}
When $m=L$, the additional cell of $D'$ lies alone in its row and
column.  All previous rows there are empty, and the following rows have
outer lengths below $u$.  Thus $s_{D'}=h_1s_D$ and
\begin{equation}\label{min:dist1}
 s_{D'}*s_{F'}
  =h_1\sum_{\substack{\zeta'\subseteq\xi\subseteq\nu\\|\xi|=|\zeta'|+1}}
   \bigl(s_D*s_{\nu/\xi}\bigr)
\end{equation}
by \eqref{min:res}.  Distinguish $\xi=\zeta$.

If $m<L$, then \eqref{min:mucontact} fails, so
\eqref{min:nucontact} holds.  This forces $t=2$ and puts the new cell
of $F'$ alone in its row and column.  The first row of $F'$ starts
strictly to its right if nonempty, and all rows below the second end
strictly to its left.  In this case use
\begin{equation}\label{min:dist2}
 s_{D'}*s_{F'}
  =h_1\sum_{\substack{\rho'\subseteq\eta\subseteq\bar\mu\\|\eta|=|\rho'|+1}}
  \bigl(s_{\bar\mu/\eta}*s_F\bigr)
\end{equation}
and distinguish $\eta=\rho$.  Each chosen index occurs once, even
if two skew characters in a sum happen to agree.
\end{proof}

On each partner, \emph{replace} the positive list by the expansion of
Lemma~\ref{min:single}, choosing its index and expanding the indicated
internal product as before.  Place the singleton for $h_1$ last, detached
below and to the left of $H$.  Keep everything indexed by an undistinguished
choice.  For the distinguished choice all the data for $s_D*s_F$ agree
with the data of the candidate.  For each fixed choice of these data it
remains to match two kinds of ballot tableaux of content $\alpha$.
In reading order their pieces are
\begin{align*}
 \text{candidate} &\quad
 (R+2,\zeta_3,\zeta_4,\ldots)/\rho,\quad H,\\
 \text{partner} &\quad
 \bar\zeta'/\rho',\quad H,\quad (1).
\end{align*}
We describe the map in two steps.  The first moves a one to the last
row of the block of equal inner parts.  The second moves a corner to
the detached singleton, changing some letters to preserve the ballot
inequalities.

\begin{lemma}\label{min:move}
There is an injection from the candidate tableaux to ballot tableaux
on $\bar\zeta/\rho'$ followed by $H$, with content unchanged.
\end{lemma}

\begin{proof}
Remove the rightmost one in row one, at column $R+2$, and put it at
$(m,u)$.  These are precisely the two changes needed to obtain the
intermediate shape.  Its new cell has no cell above, since all earlier
inner parts are $u$.  Any cell below it has entry greater than one.
Indeed if $\alpha_1=a$ the original first row used all ones, and
otherwise $p=a$ so that there were no cells below the first row in the
skew piece.  The inserted one is at the left end of its row.

For $m=1$ the first row still consists of $a$ ones and the word is
unchanged.  For $m>1$ the only possible ballot failure is an excess of
twos before the inserted one.  The first row now has $a-1$ ones.
Up to the inserted cell, all twos in the first $m$ rows belong to the
columns $u+1,\ldots,R+1$, because those rows originally had inner length
$u$.  Strict columns allow at most $R+1-u=a-1$ such twos.  This proves
the ballot condition, including when some intervening rows are empty.
After the insertion the prefix counts agree with the old counts.
Moving the one back recovers the candidate.
\end{proof}

The next elementary word operation is useful independently.  It is the
signature rule on adjacent letters, applied here in a situation with
at most one unmatched larger letter.  We give the proof for our reading
convention.

\begin{lemma}\label{min:delete}
Let $T$ be a ballot semistandard tableau on a skew diagram with a specified
removable outer corner.  On the class where the entry of the corner is
a fixed $d$, one can delete the corner and add a detached singleton
at the end of the reading order, preserving content, by a polynomial-time
injection with polynomial-time image test.
\end{lemma}

\begin{proof}
Delete the cell and start with $i=d$.  If any prefix now has more
$i+1$ than $i$, change the letter $i+1$ at the end of the shortest such
prefix to $i$.  Increase $i$ by one and repeat this test.  When there
is no failure, append the current $i$ in the singleton.

At the start of each test the only possible failure is for the pair
$i,i+1$, and the excess is at most one.  This follows first from the
single deletion.  A change adds two to the difference between the
counts of $i$ and $i+1$ in the affected prefixes, and can introduce an
excess of at most one for the next pair.  For the preceding pair no
excess arises.  Indeed, for the initial test the additional $i$ merely
replaces the deleted one in a suffix of the affected prefixes.
At later tests the previous change removed one $i$ and increased
the number of $i-1$ in a suffix.  The new offending position must
belong to this suffix, since the earlier prefixes were valid for $i,i+1$
before that previous change.  Thus the restoration of a single $i$
cannot harm the preceding inequality.  The process terminates since the
letters are bounded.  The final singleton restores exactly the prescribed
content, a partition, so the last prefix is valid too.

For semistandardness, pair each $i+1$ in the word with the most recent
available $i$ before it.  The offending $i+1$ is the unique unpaired
one.  Its left neighbor cannot be another $i+1$, since the next prefix
would then have excess two.  Nor can the upper neighbor be $i$.
Otherwise every consecutive $i+1$ immediately to the right in that
row would also have $i$ above it, by the skew shape, weak rows and strict
columns.  These upper letters would be available through the offending
position.  In fact the rest of the upper row to the left has letters
at most $i$, and the part of the lower row farther right has letters
strictly larger than $i+1$.  Hence there would be a partner after all.
Changing the offending letter to $i$ therefore preserves both row and
column conditions.

In the changed word the modified letter is the first unpaired $i$.
All earlier occurrences of $i$ had already been used before the
offending position.  Every later $i+1$ originally found a partner after
that position, so none needs the new $i$.  The final singleton value
determines how many changes took place.  Remove it and undo the changes
in decreasing index order, each time raising the first unpaired $i$
to $i+1$.  Restore the specified corner with entry $d$.  To recognize
the image, reject any invalid step, check the recovered tableau and
apply the forward map for exact comparison.  There are at most as many
changes as distinct possible letters, and each test scans a word of
the given size.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{min:one}]
After Lemma~\ref{min:move}, column $R+1$ of $\bar\zeta/\rho'$ starts
in row one and runs through row $t-1$.  Its last cell is the corner
removed in passing from $\bar\zeta$ to $\bar\zeta'$.  Its letter is
necessarily $t-1$.  Strict columns give the lower bound.  A ballot
semistandard tableau has entries at most $j$ in row $j$, by induction
using the rightmost letter of each row.  This gives the reverse bound.
Apply Lemma~\ref{min:delete} to this corner, including the detached
$H$ in the word.  The result is a partner tableau.

Discard exactly the images of this composition in the distinguished
summands.  The inverse tests include the reversal of Lemma~\ref{min:move}
and verification of the original candidate tableau.  Distinct candidates
use distinct partners, and different choices of the internal product
data are kept separate.  The discarded objects account for every negative
term of \eqref{min:exp} with its exact multiplicity.  This proves positivity.

Finally $r\le\omega_1$ forces $|\rho|\ge\max\{\lambda_1-\omega_1,0\}$,
giving $q\le Q$.  Here $Q=k-\mu_1+\min\{\lambda_1,\omega_1\}\le k$.
The expansions \eqref{min:dist1} and \eqref{min:dist2} use size $q$
at a partner.  Each partition and tableau has at most
$n$ cells.  The tests described above involve polynomially many comparisons
and word operations.
\end{proof}

\begin{example}\label{min:worked}
For $\lambda=(3,2,2,1,1)$, $\mu=(7,1,1)$, $\nu=(2,2,2,2,1)$,
we have $R=u=1$, $m=L=2$, $b=2$.  The candidate has
$\rho=(1,1)$, $\zeta=\nu$, $q=0$ and $t=4$.  The partner has
$\rho'=(1)$ and $\zeta'=(2,2,2,1,1)$.  One can follow the candidate
word with vertical bars marking row ends,
\[
 11\mid 2\mid 32\mid4
 \ \longmapsto\ 1\mid21\mid32\mid4
 \ \longmapsto\ 1\mid21\mid2\mid3\mid4 .
\]
In the second step the corner letter $3$ is removed.  The last $4$
then violates ballot, so it becomes $3$ and a $4$ is appended in
the detached cell.  The two contributing positive pairs before removal
have counts two for this partner and one for
$(\rho',\zeta')=((1),(2,2,2,2))$.  The single deletion leaves two.
\end{example}

\begin{remark}\label{min:failure}
When both isolation tests fail one cannot simply subtract the candidate
from its proposed partner.  For $\lambda=(4,4)$, $\mu=(3,1,1,1,1,1)$,
$\nu=(3,3,1,1)$ take $\rho=(1,1,1)$ and $\zeta=(2,2,1,1)$.
Here $R=u=1$, $b=2$, $m=3<L=5$.  Both $D$ and $F$ are columns of
size two up to translation, so their internal product is the trivial
character.  The candidate skew factor is a row of size two and the
candidate contributes one before its sign.  For the partner,
$D'$ is a column of size three and $F'$ has two cells in its second
row.  Its character cannot contain the sign character, since a
Littlewood--Richardson filling of column content would need distinct
letters in that row in decreasing reading order.  Thus $s_{D'}*s_{F'}$
has no trivial constituent, and the partner contributes zero to
$s_{(4)}$.  This example concerns this particular assignment of partners.
\end{remark}

\subsection{When the smaller factor has polynomial witnesses}

We record the verifier argument in a form that will also apply to the
stability calculation below.  All input sizes refer to unary partitions.

\begin{proposition}\label{min:small}
Suppose a positive reduction uses polynomially verifiable data of
polynomial length together with one object for a Kronecker coefficient
of size $q\le n$.  The following alternatives suffice to complete a
polynomial-time verifier.
\begin{enumerate}
 \item $q\le C\log^2(2+n)$ for a fixed constant $C$.
 \item A specified smaller partition is contained in a hook.
 \item A specified smaller partition has at most two rows or at most
 two columns.
\end{enumerate}
For Theorem~\ref{min:one} one can bound $q$ by $Q$ in the first test
and use either $\bar\mu$ or $\alpha$ as a containing shape in the other
two tests.
\end{proposition}

\begin{proof}
In the first case use a label between one and the smaller coefficient,
inclusive.  Compute the bound deterministically by the character formula.
For $q>0$ the number of partitions through size $q$ is $\exp(O(\sqrt q))$.
Indeed at $x=\exp(-1/\sqrt q)$ the logarithm of the partition product is
\[
 \log\prod_{r\ge1}(1-x^r)^{-1}
 =\sum_{j\ge1}\frac{1}{j(e^{j/\sqrt q}-1)}
 \le\sqrt q\sum_{j\ge1}j^{-2},
\]
and an extra factor $x^{-q}$ bounds the cost of dropping the weights.
For each cycle type use Murnaghan--Nakayama with a table indexed by
subpartitions and remaining suffixes of that cycle type.  Even trying all
subpartitions at each step to test a border strip gives time
$\exp(O(\sqrt q))$ up to polynomial factors.  The character bounds
by factorials and the common denominator $q!$ for the character sum
give polynomial bit lengths, also for intermediate sums.  The time
is polynomial in $n$ for the stated range.  This method uses signed
arithmetic inside the verifier.

In the second case every nonempty subpartition of a hook is a hook,
so one may use Liu's version of the colored tableau rule \cite{Bla,Liu}.
The entries, colors and ordering of each tableau and the prescribed
word tests have polynomial length and verification time.  In the third
case use the marked forests of \cite[Theorem~1.1 and
Proposition~6.5]{LP}.  For two columns transpose that partition and
one other, twisting twice by the sign representation.  The empty
coefficient has one marker in all three cases.

In Theorem~\ref{min:one}, $U\subseteq\bar\mu$ and $H\subseteq\alpha$
in every contributing term.  The same containments hold in both expansions
of Lemma~\ref{min:single}, by the symmetry of the lower indices of
Littlewood--Richardson coefficients and ordinary skew expansion.
The bound on $q$ was proved in \eqref{min:bound}.
\end{proof}

Throughout we use one fixed encoding of each partition, tableau and
auxiliary choice, padded uniquely to the certificate length.  If more
than one procedure applies, one is chosen deterministically before
counting.  This applies also to permutations and double transpositions
of the inputs.  With zero stipulated off each polynomially recognizable
class, the resulting functions are in $\sharpP$.  A positive reduction
can also be iterated when the next applicable rule is fixed by a
polynomial-time test and leaves just one problem of strictly smaller size.
There are then at most $n$ stages on any witness.  This observation gives
a verifier for the original count only when all the resulting branches
have valid terminal rules.

\section{Separation at an interior row}\label{min:interiorsection}

There is no need to insist that the separated row be the first.
The main issue in moving down the diagram is to control contacts on
both sides of the row.  We use a gap above the chosen row in one
diagram.  In the other, a small overlap below the row can sometimes
be allowed because the affected determinant terms are too wide.

Continue to use $\lambda=(n-k,\alpha)$, $\omega=\mu\cap\nu$ and
$\delta=|\omega|-\lambda_1\ge0$.  Choose $i$ with $\omega_i>0$ and
write $r=\omega_i-\delta$ for this section.  Our three tests are
\begin{align}
 \omega_{i-1}-\delta+\mathbf1_{\mu_i=\omega_i}&\ge\mu_i
       &&\text{if }i>1,\label{min:above}\\
 r&\ge\mu_{i+1},\label{min:below}\\
 r&\ge\min\{\nu_{i+1},\ \omega_{i+1}+\mu_i-r-1,\
                         \omega_{i+1}+\lambda_2-1\}.
                         \label{min:contact}
\end{align}
The last two alternatives in \eqref{min:contact} have different
explanations.  One counts boxes available for the row below, and the
other uses the maximum width in a product contributing to $s_\alpha$.

For a partition $\pi$ let $\pi^{\widehat i}$ denote deletion of its
$i$th part, without changing any other part.  For each
$\tau\subseteq\omega$ of size $\lambda_1$ put
\[
 a=\mu_i-\tau_i,\qquad D=\mu^{\widehat i}/\tau^{\widehat i}.
\]
Choose an intermediate shape $\rho$ with
\begin{equation}\label{min:empty}
 \tau\subseteq\rho\subseteq\nu,\qquad
 |\rho|=|\tau|+a,\qquad \rho_i=\tau_i.
\end{equation}
The final condition says that row $i$ of $\rho/\tau$ is empty.

\begin{theorem}\label{min:interior}
Under \eqref{min:above}--\eqref{min:contact} one has
\begin{equation}\label{min:iform}
 g_{\lambda,\mu,\nu}
  =\sum_{\tau,\rho}
  \left\langle s_\alpha,\,
    s_{\rho/\tau}\bigl(s_D*s_{\nu/\rho}\bigr)\right\rangle
\end{equation}
with the choices just described.  Thus one needs only positive
Littlewood--Richardson expansions and a Kronecker coefficient of
size $k-a$ in each term.
\end{theorem}

For $i=1$ the alternatives of \eqref{min:contact} recover case~1 of
Theorem~\ref{min:one}.  At an interior index it is possible for the
upper test at $i$ to hold even though the separation test at row one
fails.  The extra unit in \eqref{min:above} allows the deficit to be
spent where the row in question is nonempty.

\subsection{Removing and restoring an occupied row}

Let $\mathcal I$ be the span of Schur functions with first part
greater than $\lambda_2$.  This is an ideal for ordinary multiplication,
since every term in a Littlewood--Richardson product contains both
factors.  In particular the coefficient of $s_\alpha$ vanishes on
$\mathcal I$.  We will only reduce modulo this ideal after the internal
product has been expanded by restriction.

\begin{proof}[Proof of Theorem~\ref{min:interior}]
For $0\le l\le k$ use
\[
 W_l=\sum_{\substack{\tau\subseteq\omega\\|\tau|=n-l}}
          s_{\mu/\tau}*s_{\nu/\tau}.
\]
Use the same definitions of $a,D$ for these $\tau$.  Each row of
$\tau$ is at most $\delta$ cells short of the corresponding row of
$\omega$, so $\tau_i\ge r\ge\mu_{i+1}$.  When $a>0$ we also have
$\tau_{i-1}\ge\mu_i$ if $i>1$.  Indeed when $\mu_i=\omega_i$,
at least one of the $\delta$ possible missing cells is at row $i$.
When $\mu_i>\omega_i$ use \eqref{min:above} without the extra unit.
The row is thus separate in $\mu/\tau$ and
$s_{\mu/\tau}=h_a s_D$.  For $a=0$ the empty row can be deleted
as well, since the pieces above and below it have disjoint columns.

Apply \eqref{min:res}.  A term of $W_l$ is now indexed by
$\tau\subseteq\rho\subseteq\nu$ with $|\rho|=|\tau|+a$, initially
without the last constraint of \eqref{min:empty}.  It equals
\begin{equation}\label{min:wterm}
 s_{\rho/\tau}\bigl(s_D*s_{\nu/\rho}\bigr).
\end{equation}
Let $V_l$ denote the sum of the terms with $\rho_i=\tau_i$.
We claim
\begin{equation}\label{min:convolution}
 W_l\equiv\sum_{q=0}^l h_q V_{l-q}\pmod{\mathcal I}.
\end{equation}

Fix a term with $q=\rho_i-\tau_i>0$.  We have
$\rho_i\le\tau_i+a=\mu_i$.  Therefore row $i$ and everything below
it are separate from the rows above in $\rho/\tau$.  Put $\tau^+$
equal to $\tau$ with $\tau_i$ increased to $\rho_i$.  It is a partition
in $\omega$, using the upper gap just proved, $\rho_i\le\mu_i$ and
$\rho\subseteq\nu$.  We shall show
\begin{equation}\label{min:isplit}
 s_{\rho/\tau}\equiv h_q s_{\rho/\tau^+}\pmod{\mathcal I}.
\end{equation}
There are at most $a-1$ added cells below row $i$, so
\[
 \rho_{i+1}\le\min\{\nu_{i+1},\,\omega_{i+1}+\mu_i-r-1\}.
\]
If this bound is at most $r$, row $i$ is separate from below too,
and \eqref{min:isplit} holds as an equality.  In the remaining case
we have $r\ge\omega_{i+1}+\lambda_2-1$.  Use the Jacobi--Trudi
determinant of the piece starting in row $i$.  Its first row starts
with $h_q$, and every entry in position $j\ge2$ of that row is
\[
 h_{\rho_i-\tau_{i+j-1}+j-1},\qquad
 \rho_i-\tau_{i+j-1}+j-1
 \ \ge\ r+2-\omega_{i+1}\ >\ \lambda_2.
\]
All such entries are in $\mathcal I$.  Expansion along the row leaves
$h_q$ times the determinant of the lower piece.  Multiplying back by
the upper piece proves \eqref{min:isplit}.

Increasing $\tau_i$ to $\rho_i$ leaves $D$ and $\nu/\rho$ unchanged
and decreases $a$ by $q$.  Thus we obtain an empty-row term at level
$l-q$.  Conversely, take any such term at level $l-q$ with inner
shape $\tau^+$ and decrease its $i$th part by $q$.  The resulting
value satisfies
\[
 \tau^+_i-q\ \ge\
 \omega_i-\bigl(|\omega|-(n-l+q)\bigr)-q
 =\omega_i-(|\omega|-n+l)\ \ge\ r\ \ge\ \mu_{i+1}.
\]
It is nonnegative and at least the next part, so the resulting list
is a partition contained in $\omega$.  The size constraint on $\rho$
still holds, since the new $a$ increases by exactly $q$.  This is the
inverse construction.  Together with $q=0$ it proves
\eqref{min:convolution}, including multiplicities.

Multiply the convolution by the inverse series with coefficients
$(-1)^j e_j$ and take degree $k$ in the series variable.  This gives
$\sum_{j=0}^k(-1)^j e_j W_{k-j}\equiv V_k$ modulo $\mathcal I$.
Taking the coefficient of $s_\alpha$ and using \eqref{eq:firstrow}
gives \eqref{min:iform}.
\end{proof}

\begin{example}\label{min:interiorwidth}
The width alternative alone suffices for
$\lambda=\nu=(3,1,1)$, $\mu=(3,2)$ and $i=2$.
Here $\omega=(3,1)$, $\delta=1$ and $r=0$.  The three entries
in the minimum in \eqref{min:contact} are $1,1,0$.
The inner shape $\tau=(3)$ has no choice of $\rho$ with its second
row empty.  For $\tau=(2,1)$ there are two choices,
$(3,1)$ and $(2,1,1)$.  In each case the three skew diagrams in
\eqref{min:iform} are singletons.  The contribution of each is the
coefficient of $s_{(1,1)}$ in $h_1^2$, so the answer is two.
\end{example}

\begin{example}\label{min:badinterior}
The last inequality cannot be dropped.  For
$\lambda=(2,2)$, $\mu=(3,1)$, $\nu=(2,2)$ and $i=1$,
we have $r=1$, whereas all three quantities inside the minimum
in \eqref{min:contact} are two.  The right side of \eqref{min:iform}
gives one.  The shape $\tau=(1,1)$ has no admissible $\rho$, while
$\tau=(2)$ contributes via $\rho=(2,1)$.  The true coefficient is
zero, as $[2,2]\otimes[2,2]=[4]+[2,2]+[1^4]$ in character notation.
\end{example}

\subsection{An effective test for a tableau rule}

\begin{corollary}\label{min:chain}
Fix an index passing \eqref{min:above}--\eqref{min:contact}.
Suppose that for every $\tau\subseteq\omega$ of size $\lambda_1$ no
column of $D=\mu^{\widehat i}/\tau^{\widehat i}$ meets two rows.
This additional hypothesis can be checked in polynomial time.  On this
class \eqref{min:iform} gives a $\sharpP$ interpretation using only
partitions and Littlewood--Richardson tableaux.
\end{corollary}

\begin{proof}
Cells in a column of a skew partition occupy an interval of rows.
It suffices to test each adjacent pair of rows after deletion.  If these
come from original indices $j<j'$, their skew intervals overlap exactly
when $\tau_j<\mu_{j'}$.  To test existence impose the extra upper bound
$\tau_j\le\mu_{j'}-1$ and ask for a weakly decreasing list below
$\omega$ with sum $\lambda_1$.  A Boolean table of states records
the current row, last chosen value and partial sum.  From each state
try every nonnegative next value at most the last value and the new
cap, rejecting partial sums above the target.  Start with last value
$n$ and sum zero, and require the final sum $\lambda_1$.  Using the
original lists of parts, including the deleted index in the size
test, makes this a polynomial-time test for each pair.

Under the hypothesis, $s_D$ is the product of the complete functions
of its row lengths $d_1,\ldots,d_s$ in order.  The tensor and restriction
calculation of \eqref{min:res} now uses the product of all the row groups.
It gives
\[
 s_D*s_{\nu/\rho}
  =\sum_{\substack{\rho=\xi^0\subseteq\xi^1\subseteq\cdots
                         \subseteq\xi^s=\nu\\
             |\xi^j|-|\xi^{j-1}|=d_j}}
       \prod_{j=1}^s s_{\xi^j/\xi^{j-1}}.
\]
Consequently a witness chooses $\tau,\rho$, this chain, and one
ballot tableau of content $\alpha$ on the detached product of
$\rho/\tau$ and the successive skew factors, in order.  Empty rows
give forced chain steps.  Every choice and test takes polynomial
space and time in unary size.  If the class allows several indices
$i$, choose the least passing all tests before counting.
\end{proof}

\begin{example}\label{min:growing}
Let $m\ge2$ and let $P$ have $m$ parts with $P_m=5m$.
Use consecutive differences $P_j-P_{j+1}=m$ except for
$P_1-P_2=m-1$.  Set
\[
 \mu=(P,4m-1,2m,m),\quad
 \nu=(P,4m-1,3m),\quad
 \lambda=(n-2m,\alpha)
\]
for any partition $\alpha$ of $2m$, where $n=|\mu|=|\nu|$.
The deficit is $\delta=m$.  The shared first-row separation
\eqref{eq:shared} fails by one.  At $i=m+1$ we have
$r=3m-1<\nu_{i+1}$, while
$\omega_{i+1}+\mu_i-r-1=3m-1$.  The upper gap and
\eqref{min:below} also hold.

In $D$, the only possible problem among the rows of $P$ would be
$\tau_1<P_2$.  This uses the entire deficit $m$, leaving row two
empty.  Across the deleted row the gap is more than sufficient, and
$\tau_{i+1}\ge m$ separates the last two rows.  Corollary~\ref{min:chain}
therefore applies.  The counts can be large.  Spend one unit of
deficit at each row of $P$ and none elsewhere.  Then $a=0$,
$\rho=\tau$, and the two skew characters in the term are both
permutation characters on words of content $(m,1^m)$, up to a change
of alphabet.  Align all the singletons on either side with the
repeated letter on the other side.  Every ordered pair of letters
now occurs at most once.  The stabilizer of the pair of words under
simultaneous position permutations is trivial.  Its orbit affords
the regular representation, so this term alone contributes at least
the number of standard tableaux of $\alpha$.  All three Durfee
squares can grow, for instance with $m=2s^2$ and
$\alpha=((2s)^{2s})$.
\end{example}

The hypotheses of Corollary~\ref{min:chain} concern row gaps and a
finite feasibility test.  They require neither a typical shape nor a
fixed bound on the side of a Durfee square.  For comparison, the recent
preprint \cite[Theorem~1.1]{VN} gives a counting result on a Cartesian
cube of density tending to one, using character estimates, and
\cite{CP} gives a bit complexity bound in terms of the Durfee ranks
of the three inputs.  Example~\ref{min:growing} has a first part of
$\lambda$ within $2m$ of $n$ while $n$ grows quadratically in $m$.
Our assertion for these inputs is an explicit rule for each admissible
triple.  We make no density assertion.

\section{A ballot rule one step below a stability bound}\label{min:stability}

We next let the first parts of all three inputs vary together.
The relevant bound is a sufficient bound for Murnaghan stability.
One step below it, the jump in multiplicity is a Littlewood--Richardson
coefficient.  We locate this jump inside a positive expansion of the
stable value.  In one case the rule for the ordinary coefficient
keeps only those tableaux in a specified part of the expansion whose
first skew row contains a letter greater than one.

\subsection{The two possible terms}

Here we change parameters.  Write
\[
 \lambda=(n-a,\alpha),\quad
 \mu=(n-b,\beta),\quad
 \nu=(n-c,\gamma),
 \qquad (a,b,c)=(|\alpha|,|\beta|,|\gamma|).
\]
Order the inputs so $a\ge b,c$ and then $\beta_1\le\gamma_1$,
using zero parts when necessary.  Fix the remaining ties.  Put
\begin{equation}\label{min:dh}
 d=b+c-a,\qquad h=\lambda_1-\lambda_2.
\end{equation}
In particular $d\le\min\{b,c\}$.  Write $R(\alpha,\beta,\gamma)$
for the reduced Kronecker coefficient, that is, the eventual value
with the tails fixed and the common size increasing.  The bound
$h\ge d$ means $n\ge b+c+\alpha_1$.  This is one of the classical
sufficient bounds, as in \cite[Corollary~3.6]{min-BDO}.  Other bounds
can give stability earlier for particular triples.

Write $c^E_{P,Q}$ for a Littlewood--Richardson coefficient and use
the convention
\begin{equation}\label{min:lrthree}
 c^E_{P,Q,S}=\sum_J c^J_{P,Q}c^E_{J,S}.
\end{equation}
Our objects remember the intermediate partition $J$ and both tableaux.
The grouping matters for the deletion test.  We use the two formulas
of Briand, Orellana and Rosas \cite[Theorem~1.1 and Lemma~2.1]{BOR}.
The first ingredient we need is Littlewood's expansion
\begin{equation}\label{min:stable}
 R(\alpha,\beta,\gamma)=
 \sum g_{u,v,z}\,
      c^\beta_{u,s,t}\,
      c^\gamma_{v,t,r}\,
      c^\alpha_{z,s,r}.
\end{equation}
The sum is over partitions $u,v,z,s,t,r$ with
$|u|=|v|=|z|=k$.  In this section $k$ denotes this common size.
Empty partitions are allowed.  Comparing the three sizes gives
\begin{equation}\label{min:balance}
 b=k+|s|+|t|,\quad c=k+|t|+|r|,\quad
 a=k+|s|+|r|,\qquad k+2|t|=d.
\end{equation}
Thus the reduced coefficient vanishes for $d<0$ and is
$c^\alpha_{\beta,\gamma}$ when $d=0$.  The positive expansion
\eqref{min:stable} is also related to the partition algebra
description in \cite[Corollary~4.5]{min-BDO}.  For stable coefficients
there are tableau rules in other families, including the co-Pieri and
maximal depth triples of \cite{min-BDE}.  Here the issue is how to
retain the right part of \eqref{min:stable} when the ordinary coefficient
can still differ from it.

The second ingredient is the recovery formula
\begin{equation}\label{min:recovery}
 g_{\lambda,\mu,\nu}
  = \sum_{j=1}^{\ell(\mu)\ell(\nu)}
    (-1)^{j-1} R(B_j(\lambda),\beta,\gamma),
\end{equation}
where $B_j$ again deletes row $j$ and adds one cell to each earlier
row.  The sizes $n-\lambda_j+j-1$ increase strictly with $j$.
The term $j=1$ has size $a$ in the first argument.  The increase at
$j=2$ is $h+1$.  Applying \eqref{min:balance} to each new first
argument yields
\begin{align}
 g_{\lambda,\mu,\nu}&=R(\alpha,\beta,\gamma)
                        &&(h\ge d),\label{min:stabilized}\\
 g_{\lambda,\mu,\nu}&=R(\alpha,\beta,\gamma)-c^A_{\beta,\gamma}
                        &&(h=d-1),\label{min:jump}
\end{align}
where in the second case
\[
 A=(\alpha_1+d,\alpha_2,\ldots).
\]
Indeed $h=d-1$ implies $d\ge1$, so $b,c>0$ and the summation
range contains $j=2$.  That term has size exactly $b+c$ in the first
argument, and all later terms vanish.  Increasing each first part by
one now puts the triple in \eqref{min:stabilized}.  Thus the subtracted
coefficient is exactly the jump.  These identities follow from the
cited formulas.  The following rule realizes the subtraction by
discarding identifiable objects.

\begin{theorem}\label{min:ballot}
For $h\ge d-1$, the ordinary coefficient has a positive reduction
using Littlewood--Richardson tableaux and at most one Kronecker object
of size at most $d$ when $d\ge0$.  For $d<0$ the coefficient vanishes.
When $d=1$ every triple is covered and tableaux suffice.  For unary
inputs the count is in $\sharpP$ in this range whenever $d$ is at
most $C\log^2(2+n)$ for fixed $C$, or one of the tails is a hook or
has at most two rows or two columns.
\end{theorem}

\subsection{The distinguished choices}

The case $h\ge d$ uses \eqref{min:stable} directly.  Assume henceforth
$h=d-1$ and let
\[
 x=\max\{0,\beta_1-\alpha_1\}.
\]
If $\beta\not\subseteq A$ or $2x>d$, take the whole list of
\eqref{min:stable} unchanged.  In the first case the correction is
zero by containment.  In the second case, assuming containment, at
most $d-x$ columns beyond column $\alpha_1$ meet $A/\beta$.
Thus at most $\alpha_1+d-x$ columns are available for the $\gamma_1$
ones, but $\gamma_1\ge\beta_1=\alpha_1+x$ is larger.

In all remaining cases put
\[
 B=(\beta_1-x,\beta_2,\ldots),\qquad
 k=d-2x,\qquad m=d-x.
\]
The condition $\beta\subseteq A$ gives $\beta_2\le\alpha_2$, hence
$B$ is a partition contained in $\alpha$.  Choose $u$ to consist
of the first $k$ cells of $B$ in row order from top to bottom, left
to right.  This is possible since $0\le k\le b-x=|B|$.
On $B/u$ put $1,2,\ldots$ in each column from top to bottom.
Call this tableau $T$ and its content $s$.  Column tops move weakly
upwards to the right, which gives weakly increasing rows.  Each
letter above one has its predecessor earlier in the word in the same
column, so the word is ballot and $s$ is a partition.

Use the following fixed choices in \eqref{min:stable}.  A single
marker represents $g_{u,(k),u}=1$ because the row indexes the trivial
representation.  A row of size zero means the empty partition.
\begin{enumerate}
 \item Set $v=(k)$, $z=u$, $t=(x)$, and use $u,s$ as just constructed.
 \item For $\beta$ use intermediate partition $B$, first tableau $T$,
 and the row of $x$ ones on $\beta/B$.
 \item For $\gamma$ use intermediate partition $(m)$ and the unique
 first tableau for $c^{(m)}_{(k),(x)}$.  Leave the second tableau free.
 \item For $\alpha$ use intermediate partition $B$ and first tableau
 $T$.  Leave its second tableau free.
\end{enumerate}
The common content $r$ of the two free tableaux varies.  The number of
objects with these choices is
\begin{equation}\label{min:distinguished}
 \sum_r c^\gamma_{(m),r}\,c^\alpha_{B,r}
   = [s_\gamma]\, h_m s_{\alpha/B}.
\end{equation}
The bracket denotes a Schur coefficient.  This equality follows on
expanding $s_{\alpha/B}$.  It allows us to replace the entire indicated
part by a different list, with no separate choice of $r$.

\subsection{A test at the join}

\begin{proof}[Proof of Theorem~\ref{min:ballot}]
Keep all ordinary objects outside the distinguished choices.  In place
of the distinguished part use ballot semistandard tableaux of content
$\gamma$ on a detached row of length $m$ followed by $\alpha/B$.
Apply this retention test.
\begin{enumerate}
 \item If $x>0$, keep none of these tableaux.
 \item If $x=0$, keep a tableau exactly when the first row of
 $\alpha/B$ contains an entry greater than one.  Row one means the
 row indexed by the first part of $\alpha$, even if it is empty in
 the skew diagram.
\end{enumerate}

Before the test the detached product counts \eqref{min:distinguished}.
Its first row must consist entirely of ones.  For $x>0$ the first
row of $\alpha/B$ is empty.  The first row of $A/\beta$ has length
$m$ and lies entirely to the right of all lower rows, which agree
with those of $\alpha/B$.  Consequently the entire detached count
equals the correction.

For $x=0$ we have $B=\beta$ and $m=d$.  Move the detached row to
the right end of row one of $\alpha/\beta$.  This leaves the word
unchanged and puts the added cells in columns strictly beyond
$\alpha_1$, where no lower cells occur.  The only possible violation
is a decrease at the join, precisely the condition for retention.
If the join succeeds the result is a ballot tableau on $A/\beta$.
Conversely the last $d$ cells of the first row of any such tableau
are ones and can be detached to recover the original filling.
The successful joins therefore count $c^A_{\beta,\gamma}$, and the
failures supply the correct residual count in \eqref{min:jump}.

For $d=1$, \eqref{min:balance} forces $k=1$ and $t=\varnothing$.
The internal coefficient is one.  In general a nonzero term has
$u\subseteq\beta$, $v\subseteq\gamma$, $z\subseteq\alpha$ by
\eqref{min:lrthree}.  Apply Proposition~\ref{min:small} with
$k\le d$.  The two lists at the boundary are distinguished by one
tag.  Checking whether the ordinary object has the prescribed choices
and checking the alternative tableau test both take polynomial time.
This proves all the claims.
\end{proof}

\begin{example}\label{min:joinexample}
Take $\lambda=(3,2,1,1)$, $\mu=(5,1,1)$ and $\nu=(3,3,1)$.
Here $d=2$, $h=1$, $x=0$.  The detached row has two ones.
The remaining cells of $\alpha/\beta$ are at $(1,2)$ and $(3,1)$.
They can read $1,2$ or $2,1$.  Both choices are ballot after the
initial ones, and only the second survives the join test.  There
is one object outside the distinguished choices.  Indeed $k=0$
would require $t=(1)$, $s=(1)$ and $|r|=3$.
The possible $r$ are the common one-cell deletions of
$\alpha=(2,1,1)$ and $\gamma=(3,1)$, giving just $(2,1)$.
For $k=2$ the only contributing choice is the distinguished one
before choosing its last two tableaux.  Thus the ordinary coefficient
is two and the next coefficient with fixed tails is three.
\end{example}

\subsection{Counting hardness at the boundary}

We exhibit two separate reductions from an arbitrary
Littlewood--Richardson count.  In the first, the possible correction
vanishes and the stable expansion has a forced choice of three corners.
In the second, the correction itself encodes the given count.  In
particular, a jump between two consecutive values can be difficult to
compute even where the smaller Kronecker object has size one.

\begin{theorem}\label{min:hardness}
On triples with $d=1$ and $h=0$ the ordinary Kronecker coefficient
and the jump obtained by adding one cell to each first row both admit
count-preserving reductions from unary Littlewood--Richardson coefficients.
Using \cite[Theorem~6.2]{Panova}, both functions are $\sharpP$-complete
under deterministic polynomial-time Turing reductions.
\end{theorem}

\begin{proof}
When $d=1$ the stable value can be written
\begin{equation}\label{min:corners}
 R(\alpha,\beta,\gamma)=
 \sum_{\alpha^-,\beta^-,\gamma^-}
 c^{\alpha^-}_{\beta^-,\gamma^-},
\end{equation}
where each minus sign denotes the deletion of one removable corner.
Indeed $u=v=z=(1)$ and $t=\varnothing$ in \eqref{min:stable}.
The first two products select $s=\beta^-$ and $r=\gamma^-$ by
Pieri.  Regrouping the third product to multiply by $s_{(1)}$ last
gives the displayed sum.  This regrouping is used here for counting.
The join test uses the original grouping \eqref{min:lrthree}.

We will repeatedly use the inequality $E_1\le P_1+Q_1$ when
$c^E_{P,Q}>0$.  The first row of a ballot tableau of shape $E/P$
consists of ones and there are $Q_1$ ones.  If $E_1=P_1+Q_1$,
deleting the first rows of all three partitions preserves the
coefficient.  In fact all ones have been used in that row.  Delete
it and decrease every remaining entry by one.  Conversely the
restored first row supplies enough ones for ballot since $Q_1\ge Q_2$,
and all cells below carry larger letters.  Containment of the tails
is exactly the remaining containment test.

Let $c^E_{P,Q}$ be given with $|E|=|P|+|Q|>0$.  Put
$l=\ell(E)$ and assume $\ell(P),\ell(Q)\le l$.  Pad by zeros and
form
\[
 P'=P+(1^l),\qquad Q'=Q+(1^l),\qquad E'=E+(2^l).
\]
We have $c^{E'}_{P',Q'}=c^E_{P,Q}$ by the determinant twist in
$l$ variables.  Multiplying each factor by $x_1\cdots x_l$ adds
one to each part, and the target gains two.  Terms of length greater
than $l$ vanish on this specialization and do not affect the stated
coefficient.

For the ordinary count set $M=|E|+2$ and use the tails and common
size
\begin{equation}\label{min:pad}
 \begin{aligned}
 \alpha&=(2M+1,E'),& \beta&=(M,P',1),\\
 \gamma&=(M,Q',1),& n&=|\alpha|+2M+1.
 \end{aligned}
\end{equation}
These are partitions.  In particular $M>P'_1,Q'_1$ and
$2M+1>E'_1$.  The sizes satisfy $b+c=a+1$, $a\ge b,c$, and
$n-a=\alpha_1$, as required.  Thus prepending the prescribed first
parts also gives partitions.  The correction in \eqref{min:jump}
is zero by the first-row inequality since $2M+2>2M$.
In \eqref{min:corners} that same inequality forces deletion from the
first row of $\alpha$ and forbids it from the first rows of $\beta$
and $\gamma$.  Equality then holds and we can erase these three
first rows.  The outer shape now has length $l$.  Each inner shape
must therefore have length at most $l$, by containment and symmetry.
Before deletion it had $l+1$ positive parts below its first row.
Only the bottom singleton can have been deleted.  Even when several
bottom parts are one there is only one such removable corner.  The
remaining coefficient is exactly $c^{E'}_{P',Q'}$.

For the jump take the same $M$ and instead use
\[
 \alpha=(2M-1,E),\qquad \beta=(M,P),\qquad
 \gamma=(M,Q),\qquad n=|\alpha|+2M-1 .
\]
Again $d=1$, $h=0$ and $a\ge b,c$.  The jump in
\eqref{min:jump} is $c^{(2M,E)}_{(M,P),(M,Q)}$, equal to
$c^E_{P,Q}$ by the first-row equality.

Each construction has linear total size in unary.
Invalid size or length cases of value zero and the empty unit case
can be handled by applying the same constructions to fixed examples
$c^{(3,1)}_{(1,1),(1,1)}=0$ and $c^{(2)}_{(1),(1)}=1$.
Membership in $\sharpP$ follows for the ordinary count from
Theorem~\ref{min:ballot} and for the jump directly from
\eqref{min:jump}.  Combining the two count identities separately with
the unary hardness theorem of \cite{Panova} gives the asserted
completeness.  That last conclusion depends on the cited preprint.
The count identities are independent of the complexity of the source
problem.
\end{proof}

\subsection{Finite checks}\label{min:checks}

We describe the checks separately because the definitions of the two
bounds and the ordering of the inputs differ.  In each test the
ordinary reference value is the symmetric group character inner product
\[
 \sum_{\theta\vdash n}
   \chi^\lambda(\theta)\chi^\mu(\theta)\chi^\nu(\theta)/z_\theta ,
 \qquad z_\theta=\prod_{j\ge1} j^{m_j(\theta)}m_j(\theta)! ,
\]
where $m_j(\theta)$ is the number of parts equal to $j$.
Straight and skew character calculations can both use rim-hook
removal, with the inner diagram held fixed in the skew case.

For \eqref{min:exp}, through size $11$ the ordered triples satisfying
$\delta\ge0$, $R\ge\mu_2$ and either $b\le1$ or
$b=2,\ \mu_2>\mu_3$ gave $57\,752$ comparisons, all in agreement.
To test repeated parts as well, through size $13$ take all ordered
triples in case~2 of Theorem~\ref{min:one}.  There were $19\,724$
comparisons and all agreed.  For each contributing negative term
and each fixed $H$ occurring in $s_D*s_F$, enumerate the candidate
and partner tableaux.  Check the intermediate filling and the inverse
word moves, removing each resulting tableau from the available partner
set.  Counting each candidate once at these indices, without repeating
for the multiplicity of $H$, gave $6\,048$ fillings.  Of these,
$2\,198$ had $m>1$, $1\,638$ used \eqref{min:dist2} and $1\,442$
required a change of letter after deletion.  These three counts can
overlap.

For \eqref{min:iform} sum, for each $\tau,\rho$, the quantities
\[
 \frac{\chi^\alpha(x\cup y)\,
       \chi^{\rho/\tau}(x)\,\chi^D(y)\,\chi^{\nu/\rho}(y)}
      {z_x z_y}
 \quad (x\vdash a,\ y\vdash k-a),
\]
where $x\cup y$ collects all parts.  All ordered triples through size
$11$ and all eligible indices gave $124\,930$ checks, of which
$4\,186$ required the width alternative in \eqref{min:contact}.
All agreed with the reference value.

For \eqref{min:jump}, keep $\lambda$ distinguished and order the
other two by first tail part, breaking ties lexicographically by tail.
Through size $12$ there were $15\,755$ triples satisfying
$a\ge b,c$, $d\ge1$ and $h=d-1$.  Direct character values at the two
successive sizes gave the predicted jump in every case, with
$3\,630$ positive jumps.  The corner formula agreed at the larger size
in all $6\,097$ cases with $d=1$.  The two exclusions before the
distinguished choices left $11\,104$ triples.  For the $1\,493$
with $x>0$ the distinguished count agreed with the correction by skew
character evaluation.  In the rest, direct ballot enumeration checked
both the detached count and the number passing the join.  These finite
checks supplement the arguments and are not used as hypotheses.
\section{Support bounds for explicit highest vectors}\label{sec:support}

The covering theorem requires only the names of selected tables once a tiling has been chosen. A natural way to certify that a coordinate can serve in the highest space is to exhibit a highest vector with a prescribed leading entry. We quantify the cost of listing such a vector. The expense depends on the basis. The bounds below are in the ordinary table basis, without any assumption on how the entries are computed.

For a vector $v$ let $\supp v$ denote its set of nonzero coordinates in that basis. In either model a highest vector of a fixed weight is killed by every operator $E_{ij}$ with $i<j$ on any axis. Here $E_{ij}$ replaces a single letter $j$ by $i$ and sums over occurrences, using exterior signs in the set version. It suffices to impose adjacent operators because their brackets generate the other operators. We will use arbitrary disjoint pairs on a single axis.

\subsection{What can be seen on two levels?}

Fix a table in $\supp v$. Choose a matching of pairs $i<j$ of levels along the first axis. At each line, indexed by the other two coordinates, fix the sum of the two cell counts in each pair at its value in this table. Fix all unpaired cells. The remaining slice of the coefficient array is nonzero. Each chosen raise preserves the fixed data, so the equations on this slice are still homogeneous and closed. The one-dimensional margins now impose only the prescribed total at the later level of each pair. Indeed the other two margins depend only on the line sums and the unpaired cells.

The choices on this slice form a Cartesian product. In the exterior case reorder the wedge basis by paired levels, then by lines within each pair, then by level within a line. This changes coordinates by signs. A move on a singly occupied line has sign $+1$ in this convention because the two positions are consecutive. A doubly occupied line cannot move. In either convention the operators on different pairs therefore act on distinct factors.

\begin{lemma}[Multiplying support bounds]\label{lem:distance}
Suppose a nonzero array on a finite product has all its one-factor fibers in prescribed linear codes $C_j$, meaning subspaces of the corresponding coordinate spaces. If every nonzero word of $C_j$ has at least $d_j$ nonzero entries, the array has at least $\prod_j d_j$ nonzero entries.
\end{lemma}
\begin{proof}
A nonzero fiber in the first direction selects at least $d_1$ different nonzero slices of codimension one. Each such slice satisfies the remaining conditions. Induct on the number of directions.
\end{proof}

\begin{lemma}[One symmetric pair]\label{lem:translation}
Over characteristic zero, or characteristic greater than $b$, a nonzero homogeneous polynomial $F$ of degree $b$ in variables $z_1,\ldots,z_s$ killed by $\sum_u\partial_{z_u}$ has at least $b+1$ monomials.
\end{lemma}
\begin{proof}
Translation by the same indeterminate on every variable fixes $F$, by the finite Taylor expansion. No variable divides $F$, since substituting the negative of that variable as the translation would then give zero. For $b>0$ choose a variable on which $F$ depends. Its partial derivative is nonzero and killed by the same operator. Differentiation loses at least one monomial, since some term omits the chosen variable. Induct from the constant case.
\end{proof}

For one multiset pair let $c_u$ be the fixed sum on line $u$ and $x_u,y_u$ the variables at the earlier and later positions. Each monomial factors formally as $\prod x_u^{c_u}$ times a monomial in $z_u=y_u/x_u$. Under this identification $\sum x_u\partial_{y_u}$ acts by $\sum\partial_{z_u}$. The degree in $z$ is the later part $\lambda_j$. The change of coordinates is injective on monomials. Combining the lemmas gives the following statement, in particular for the adjacent pairing.

\begin{theorem}[Multiset support]\label{thm:symmetric-support}
In the symmetric model,
\[
 |\supp v|\ \ge\ \prod_{(i,j)}(1+\lambda_j)
 \quad\text{and hence}\quad
 |\supp v|\ \ge\ \prod_{h=1}^{\lfloor\ell(\lambda)/2\rfloor}(1+\lambda_{2h})
\]
for every nonzero highest vector. Any one of the three margins can be used. The proof only requires the indicated raising equations, also over fields of characteristic greater than $n$.
\end{theorem}

\subsection{The exterior case}

In a binary pair let $b$ be the number of lines with only the later site occupied. This is the later margin minus the number of doubly occupied lines, hence constant on the chosen slice. The basis of the pair is indexed by $b$-subsets of the singly occupied lines. A raise deletes one member from the indexing subset, so its matrix is an unsigned inclusion matrix after the change of order above. The following familiar support phenomenon also occurs in the theory of trades and Johnson graphs \cite{Johnson,Trade}. We include the argument to specify exactly the coefficient regime.

\begin{lemma}[An inclusion kernel]\label{lem:trade}
Let $f$ be a nonzero weight function on the $b$-subsets of a finite set. Suppose that for every $(b-1)$-subset $J$ the sum over supersets of $J$ vanishes. In characteristic zero or characteristic greater than $b$, at least $2^b$ weights are nonzero.
\end{lemma}
\begin{proof}
Take $B$ with $f(B)\ne0$. The assertion is immediate if $b=0$. For $J$ of size less than $b$, sum the given equations over the $(b-1)$-subsets containing $J$. Each $b$-superset occurs $b-|J|$ times, so its class sum, taken over all such supersets, vanishes. Inclusion--exclusion now gives for every $I\subseteq B$
\[
 \sum_{A\cap B=I}f(A)
 =\sum_{I\subseteq J\subseteq B}(-1)^{|J|-|I|}\sum_{A\supseteq J} f(A)
 =(-1)^{b-|I|} f(B).
\]
These are $2^b$ disjoint nonempty support classes.
\end{proof}

Consequently for each supported table $T$ and each chosen matching, if $D$ is the sum of the numbers of later-only lines of its pairs, then $|\supp v|\ge2^D$. We next force $D$ to be large without knowing a single coefficient of $v$.

\begin{theorem}[Exterior support on squares]\label{thm:square}
Let $Q=(m^m)$ and $n=m^2$. In the binary model of margins $(Q,Q,Q)$ every nonzero highest vector has at least
\[
 2^{\,2m\lfloor m/2\rfloor/3}
\]
nonzero coordinates. This holds even if tables are grouped into orbits in the following sense. At least $2^{2m\lfloor m/2\rfloor/3}/(m!)^3$ distinct orbits under independent level permutations meet its support.
\end{theorem}
\begin{proof}
Assume $m\ge2$, since $m=1$ is immediate. Fix a supported table $T$ and let $L$ denote the number of occupied sites on a line. For each direction $a$ put $C_a=\sum L(m-L)$ over its parallel lines. This counts unlike pairs of sites in the direction. We claim
\begin{equation}\label{eq:poincare}
 \sum_a C_a\ge 2n(m-1).
\end{equation}
To verify it, take the indicator $f$ of $T$ on the uniform product $[m]^3$. Let $P_a$ average a function over its coordinate $a$. These are commuting orthogonal projections. The sum of $\|(I-P_a)f\|_2^2$ is at least $2\|f-P_1P_2P_3 f\|_2^2$. To see the factor two, decompose in a simultaneous eigenbasis of the projections. A component is counted once for each coordinate on which its average vanishes. A component counted just once would depend on only one coordinate and have mean zero. Its inner product with $f$ vanishes because every level of that coordinate has the same number $m$ of occupied sites. The remaining nonconstant components are therefore counted at least twice. The norm is with respect to uniform probability. The three summands are $C_a/m^4$ by the variance on individual lines, and the right side is $(2/m)(1-1/m)$. This proves \eqref{eq:poincare}.

Choose a direction with $C_a\ge 2n(m-1)/3$. For a pair of levels, the symmetric difference of their slices has size twice the number of later-only lines, since the two slices have equal size. Summing the latter numbers over unordered pairs gives $C_a/2$. A uniform matching of $\lfloor m/2\rfloor$ pairs contains each pair with probability $\lfloor m/2\rfloor/\binom m2$. Thus some matching has
\[
 D\ge \frac{\lfloor m/2\rfloor C_a}{m(m-1)}
 \ge \frac{2m\lfloor m/2\rfloor}{3}.
\]
Apply Lemmas~\ref{lem:distance} and~\ref{lem:trade}. Each orbit contains at most $(m!)^3$ tables, proving the last assertion.
\end{proof}

The exponential scale in $n$ survives division by $(m!)^3$. The proof used no information about the leading coordinate or even a choice of order on the table set.

\begin{corollary}[An unequal-margin estimate]\label{cor:unequal}
Suppose the three decreasing margins $w^a$ have length at most $m\ge2$, and pad them with zeros. For $n$ occupied sites in the cube, put
\[
 A=\sum_a\sum_{i<j}(w_i^a-w_j^a).
\]
A nonzero highest vector of this weight in the binary model satisfies
\[
 \log_2|\supp v|\ge
 \frac{\lfloor m/2\rfloor}{3m(m-1)}
 \left[mn(1-n/m^3)-A\right].
\]
\end{corollary}
\begin{proof}
Counting every nonconstant component at least once, the variance calculation gives $\sum C_a\ge mn(1-n/m^3)$. For each pair subtract the earlier-minus-later slice size from the symmetric difference before dividing by two. The result counts later-only lines exactly. Average over the three axes and the matching as above.
\end{proof}

\paragraph{Nonvacuity and the comparison with positive counting.}
For $m=s^2$, the triple $((s^s),(s^s),(1^{s^2}))$ has coefficient one by self-conjugacy and the sign twist. Sum $s$ copies componentwise, conjugate the first two partitions and sum $s$ copies of the resulting triple. Just after conjugation the three partitions are all $(s^{s^2})$. Thus the final triple is $(Q,Q,Q)$, and positivity follows by the product argument of Section~\ref{sec:sum}. The binary convention yields the same coefficient since $Q$ is self-conjugate.

There is a sharper comparison using a recent preprint. Nwabuisi's geometric counting theorem \cite[Theorem~1.2]{VN} would give polynomial witnesses and positivity for every sufficiently large square triple. Indeed each shape fits inside the indicated square of side $\lceil n^{51/100}\rceil$, and the trivial-to-trivial entry of the product of the three tensoring matrices is precisely $g$. The support bounds here apply to every explicit vector in one particular basis. They are fully consistent with that counting result. Our proof on the infinite subsequence does not require it.

\subsection{A modular counting rule and its cost}\label{sec:mod}

Here is an application in which support is part of the definition of the combinatorial object. Take the multiset tables of a given decreasing weight $(\lambda,\mu,\nu)$, ordered as in Section~\ref{sec:tiles}, and $n\ge1$. Put $L=3n(n-1)$ and take the smallest prime $p>\max(n,L)$. On these tables form a directed multigraph. For every unordered pair of occurrences and every coordinate on which they differ, exchange that coordinate and draw an arrow to the resulting table. Include loops and count all multiplicities. Add at each vertex
\[
 \sum_i(i-1)(\lambda_i+\mu_i+\nu_i)
\]
loops. Let $A$ send a unit vector to the sum of its outgoing destinations.

A counted object is a connected bipartite simple graph on a subset of the tables, with specified black and white classes and a marked black vertex. Each edge goes from an earlier black table to a later white table and carries a label in $\{1,\ldots,p-1\}$. Edges in this graph need have no relation to the arrows of the first graph. Test each vertex separately over $\mathbb F_p$, using the full table space.
\begin{itemize}
\item For a black vertex put $1$ there and the incident labels at the corresponding neighbors, with zeros elsewhere. Require $Ax=0$ for this vector.
\item For a white vertex put $-1$ there and the incident labels at the corresponding neighbors, with zeros elsewhere. Require $(A^{\mathsf t})^{p-1}y=y$.
\end{itemize}

\begin{theorem}\label{thm:mod}
The number of such rooted graphs is $g_{\lambda,\mu,\nu}$. Each marked table has at most one valid graph. Every black vertex has at least $\prod_h(1+\lambda_{2h})-1$ distinct neighbors, with the product over the pairs in Theorem~\ref{thm:symmetric-support}. The bound also holds with either other margin.
\end{theorem}
\begin{proof}
First work in characteristic zero. The matrix is the sum of the operators $E_{ji}E_{ij}$ for $i<j$ on each axis. After a raise, lowering the same occurrence gives the extra loop term, and lowering another occurrence gives exactly the listed exchanges. With the inner product inherited from the tensor power the two operators are adjoints. Thus the kernel consists of the highest vectors and has dimension $g_{\lambda,\mu,\nu}$.

To control primes, identify the monomial basis with orbits of three words under simultaneous permutation of positions. On words of content $\lambda$, the sum of transpositions on positions acts by exchanging unequal letters and contributing $\sum_i\binom{\lambda_i}2$ loops for equal letters. Thus the contribution from this axis is the transposition class sum minus $c(\lambda)I$ on that word factor, where
\[
 c(\rho)=\sum_i\left(\binom{\rho_i}2-(i-1)\rho_i\right).
\]
These operators pass to coinvariants for simultaneous permutation and their sum there is $A$. By Young's rule and the content formula for the class sum \cite{Sagan,Content}, the scalar on a constituent indexed by $\rho$ is $c(\rho)-c(\lambda)$ with $\rho$ dominating $\lambda$. This is nonnegative by summation by parts against the decreasing sequence $(\rho_i+\lambda_i-1)/2-(i-1)$. It is at most $n(n-1)$ since each content sum has absolute value at most $\binom n2$. Semisimplicity and the three commuting factor actions give a diagonalizable sum with spectrum in $\{0,\ldots,L\}$.

Consequently $\prod_{i=0}^L(A-iI)=0$ integrally. The roots remain distinct modulo $p$, so $A$ is still diagonalizable, and its integral characteristic polynomial preserves the multiplicity of zero upon reduction. Set $K=\ker_{\mathbb F_p} A$. By Fermat's theorem the second vertex test is membership in $\operatorname{im} A^{\mathsf t}=K^\perp$ under the usual coordinate pairing. The rational matrix $P=\prod_{i=1}^L(I-A/i)$ projects to the highest space. For each raise, $E_{ij}P=0$ reduces modulo $p$ since the denominators are units and the raise has integral entries. On $K$, $P$ is the identity. The support theorem therefore applies to every black test vector, proving the neighbor bound.

Call a position a leader if it is the first nonzero position of some vector of $K$. Write $I$ for the leaders and $J$ for all other positions. Row reduction gives $|I|=\dim K$ and unique vectors
\[
 x_i=e_i+\sum_{j\in J,\ j>i} b_{ij}e_j\in K
 \qquad(i\in I).
\]
They form the reduced echelon basis. For $j\in J$ put
\[
 y_j=-e_j+\sum_{i\in I,\ i<j} b_{ij}e_i.
\]
These vectors pair to zero with each $x_i$, and their distinct final positions and their number make them a basis of $K^\perp$. Its possible final nonzero positions are exactly $J$.

Draw black vertices $I$, white vertices $J$, and precisely the edges with $b_{ij}\ne0$, labeled by their representatives. The tests hold by the two kernel descriptions. For any black root take its connected component. All incident labels are retained at every vertex of the component.

Conversely, in any valid object the first test forces every black vertex into $I$ by its first nonzero position. The second forces every white vertex into $J$ by its last nonzero position. The distribution at a black vertex $i$ is therefore exactly $x_i$, since it has the prescribed coordinates on all of $I$. Likewise the white distributions are exactly $y_j$. Every incident edge at every included vertex is forced. Connectedness selects precisely the component of the root, proving the counting assertion.

\end{proof}

\subsection{An exact count by components and its limit}

For arbitrary decreasing margins form the matrix of all adjacent raises, stacking the individual maps. A column is a table. A row is a label (axis and adjacent levels) and one table of the raised weight. A nonzero entry is the number of occurrences giving that move in the symmetric convention. In the exterior convention a move to an occupied cell is forbidden, and the remaining entries have the sign of the reordering of the cells. Different moving lines give distinct output tables in one column.

Join two columns when they meet the same row with nonzero entries. Different components use disjoint rows. Kernel dimensions therefore add over components and the sum is the desired multiplicity by the highest weight criterion. The exterior convention conjugates one shape.

For any fixed positive integer $C$, this gives two functions in $\#\mathrm P$ bracketing the multiplicity for $n\ge1$. For each candidate table explore its component until exhaustion or until finding more than $n^C$ columns. Each neighbor is obtained by a raise and an inverse move, so generating the list is polynomial. In a completed small component accept just the free columns of rational row reduction, using lexicographic column order. The entries have magnitude at most $n$ and the determinant bound gives polynomial bit lengths. In a large component reject every table for the lower count, and accept every table for the upper count. Use a unique encoding of each table and deterministic search. In particular these functions coincide if all components are small.

On square margins the graph contains every one-axis permutation of each table in its component. To interchange two adjacent levels of equal size, leave their common entries fixed and match the surplus occurrences in the two slices in any order. Exchange each matched pair. This is a raise followed by the reverse of another raise to the same row. In the binary case both destinations of the exchange are vacant in their respective slices. Repetition gives the desired interchange, and adjacent interchanges generate all permutations. The orbit under permuting one axis can be bounded directly. For a cell $(i,j,k)$ let $a_i,b_j,c_k$ be the numbers of levels with slices identical to its three slices on the respective axes. At any occupied cell $a_ib_jc_k\le m^2$, since the full product of identical-slice classes is occupied. Average logarithms over a uniform occurrence. Every coordinate is uniform, so on at least one axis the class sizes $r_u$ satisfy $\sum_u r_u\log r_u\le(2m/3)\log m$. The orbit therefore has size $m!/\prod r_u!\ge m!/m^{2m/3}$. This holds for every component, including ones with zero kernel.

There is also a single very large component. Take all tables with cells $(i,j,\sigma_i(j))$ for a permutation $\sigma_i$ chosen independently at each level $i$. These have the required margins. Two consecutive values in one permutation can be exchanged by the same two-move operation along the third axis, keeping all other permutations fixed. This connects all $(m!)^m$ tables. Even identifying tables by permutations of levels on all three axes leaves at least $(m!)^{m-3}$ classes in that component for $m\ge3$.
\section{Checks, examples and remaining questions}\label{sec:check}

\subsection{What is checked by the accompanying programs}

The programs distinguish a combinatorial search from a character computation. In particular, the checker can fail even if the search successfully returns a list. The two calculations do not share an evaluation of a Kronecker coefficient.

\paragraph{Small tilings.}
For a chosen dominant target, enumerate all dominating triples. On each axis a tableau is constructed row by row from the remaining multiplicities, rejecting a weak-row or strict-column violation immediately. For a root and place, enumerate distinct permutations of each prescribed row and assign them to the occurrences of its old letter. Sort the resulting list of triples, merging duplicates of the same output. In the binary version discard collisions within an output. The algorithm of Lemma~\ref{lem:exchange} gives a search on occupied sets. The output uses the restricted universe justified by \eqref{eq:tile1}. Its tie order can differ from the exhaustive ordering in Section~\ref{sec:tiles}.

To evaluate the answer independently, for $\rho\vdash n$ put $z_\rho=\prod_i i^{m_i}m_i!$, with $m_i$ the multiplicity of $i$. Compare to
\[
  \sum_{\rho\vdash n}\frac{\chi^\lambda(\rho)\chi^\mu(\rho)\chi^\nu(\rho)}{z_\rho}.
\]
Conjugate the last shape first in the binary case. The checker uses expansion along the \emph{first column} of Jacobi--Trudi. For a shape $\beta$ the entry of row $i$ in that column is $h_{\beta_i-i+1}$. Its unsigned minor is the Schur function for $\beta$ with row $i$ deleted and one box added to every earlier row. On the given permutation, select cycles of total size $\beta_i-i+1$ for the trivial factor, and recurse on the remaining cycles and the minor. Cycles of equal length are distinguishable. The sign is $(-1)^{i-1}$. This describes a character calculation with no matching subroutine.

\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Model & Ordered inputs & Roots returned & Count disagreements\\
\midrule
Multiset & 287 & 140 & 0\\
Binary & 287 & 135 & 0\\
\bottomrule
\end{tabular}
\end{center}
The inputs are the empty triple, all ordered partition triples of a common size from one to four, and all ordered triples of size five with at most three rows in each shape. We checked that roots were distinct, had the required margins and, where applicable, had no repeated cell. The solver prints a representative root list when run on the example of Section~\ref{sec:intro}. It does not claim to produce the compatible choices across degrees used in Section~\ref{sec:sum}.

\paragraph{Elimination as a separate audit.}
In another check we built the integer vectors in Proposition~\ref{prop:elim} by summing over assignments to individual occurrences. We used exterior signs for the binary version. For degrees one through five in boxes of side lengths $(3,3,3)$ and $(2,3,4)$ and through seven in $(2,2,3)$, elimination modulo the least prime above the degree gave full rank upon adjoining the nonpivot units. Full rank modulo a prime certifies full rank over the rationals by the minor criterion. We did not use a converse. The two models together gave $1{,}488$ decreasing weight triples, $13{,}935$ tables and $635$ roots, counting repeated instances across boxes. The root counts agreed with the character calculation.

\paragraph{Directed edges and the block example.}
For an independent check of Theorem~\ref{thm:edges} remove horizontal strips in decreasing letter order. Record the signed change of net weights as each strip is removed. The shape left after removing the largest letter interlaces the original shape, and conversely every such interlacing choice restores a unique strip. With $1\le n\le17$, $k\le7$, equal lengths between one and four for $\mu,\nu$, one orientation of this pair, and the hypotheses of the theorem, all $8{,}917$ eligible comparisons agreed. There were $5{,}802$ nonzero and $3{,}320$ with positive $\delta$. The second calculation in the supplement checks the difference tables of Section~\ref{cut:checks}, including the choice $\eta=(3,2)$ at $D=4$. Changing this shape can change the individual entries even when the top difference is unchanged.

\paragraph{Binary moves.}
The two binary programs check different features of the argument. One starts with sets closed under predecessors and tries to reverse a pair of hits. The other starts with a triangular subset and checks how many completions are created by the prescribed excess. Their enumeration bounds and totals are in Section~\ref{bin:checks}. These programs, like the character comparisons, concern finite instances. The source archive specifies which checks are included. Several test ranges overlap.

\subsection{Questions left by the proofs}

A local test for membership in the chosen root set would have to encode enough of the simultaneous matching constraints to avoid overcounting. An alternative is to replace the root set altogether. The binary rule already does so. It weights a table with several hits by the number of admissible markings. At greater energy, triples of shifts appear in the Weyl expansion and a shifted table need no longer be closed under predecessors. Both the inversion on squares of cells and the accounting of marked pairs then require new arguments.

The common-cut formula has a different limitation. Its subproblems have controlled total size, but an eligible cut can disappear after restriction. Bounding the number of steps is therefore insufficient without a theorem on the leaves. Likewise the explicit support lower bounds do not exclude succinct circuits, recodings by another basis, or certificates for the same number defined without a vector. A uniform classical polynomial verifier for all partition triples remains the central open question here.
\clearpage
\phantomsection

\addcontentsline{toc}{section}{References}
\markboth{References}{}
\begin{thebibliography}{99}
\small
\bibitem{Stan} R. P. Stanley. Positivity problems and conjectures in algebraic combinatorics. In \emph{Mathematics Unlimited --- 2001 and Beyond}, Springer, 2001, 677--692. \href{https://math.mit.edu/~rstan/pubs/pubfiles/116.pdf}{Author's copy}.
\bibitem{Mac} I. G. Macdonald. \emph{Symmetric Functions and Hall Polynomials}, second edition. Clarendon Press, 1995.
\bibitem{FH} W. Fulton and J. Harris. \emph{Representation Theory. A First Course}. Graduate Texts in Mathematics 129, Springer, 1991.
\bibitem{Fulton} W. Fulton. \emph{Young Tableaux}. London Mathematical Society Student Texts 35, Cambridge University Press, 1997.
\bibitem{Sagan} B. E. Sagan. \emph{The Symmetric Group}, second edition. Graduate Texts in Mathematics 203, Springer, 2001.
\bibitem{Hall} P. Hall. On representatives of subsets. \emph{J. London Math. Soc.} 10 (1935), 26--30. \href{https://doi.org/10.1112/jlms/s1-10.37.26}{DOI}.
\bibitem{Bla} J. Blasiak. Kronecker coefficients for one hook shape. \emph{S\'em. Lothar. Combin.} 77, Art. B77c.
\bibitem{Johnson} Konstantin Vorob'ev, Ivan Mogilnykh and Alexandr Valyuzhenich. Minimum supports of eigenfunctions of Johnson graphs. \href{https://arxiv.org/abs/1706.03987v1}{arXiv:1706.03987v1} (2017).
\bibitem{Trade} E. Ghorbani, S. Kamali, G. B. Khosrovshahi and D. S. Krotov. On the volumes and affine types of trades. \href{https://arxiv.org/abs/1810.02296v2}{arXiv:1810.02296v2} (2018).
\bibitem{IMW} Christian Ikenmeyer, Ketan D. Mulmuley and Michael Walter. On vanishing of Kronecker coefficients. \href{https://arxiv.org/abs/1507.02955v2}{arXiv:1507.02955v2} (2015).
\bibitem{AV} Diana Avella-Alaminos and Ernesto Vallejo. Kronecker products and the RSK correspondence. \href{https://arxiv.org/abs/1003.4482v1}{arXiv:1003.4482v1} (2010).
\bibitem{Man} Laurent Manivel. On rectangular Kronecker coefficients. \href{https://arxiv.org/abs/0907.3351v1}{arXiv:0907.3351v1} (2009).
\bibitem{BV} Christine Bessenrodt and Stephanie van Willigenburg. On (almost) extreme components in Kronecker products of characters of the symmetric groups. \href{https://arxiv.org/abs/1105.3170v2}{arXiv:1105.3170v2} (2011).
\bibitem{Content} Guillaume Chapuy and Christian Stump. Counting factorizations of Coxeter elements into products of reflections. \href{https://arxiv.org/abs/1211.2789v3}{arXiv:1211.2789v3} (2012).
\bibitem{BOR} Emmanuel Briand, Rosa Orellana and Mercedes Rosas. The stability of the Kronecker products of Schur functions. \href{https://arxiv.org/abs/0907.4652v2}{arXiv:0907.4652v2} (2009).
\bibitem{Liu} Ricky Ini Liu. A simplified Kronecker rule for one hook shape. \href{https://arxiv.org/abs/1412.2180v1}{arXiv:1412.2180v1} (2014).
\bibitem{PP} Igor Pak and Greta Panova. On the complexity of computing Kronecker coefficients. \href{https://arxiv.org/abs/1404.0653v3}{arXiv:1404.0653v3} (2014).
\bibitem{Quantum} Sergey Bravyi, Anirban Chowdhury, David Gosset, Vojtech Havlicek and Guanyu Zhu. Quantum complexity of the Kronecker coefficients. \href{https://arxiv.org/abs/2302.11454v3}{arXiv:2302.11454v3} (2023).
\bibitem{BQP} Matthias Christandl, Aram W. Harrow, Greta Panova, Pietro M. Posta and Michael Walter. Plethysm is in \#BQP. \href{https://arxiv.org/abs/2602.08441v1}{arXiv:2602.08441v1} (2026).
\bibitem{Campbell} John M. Campbell. Kronecker coefficients via the Giambelli identity for Schur functions. \href{https://arxiv.org/abs/2604.23286v1}{arXiv:2604.23286v1} (2026).
\bibitem{HW} Nate Harman and Alexander N. Wilson. Kronecker Coefficients, Crystals, and Bitableaux. \href{https://arxiv.org/abs/2507.14026v1}{arXiv:2507.14026v1} (2025).
\bibitem{VS} Ernesto Vallejo and Pedro David Sánchez Salazar. On the computation of Kronecker coefficients I: column-row polytopes. \href{https://arxiv.org/abs/2510.16278v2}{arXiv:2510.16278v2} (2025).
\bibitem{AY} Alimzhan Amanov and Damir Yeliussizov. Highest weight vectors of tensors. \href{https://arxiv.org/abs/2504.15413v2}{arXiv:2504.15413v2} (2025).
\bibitem{PPS} Igor Pak, Greta Panova and Joshua P. Swanson. A combinatorial interpretation for certain plethysm and Kronecker coefficients. \href{https://arxiv.org/abs/2511.02312v3}{arXiv:2511.02312v3} (2025).
\bibitem{LP} Aaron D. Lauda and Greta Panova. Two-row Kronecker coefficients via Gaussian forests. \href{https://arxiv.org/abs/2612.11653v1}{arXiv:2612.11653v1} (2026).
\bibitem{Val} Ernesto Vallejo. A stability property for coefficients in Kronecker products of complex $S_n$ characters. \href{https://arxiv.org/abs/0905.0218v1}{arXiv:0905.0218v1} (2009).
\bibitem{SS} Steven V Sam and Andrew Snowden. Proof of Stembridge's conjecture on stability of Kronecker coefficients. \href{https://arxiv.org/abs/1501.00333v2}{arXiv:1501.00333v2} (2015).
\bibitem{BG} Joseph Ben Geloun and Sanjaye Ramgoolam. Kronecker coefficients from algebras of bi-partite ribbon graphs. \href{https://arxiv.org/abs/2211.02544v2}{arXiv:2211.02544v2} (2022).
\bibitem{GP} Jyotirmoy Ganguly, Digjoy Paul, Amritanshu Prasad, K N Raghavan and Velmurugan S. Kronecker Coefficients and Simultaneous Conjugacy Classes. \href{https://arxiv.org/abs/2510.04497v2}{arXiv:2510.04497v2} (2025).
\bibitem{MaA} Laurent Manivel. On the asymptotics of Kronecker coefficients. \href{https://arxiv.org/abs/1411.3498v1}{arXiv:1411.3498v1} (2014).
\bibitem{CHM} Matthias Christandl, Aram Harrow and Graeme Mitchison. On Nonzero Kronecker Coefficients and their Consequences for Spectra. \href{https://arxiv.org/abs/quant-ph/0511029v1}{arXiv:quant-ph/0511029v1} (2005).
\bibitem{IP} Christian Ikenmeyer and Greta Panova. All Kronecker coefficients are reduced Kronecker coefficients. \href{https://arxiv.org/abs/2305.03003v1}{arXiv:2305.03003v1} (2023).
\bibitem{Pak} Igor Pak. What is a combinatorial interpretation? \href{https://arxiv.org/abs/2209.06142v1}{arXiv:2209.06142v1} (2022).
\bibitem{VN} Verity Nwabuisi. All character-table row sums and almost all Kronecker coefficients are in \#P. \href{https://hexagonmath.org/2612.02414v1}{Hexagon 2612.02414v1} (2026).
\bibitem{CP} Nicholas Coleman and Dmitrii V. Pasechnik, with GPT-6 Astra as credited on the manuscript. Kronecker coefficients for partitions of bounded Durfee rank. \href{https://hexagonmath.org/2612.02419v1}{Hexagon 2612.02419v1} (2026).
\bibitem{Panova} Greta Panova. Counting contingency tables, Kostka numbers, and Littlewood--Richardson coefficients with unary inputs is \#P-complete. \href{https://hexagonmath.org/2611.01117v1}{Hexagon 2611.01117v1} (2026).
\bibitem{Ike} Christian Ikenmeyer. All Kronecker coefficients are stable plethysm coefficients. \href{https://hexagonmath.org/2612.00767v1}{Hexagon 2612.00767v1} (2026).
\bibitem{VNC} Verity Nwabuisi. All Kronecker coefficients are cubic plethysm coefficients. \href{https://hexagonmath.org/2611.01341v3}{Hexagon 2611.01341v3} (2026).
\bibitem{bin-FI} Nick Fischer and Christian Ikenmeyer. The computational complexity of plethysm coefficients. \href{https://arxiv.org/abs/2002.00788v1}{arXiv:2002.00788v1} (2020).

\bibitem{bin-GGP}
R.~J.~Gardner, P.~Gritzmann and D.~Prangenberg.
\href{https://doi.org/10.1016/S0012-365X(98)00347-1}{On the computational complexity of reconstructing lattice sets from their X-rays}.
\emph{Discrete Mathematics} \textbf{202} (1999), 45--71.

\bibitem{bin-PP} Igor Pak and Greta Panova. Upper bounds on Kronecker coefficients with few rows. \href{https://arxiv.org/abs/2002.10956v2}{arXiv:2002.10956v2} (2020).
\bibitem{cut-Dvir} Y. Dvir. On the Kronecker product of $S_n$ characters. \emph{J. Algebra} 154 (1993), 125--140. \href{https://doi.org/10.1006/jabr.1993.1008}{DOI}.
\bibitem{min-BDO} Christopher Bowman, Maud De Visscher and Rosa Orellana. The partition algebra and the Kronecker coefficients. \href{https://arxiv.org/abs/1210.5579}{arXiv:1210.5579} (2012).

\bibitem{min-BDE} C. Bowman, M. De Visscher and J. Enyang. The co-Pieri rule for Kronecker coefficients. \href{https://arxiv.org/abs/1710.04523}{arXiv:1710.04523} (2017).
\end{thebibliography}
\end{document}